\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,needspace}
\usepackage[top=0.96in,bottom=0.96in,left=1in,right=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,decorations.pathreplacing}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{pdftitle={The Grunwald problem has near-minimal solutions for a large class of solvable groups}, pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{mainthm}{Theorem}

\newtheorem*{maincor}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{cyrletters}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{cyrletters}{"58}
\numberwithin{equation}{section}
\title[The Grunwald problem has near-minimal solutions]{The Grunwald problem has near-minimal solutions for a large class of solvable groups}
\author{Dave Goel}

\begin{document}
\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.3\baselineskip}

\begin{abstract}
The Grunwald problem asks for a number-field Galois extension with prescribed group and local behavior at finitely many places. For solvable groups solutions often exist, yet explicit bounds were known only for abelian and small groups. Building on two theorems announced by Alp\"oge and an anonymous collaborator (the Extended Riemann Hypothesis and a class-group torsion bound), we construct solutions whose discriminant, for fixed group and field degree, exceeds the forced lower bound by a factor growing more slowly than any power of the base discriminant times the product of prescribed prime norms. This holds for a large class of solvable groups, including every odd-order supersolvable group over the rationals and $S_3$, $A_4$, $S_4$ over any number field. For groups in this class of order prime to the number of roots of unity, and $S_3$, $A_4$, $S_4$, we bound the smallest log-discriminant quasi-polynomially in the group order.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The Grunwald problem}
Let $k$ be a number field, $G$ a finite group and $S$ a finite set of places of $k$. For each $v \in S$ let a local Galois $G$-algebra $L_v/k_v$ be given; equivalently, a homomorphism $\psi_v \colon G_{k_v} \to G$ up to conjugacy. The \emph{Grunwald problem} asks for a Galois extension $L/k$ with group $G$ whose completion at each $v \in S$ is the prescribed $L_v/k_v$. For abelian $G$ this is the Grunwald--Wang theorem: the answer is yes, except in a precisely described special case at the places above~$2$, first seen in Shianghaw Wang's example of the cyclic group of order $8$ over $\mathbb{Q}$ at the place $2$~\cite{Wan48,Wan50}.

For solvable $G$ the question has a long history. Shafarevich realized every finite solvable group as a Galois group over every number field~\cite{Sha54,SW98}; Neukirch solved the Grunwald problem for solvable groups of order prime to the number of roots of unity in~$k$~\cite{Neu79}; Harpaz and Wittenberg showed that for supersolvable groups the Brauer--Manin obstruction is the only obstruction~\cite{HW24}, and Demeio, in a recent preprint, extended this to all solvable groups~\cite{Dem26}. Groups with a generic polynomial, such as $S_3$, $A_4$ and $S_4$ over every number field, have the Grunwald property for all local data, by a theorem of Saltman~\cite{Sal82} (see~\cite[\S1]{DLAN17}). For an arbitrary finite group, the problem is expected to have a positive answer whenever $S$ contains no place dividing $|G|$~\cite{DLAN17,Wit23}; this is known for some families of non-solvable groups~\cite{BN26}.

These theorems say when a solution exists. They do not say how large it must be. The natural measure is the discriminant. By the tower formula, every solution $L$ satisfies
\begin{equation}\label{eq:Dmin}
|D_L| \;\ge\; \Delta_{\min}(k,\psi) \;:=\; |D_k|^{|G|} \prod_{v \in S_{\mathrm{fin}}} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v}),
\end{equation}
where $S_{\mathrm{fin}}$ is the set of finite places in $S$ and $\mathfrak{d}_{L_v/k_v}$ is the discriminant of the \'etale algebra $L_v/k_v$; the bound holds because the local discriminants at $S$ are forced. We ask how close to this lower bound a solution can be, and how many places outside $S$ it must ramify at.

For a large class of solvable groups we bound both. For every $\varepsilon > 0$ there is a solution whose discriminant is within a factor $C\,(|D_k|Q_S)^{\varepsilon}$ of this lower bound. Outside $S$ it ramifies at a number of tame auxiliary primes bounded in terms of $|G|$ alone; under Theorem~\ref{thm:B} below it may also ramify at places dividing $|G|$ and at archimedean places. Here $Q_S$ is the product of the norms of the finite places in $S$, and $C$ depends only on $G$, $[k:\mathbb{Q}]$ and $\varepsilon$. In this sense the solutions are \emph{near-minimal}: for a fixed group and base-field degree, the smallest factor by which a solution's discriminant exceeds the forced lower bound grows more slowly than any power of $|D_k|Q_S$. The class contains every supersolvable group of order prime to the number of roots of unity in $k$, and $S_3$, $A_4$ and $S_4$ with all local data (Theorems~\ref{thm:A} and~\ref{thm:B}). For the supersolvable groups above, and more generally for the groups of Theorem~\ref{thm:C}, we also bound the smallest discriminant of a $G$-extension of $k$: its logarithm is at most quasi-polynomial in $|G|$. Figure~\ref{fig:before-after} and Table~\ref{tab:before-after} summarize these bounds alongside previous results.

\begin{figure}[t]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[font=\footnotesize, x=1cm, y=1cm]
  \definecolor{priorFill}{RGB}{190,224,198}
  \definecolor{priorDraw}{RGB}{72,126,86}
  \definecolor{openFill}{RGB}{236,238,242}
  \definecolor{openDraw}{RGB}{110,118,130}
  \definecolor{newFill}{RGB}{16,112,58}
  \definecolor{newDraw}{RGB}{8,66,34}
  \definecolor{noRed}{RGB}{214,96,96}

  \node[font=\small\bfseries, text=black] at (0,3.45) {Explicit discriminant bounds in the Grunwald problem over $\mathbb{Q}$};

  \newcommand{\outerframe}{%
    \fill[openFill] (0,0) ellipse (3.8 and 2.55);
    \draw[openDraw, line width=0.65pt] (0,0) ellipse (3.8 and 2.55);
    \node[text=openDraw] at (0,2.16) {all finite solvable groups};
    \node[text=openDraw] at (2.22,1.46) {\scriptsize $5^{1+2}_+\!\rtimes C_3$};
  }
  \newcommand{\abelianfill}{%
    \fill[priorFill] (0,1.24) ellipse (1.28 and 0.56);
  }
  \newcommand{\abelianoverlay}[1]{%
    \ifnum#1=1
      \draw[white, line width=1.25pt, opacity=0.85] (0,1.24) ellipse (1.28 and 0.56);
    \fi
    \draw[priorDraw, line width=0.85pt] (0,1.24) ellipse (1.28 and 0.56);
    \node[text=priorDraw!55!black] at (0.14,1.34) {abelian};
    \fill[noRed] (-0.82,1.28) circle (0.075);
    \draw[noRed, line width=0.6pt] (-1.24,1.30) -- (-0.91,1.28);
    \node[text=noRed!70!black, anchor=east, align=right] at (-1.26,1.31) {\scriptsize Wang: $C_8$,\\[-1pt] \scriptsize data at $2$};
  }

  \begin{scope}[shift={(-3.98,0)}]
    \outerframe
    \abelianfill
    \draw[openDraw, line width=0.7pt] (-1.1,-0.32) ellipse (2.0 and 1.35);
    \draw[openDraw, line width=0.7pt] (1.1,-0.32) ellipse (2.0 and 1.35);
    \abelianoverlay{0}
    \node[text=openDraw!80!black, align=center] at (-1.66,-0.25) {cyclically\\nonsplit,\\odd order\\[1pt] {\scriptsize e.g.\ odd}\\ {\scriptsize supersolvable}};
    \node[text=openDraw!80!black, align=center] at (1.82,-0.12) {iterated\\split};
    \node[fill=priorFill, draw=priorDraw, rounded corners=2pt, inner sep=2pt, font=\scriptsize] at (1.82,-0.69) {$S_3$};
    \node[text=openDraw!80!black, font=\scriptsize] at (1.38,-1.11) {$A_4$};
    \node[fill=priorFill, draw=priorDraw!60!black, dashed, rounded corners=2pt, inner sep=2pt, font=\scriptsize] at (2.10,-1.10) {$S_4$};
    \node[font=\small\bfseries] at (0,2.92) {Before};
  \end{scope}

  \begin{scope}[shift={(3.98,0)}]
    \outerframe
    \abelianfill
    \fill[white] (1.1,-0.32) ellipse (2.0 and 1.35);
    \fill[pattern=north east lines, pattern color=newFill] (1.1,-0.32) ellipse (2.0 and 1.35);
    \fill[newFill] (-1.1,-0.32) ellipse (2.0 and 1.35);
    \draw[newDraw, line width=0.75pt] (-1.1,-0.32) ellipse (2.0 and 1.35);
    \draw[newDraw, line width=0.75pt] (1.1,-0.32) ellipse (2.0 and 1.35);
    \abelianoverlay{1}
    \node[text=white, align=center] at (-1.66,-0.25) {cyclically\\nonsplit,\\odd order\\[1pt] {\scriptsize e.g.\ odd}\\ {\scriptsize supersolvable}};
    \node[text=white, font=\scriptsize] at (0,-0.32) {both};
    \node[fill=white, rounded corners=2pt, text=newDraw, inner sep=1.8pt, align=center] at (1.82,-0.12) {iterated\\split};
    \node[fill=newFill, text=white, rounded corners=2pt, inner sep=2pt, font=\scriptsize] at (1.82,-0.98) {$S_3$, $A_4$, $S_4$};
    \node[text=newDraw, font=\scriptsize\bfseries] at (-1.28,-1.96) {Theorem A};
    \node[text=newDraw, font=\scriptsize\bfseries] at (1.28,-1.96) {Theorem B};
    \node[font=\small\bfseries] at (0,2.92) {After (this paper): $|D_L| \le C\,\Delta_{\min}\,Q_S^\varepsilon$};
  \end{scope}

  \begin{scope}[shift={(-7.65,-3.08)}]
    \fill[priorFill, draw=priorDraw] (0,0) rectangle (0.3,0.2); \node[anchor=west] at (0.38,0.1) {explicit bound, before};
    \fill[newFill, draw=newDraw] (5.75,0) rectangle (6.05,0.2); \node[anchor=west] at (6.13,0.1) {near-minimal, all data (Thm.\ A/Cor.: $\le 2\log_2|G|$ tame primes)};
    \fill[priorFill] (0,-0.45) rectangle (0.3,-0.25); \draw[priorDraw!60!black, dashed] (0,-0.45) rectangle (0.3,-0.25); \node[anchor=west] at (0.38,-0.35) {explicit bound, before (unramified)};
    \fill[white] (5.75,-0.45) rectangle (6.05,-0.25); \fill[pattern=north east lines, pattern color=newFill] (5.75,-0.45) rectangle (6.05,-0.25); \draw[newDraw] (5.75,-0.45) rectangle (6.05,-0.25);
    \node[anchor=west] at (6.13,-0.35) {near-minimal, compatible (Thm.\ B: $\le 2|G|\log_2|G|$ tame primes)};
    \fill[openFill, draw=openDraw] (0,-0.9) rectangle (0.3,-0.7); \node[anchor=west] at (0.38,-0.8) {no explicit bound};
    \fill[noRed] (5.90,-0.8) circle (0.075); \node[anchor=west] at (6.13,-0.8) {some local data have no solution};
  \end{scope}
\end{tikzpicture}}
\caption{The Grunwald problem over $\mathbb{Q}$: finite solvable groups $G$ for which an explicit bound was known (left) and is proved in this paper (right) for the discriminant of a $G$-extension with prescribed local behavior. Before: abelian groups~\cite{Wan15}, and, through counting theorems, $S_3$ and (for unramified data, dashed) $S_4$~\cite{TT13,BTT24,EPW17}. After: near-minimal discriminants $|D_L| \le C\,\Delta_{\min}(\mathbb{Q},\psi)\,Q_S^{\varepsilon}$ (including odd-order abelian groups under Theorem~\ref{thm:A}, even-order abelian groups of squarefree exponent such as $C_2^r$ and $C_6$ under Theorem~\ref{thm:B}, and $S_3, A_4, S_4$ under the Corollary; even-order abelian groups of non-squarefree exponent such as $C_4$ and $C_8$ keep the prior bound of~\cite{Wan15}); see Table~\ref{tab:before-after}. Wang's $C_8$ example has local data with no solution~\cite{Wan48}. Odd-order groups outside both classes, such as $5^{1+2}_+ \rtimes C_3$ (Remark~\ref{rem:2.7}, Figure~\ref{fig:nonsplit-boundary}), have solutions for all local data~\cite{Neu79} but no explicit bound yet. Regions overlap and are not to scale.}
\label{fig:before-after}
\end{figure}

Before this paper, explicit bounds were known in only a few cases. For abelian groups, Song Wang gave explicit bounds~\cite{Wan15}. For a few small non-abelian groups over $\mathbb{Q}$, counting theorems with uniform local conditions give bounds polynomial in the prescribed primes: for $S_3$ by Taniguchi and Thorne~\cite[Thm.~1.3]{TT13} and by Bhargava, Taniguchi and Thorne~\cite{BTT24}, and for $S_4$ with unramified local data at finite primes by Ellenberg, Pierce and Wood~\cite[Thm.~4.1]{EPW17}. For groups with a generic polynomial, such as $A_4$ over $\mathbb{Q}$, an effective Hilbert irreducibility theorem~\cite{PS24} combined with Krasner's lemma should give bounds of the same polynomial type (compare the Hilbert--Grunwald property of~\cite{DG12}); we know of no reference that carries this out. In the author's preprint~\cite[Thm.~1.1]{Goe26a}, counts with power-saving error terms and arbitrary local conditions are proved for certain extensions with abelian kernels (see~\cite{Goe26a} for the precise class, which includes wreath products $A \wr H$ with $A$ abelian under the stated ordering), but their error terms depend on the local conditions in a way that is not made explicit. For other non-abelian solvable groups we know of no explicit bound: the constructions of Shafarevich and Neukirch choose auxiliary primes through the Chebotarev density theorem and class field theory in a way that is not tracked quantitatively, and the descent methods of~\cite{HW24,Dem26} are not quantitative either.

We use the word \emph{effective} in this quantitative sense, as Song Wang does~\cite{Wan15}: explicit bounds for the discriminant of $L$, for the number of extra ramified places, and for their norms. This differs from the algorithmic sense in which Lagarde~\cite{Lag25}, building on~\cite{HW24}, shows that the Grunwald problem for supersolvable groups is decidable.

Our analytic input is the Extended Riemann Hypothesis and an explicit bound for $\ell$-torsion in class groups, both recently announced by Alp\"oge and an anonymous collaborator~\cite{Alp26} (Section~\ref{sec:input}). By Deuring's reduction to cyclic extensions, the first gives a least-prime form of the Chebotarev density theorem with polylogarithmic bounds and with any finite set of primes avoided (Theorem~\ref{the:1.2.2}).

\subsection{Main results}
Throughout, $k$ has degree $d$, $\mu(k)$ is the group of roots of unity in $k$, $S_\infty$ is the set of archimedean places of $k$, $S_{\mathrm{fin}}$ is the set of finite places in $S$, $Q_S := \prod_{v \in S_{\mathrm{fin}}} N_{k/\mathbb{Q}}(v)$, and $S_m$ is the set of places of $k$ dividing an integer~$m$. Our first class of groups contains every supersolvable group, in particular every nilpotent group. More precisely, we call a finite solvable group \emph{cyclically nonsplit} if it is built from elementary abelian layers in such a way that every layer added before a non-split layer is cyclic (Definition~\ref{def:2.5}); a supersolvable group qualifies because all its layers are cyclic.

\begin{mainthm}[Cyclically nonsplit groups]\label{thm:A}
Let $G$ be a finite cyclically nonsplit solvable group with $\gcd(|G|, |\mu(k)|) = 1$; in particular $|G|$ is odd.
Let $S$ be any finite set of places of $k$, wild and archimedean places allowed, and let $(L_v/k_v)_{v \in S}$ be any local Galois $G$-algebras, corresponding to a local tuple $\psi = (\psi_v)_{v \in S}$. Then for every $\varepsilon > 0$ there is a Galois extension $L/k$ with $\operatorname{Gal}(L/k) \cong G$ such that:
\begin{enumerate}
\item $L \otimes_k k_v \cong L_v$ as $G$-algebras for every $v \in S$;
\item every place in $(S_{|G|} \cup S_\infty) \setminus S$ splits completely in $L$;
\item outside $S$, the extension $L/k$ is ramified at a set $T$ of at most $2\log_2|G|$ places, all tame, and every $w \in T$ satisfies $N_{k/\mathbb{Q}}(w) \equiv 1 \pmod{\exp(G)}$, where $\exp(G)$ is the exponent of $G$;
\item $|D_L| \le C(G,d,\varepsilon)\, \Delta_{\min}(k,\psi)\, (|D_k|\, Q_S)^{\varepsilon}$, where $C(G,d,\varepsilon)$ is explicit and does not depend on $k$ or $S$.
\end{enumerate}
\end{mainthm}

By the lower bound~\eqref{eq:Dmin}, part~(4) is optimal up to the factor $C(G,d,\varepsilon)(|D_k|Q_S)^{\varepsilon}$, uniformly in the number and position of the prescribed places. Over $\mathbb{Q}$ the hypotheses cover every supersolvable group of odd order, in particular every group of odd prime-power order; over a general $k$ they cover every supersolvable group of order prime to $|\mu(k)|$. Theorem~\ref{thm:A} is contained in Theorem~\ref{the:1Bi} below.

Without local conditions, realizations with few ramified primes are classical: Plans~\cite{Pla04}, Boston and Markin~\cite{BM09}, Kisilevsky and Sonn~\cite{KS10} and Kisilevsky, Neftin and Sonn~\cite{KNS10} realize many solvable groups over $\mathbb{Q}$, for example all nilpotent semiabelian groups, with the least possible number of ramified primes, but they do not treat arbitrary prescribed local data and do not bound the size of the primes. Theorem~\ref{thm:A} bounds the number of extra primes for arbitrary prescribed local data in part~(3), and, through the discriminant bound of part~(4), also their size; the main new feature is part~(4).

For groups of even order the hypothesis $\gcd(|G|,|\mu(k)|) = 1$ cannot simply be dropped: for the cyclic group of order~$8$ over $\mathbb{Q}$, Wang's example gives local data at~$2$ with no solution. Our second result treats the groups built from split extensions, over every number field.

\begin{mainthm}[Iterated split solvable groups]\label{thm:B}
Let $G$ be iterated split solvable, that is, built by successive split extensions with elementary abelian kernels (Definition~\ref{def:1.4.1}); this includes $S_3$, $A_4$, $S_4$, all groups of squarefree order, and iterated wreath products of elementary abelian groups. Let $S$ be any finite set of places of $k$, and let $\psi = (\psi_v)_{v \in S}$ be a local tuple satisfying the layerwise compatibility condition of Definition~\ref{def:1.4.1b}, which holds automatically in the cases of Remark~\ref{rem:1.4.1crit} (for example, for all unramified local data, and for all local data when $G$ is $S_3$, $A_4$ or $S_4$). Then for every $\varepsilon > 0$ there is a $G$-extension $L/k$ realizing $\psi$, unramified outside $S \cup S_\infty \cup S_{|G|} \cup T$ for a set $T$ of at most $2|G|\log_2|G|$ tame primes, with
\[
|D_L| \;\le\; C_{\mathrm{unif}}(G,d,\varepsilon)\, \Delta_{\min}(k,\psi)\, (|D_k|\, Q_S)^{\varepsilon},
\]
where $C_{\mathrm{unif}}(G,d,\varepsilon)$ is explicit and does not depend on $k$ or $S$.
\end{mainthm}

Theorem~\ref{thm:B} is contained in Theorem~\ref{the:1A}(1). A second construction (Theorem~\ref{the:1A}(2)) uses only the Extended Riemann Hypothesis, not the class-group bound of Theorem~\ref{the:1.1.1}(2). The number and norms of its auxiliary primes are polylogarithmic in $|D_k|Q_S$, but its discriminant bound is weaker: $\log|D_L| - \log\Delta_{\min}(k,\psi)$ is at most a constant times $\mathcal{L}(\log\mathcal{L})^{r}$, where $\mathcal{L} = \log(|D_k|Q_S) + 2$ and $r$ is the number of layers, so this bound is not near-minimal.

Theorem~\ref{thm:B} applies in particular to $S_3$, $A_4$ and $S_4$ over every number field: all their local data can be realized with near-minimal discriminant. In fact, over every number field we can also lower the number of extra primes and keep every place above $2$, $3$ or $\infty$ outside $S$ completely split.

\begin{maincor}
Let $G \in \{S_3, A_4, S_4\}$ and let $k$ be any number field of degree $d$. For every finite set $S$ of places of $k$ (places above $2$, $3$ and $\infty$ allowed), every local tuple $(\psi_v)_{v \in S}$ and every $\varepsilon > 0$, there is a $G$-extension $L/k$ realizing $\psi$ that is split completely at every place above $2$, $3$ or $\infty$ outside $S$ and ramified outside $S$ at no more than $\log_2|G|$ tame primes, with $|D_L| \le C(G,d,\varepsilon)\, \Delta_{\min}(k,\psi)\, (|D_k| Q_S)^{\varepsilon}$, where $C(G,d,\varepsilon)$ is explicit and does not depend on $k$ or $S$.
\end{maincor}

This is a case of Theorem~\ref{the:1Bii} (see Remark~\ref{rem:1Bii-ex}); compared with Theorem~\ref{thm:B}, it lowers the number of extra primes from $2|G|\log_2|G|$ to $\log_2|G|$ and adds complete splitting at every place above $2$, $3$ or $\infty$ outside $S$. Existence for all local data is classical~\cite{Sal82}, and the counting theorems cited above give bounds polynomial in $Q_S$ for $S_3$ and, for unramified data, for $S_4$ over $\mathbb{Q}$. Compared with them, the new content is the near-minimal size, for all local data over every number field. For example, for unramified local data over $\mathbb{Q}$ we have $\Delta_{\min}(\mathbb{Q},\psi) = 1$, so the Corollary gives $|D_L| \le C(G,1,\varepsilon)\, Q_S^{\varepsilon}$. The constant $C(G,d,\varepsilon)$ is explicit but involves a tower of exponentials (Section~\ref{sec:input}); the gain is in the dependence on $|D_k|Q_S$. Section~\ref{sec:nonsplit} also explains why the congruence $N_{k/\mathbb{Q}}(w) \equiv 1 \pmod{\exp(G)}$ of Theorem~\ref{thm:A}(3) cannot be kept here.

\begin{table}[tb]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Question & Before this paper & This paper \\
\midrule
Grunwald problem, solvable $G$ with $\gcd(|G|,|\mu(k)|)=1$ & A solution exists~\cite{Neu79}; in this generality no bound on its discriminant or on the extra ramified primes (abelian $G$: \cite{Wan15}) & Theorem~\ref{thm:A}, for cyclically nonsplit $G$ (e.g.\ supersolvable $G$): $|D_L| \le C\,\Delta_{\min}\,(|D_k|Q_S)^{\varepsilon}$, at most $2\log_2|G|$ extra tame primes \\
Grunwald problem, iterated split solvable $G$ (e.g.\ $S_3$, $A_4$, $S_4$) & Brauer--Manin is the only obstruction (preprint~\cite{Dem26}); all local data realizable for $S_3,A_4,S_4$ over every number field~\cite{Sal82}; bounds polynomial in the prescribed primes for $S_3$~\cite{TT13,BTT24} and, for unramified data at finite primes, for $S_4$ over $\mathbb{Q}$~\cite{EPW17} & Theorem~\ref{thm:B}: $|D_L| \le C\,\Delta_{\min}\,(|D_k|Q_S)^{\varepsilon}$ for compatible local data (all local data for $S_3,A_4,S_4$), at most $2|G|\log_2|G|$ extra tame primes (places above $|G|$ and archimedean places may also ramify). Corollary ($S_3$, $A_4$, $S_4$ over every $k$): at most $\log_2|G|$ extra tame primes \\
Smallest discriminant of a $G$-extension, $G$ solvable of order $n$ & $\log|D_L|$ polynomial in $n$ for abelian $G$ over $\mathbb{Q}$ (Kronecker--Weber, Linnik); for general non-abelian solvable $G$ no explicit bound known to us (nilpotent $G$ of odd order: see the text after Theorem~\ref{thm:C}); few ramified primes, without size bounds, for many solvable $G$~\cite{Pla04,BM09,KS10,KNS10} & Theorem~\ref{thm:C}, for cyclically nonsplit $G$ with $\gcd(n,|\mu(k)|)=1$ and for $S_3,A_4,S_4$ over every $k$: $\log|D_L|$ quasi-polynomial in $n$ (polynomial in $n$ for bounded series length), ramified at no more than $2\log_2 n$ finite places \\
\bottomrule
\end{tabular}

\vspace{5pt}
\caption{Explicit bounds in the Grunwald problem and in Shafarevich's theorem, before and after this paper. Here $\Delta_{\min}$ is the lower bound~\eqref{eq:Dmin} forced by the local data, $Q_S$ is the product of the norms of the prescribed finite places, and $C$ depends only on $G$, $[k:\mathbb{Q}]$ and $\varepsilon$; it is explicit but involves a tower of exponentials (Section~\ref{sec:input}).}
\label{tab:before-after}
\end{table}

Finally we let the group vary. Here the constant in the class-group bound of Theorem~\ref{the:1.1.1}(2), a tower of exponentials, would grow too fast with $|G|$, and we replace that bound by the elementary Minkowski bound for class numbers.

\begin{mainthm}[Solvable groups with quasi-polynomial log-discriminant]\label{thm:C}
There are absolute constants $C_0, C_1 > 0$ such that the following holds. Let $G$ be a cyclically nonsplit solvable group of order $n \ge 2$ with a cyclically nonsplit series of length $s$, and assume $\gcd(n, |\mu(k)|) = 1$ (or that $G \in \{S_3, A_4, S_4\}$, over any number field $k$). Then there is a Galois extension $L/k$ with group $G$, unramified at every place dividing $n$, split completely at every archimedean place (so totally real when $k = \mathbb{Q}$), ramified at no more than $2\log_2 n$ finite places, with
\begin{align*}
\log|D_L| &\;\le\; \bigl(C_0\, n^2 \log(n+2)\bigr)^{s}\bigl(\log|D_k| + d\,n\,(\log(dn+2))^2\bigr)\\
&\;\le\; \exp\bigl(C_1(\log(n+2))^2\bigr)\bigl(\log|D_k| + d\,n\,(\log(dn+2))^2\bigr).
\end{align*}
\end{mainthm}

In particular, over $\mathbb{Q}$ and for odd-order cyclically nonsplit groups of bounded series length $s$, $\log|D_L|$ is polynomial in~$|G|$ (while for $S_3$, $A_4$ and $S_4$ over any $k$, Theorem~\ref{thm:C} gives $\log|D_L| \ll \log|D_k| + d(\log(d+2))^2$). Theorem~\ref{thm:C} is a case of Theorem~\ref{the:2}. It uses only part~(1) of Theorem~\ref{the:1.1.1}. For abelian $G$ over $\mathbb{Q}$, the Kronecker--Weber theorem and Linnik's theorem on primes in progressions give a bound polynomial in $|G|$. For non-abelian solvable groups we know of no published explicit bound: Shafarevich's theorem gives none, and the counting theorems for nilpotent and solvable groups~\cite{KM04,ALOWW25,Goe26a} have constants depending on $G$ that are not made explicit. The minimal ramification results cited after Theorem~\ref{thm:A} control the number of ramified primes, not their size. For nilpotent groups of odd order over $\mathbb{Q}$, however, the Scholz--Reichardt construction~\cite{Sch37,Rei37} combined with the least-prime bound of Lagarias, Montgomery and Odlyzko~\cite{LMO79} (which does not use the Riemann hypothesis) should yield a bound of similar shape---and a stronger one under Theorem~\ref{the:1.1.1}(1)---though we know of no published account; accordingly, the main new content of Theorem~\ref{thm:C} over $\mathbb{Q}$ lies beyond nilpotent groups, for instance for non-nilpotent supersolvable groups of odd order.

\subsection{Method}
The construction climbs a normal series of $G$ one elementary abelian layer $A \cong \mathbb{F}_p^m$ at a time. At each layer the obstruction to lifting lives in a dual Selmer-type group $\mathcal{K} \subseteq H^1(G_S, A')$, where $A' = \operatorname{Hom}(A, \mu_p)$, and Poitou--Tate duality turns lifting into a linear condition on $\mathcal{K}$ (Lemma~\ref{lem:1.3.1}). We kill this condition with few primes by a \emph{pure-tensor} choice: the relevant functional is a sum of at most $m$ pure tensors in $\Gamma \otimes A$, where $\Gamma$ is the Galois group of a field cut out by $\mathcal{K}$, and the effective Chebotarev theorem finds one prime per tensor (Theorem~\ref{the:1.3.4} and Figure~\ref{fig:lifting-tower}). The class-group bound keeps that field of size $(|D_k|Q_S)^{O(\varepsilon)}$, which yields the factor $(|D_k|Q_S)^{\varepsilon}$ in Theorems~\ref{thm:A} and~\ref{thm:B}. The bounds on the number of auxiliary primes use only Poitou--Tate duality, the pure-tensor choice and the existence of Chebotarev primes; the analytic input of Section~\ref{sec:input} is needed only to bound the norms of these primes and the discriminant.

Sections~\ref{sec:lifting} and~\ref{sec:split} carry this out for split layers over every number field; Sections~\ref{sec:obstruction} and~\ref{sec:nonsplit} treat non-split layers, which need two further ingredients. For non-split layers, a cyclotomic disjointness lemma removes the part of the obstruction coming from roots of unity (Lemma~\ref{lem:2.1}), and auxiliary primes with $N_{k/\mathbb{Q}}(w) \equiv 1 \pmod{\exp(G)}$ lift automatically with cyclic decomposition groups (Lemma~\ref{lem:2.4}); this is why every layer added before a non-split layer must be cyclic. Remark~\ref{rem:2.7} and Figure~\ref{fig:nonsplit-boundary} show where this breaks: in $5^{1+2}_+ \rtimes C_3$, a symplectic pairing on the tame decomposition group obstructs the automatic local lift.

\subsection{Organization}
Section~\ref{sec:input} records the analytic input and derives the Riemann hypothesis for Hecke $L$-functions. Section~\ref{sec:chebotarev} states the least-prime Chebotarev theorem with avoided primes (proved in Appendix~\ref{app:chebotarev}). Section~\ref{sec:lifting} proves the lifting theorem for one split layer, and Section~\ref{sec:split} assembles Theorem~\ref{thm:B}. Section~\ref{sec:obstruction} annihilates the global obstruction for non-split layers, and Section~\ref{sec:nonsplit} proves Theorem~\ref{thm:A} and the Corollary; Section~\ref{sec:varying} proves Theorem~\ref{thm:C}. Section~\ref{sec:discussion} discusses open directions. Appendix~\ref{app:chebotarev} contains the proofs of the Chebotarev and discriminant bounds, and Appendix~\ref{app:sequential} the second construction, which uses only the Extended Riemann Hypothesis.
\section{The analytic input}\label{sec:input}

We build on two of the theorems recently announced by Alp\"oge and an anonymous collaborator~\cite{Alp26}, which we record in standard notation. Only the formal statements have been released; the proofs are not yet public. For a number field $F$ we write $\zeta_F$ for its Dedekind zeta function, $D_F$ for its discriminant and $\mathrm{Cl}(\mathcal{O}_F)$ for its class group. Define the iterated exponential $\operatorname{tower}(0,x) := x$ and $\operatorname{tower}(h+1,x) := 2^{\operatorname{tower}(h,x)}$, and put
\[
C_{\mathrm{tor}}(a,g) := \operatorname{tower}\bigl(5,\; 2^{7(a+4)^4}(g+1)^6\bigr) \qquad (a, g \ge 0).
\]

\begin{theorem}[Alp\"oge and an anonymous collaborator~\cite{Alp26}]\label{the:1.1.1}
\leavevmode
\begin{enumerate}
\item \emph{(Extended Riemann Hypothesis.)} For every number field $F$, the function $(s-1)\zeta_F(s)$ extends to an entire function $Z_F$, and every zero $s$ of $Z_F$ with $\operatorname{Re}(s) > 0$ satisfies $\operatorname{Re}(s) = \tfrac12$.
\item \emph{(Class-group torsion.)} For all integers $d, \ell \ge 1$ and $g \ge 0$, every number field $F$ of degree $d$ satisfies
\[
\bigl|\mathrm{Cl}(\mathcal{O}_F)[\ell]\bigr| \;\le\; C_{\mathrm{tor}}\bigl((d+1)\ell,\, g\bigr)\, |D_F|^{1/(g+1)}.
\]
\end{enumerate}
\end{theorem}

Part~(2) with $g$ large is the bound $|\mathrm{Cl}(\mathcal{O}_F)[\ell]| \ll_{d,\ell,\varepsilon} |D_F|^{\varepsilon}$, that is, the $\ell$-torsion conjecture (see~\cite[(1.2)]{EPW17} and the references there), with an explicit constant. Theorem~\ref{the:1.1.1}(2) is used only for fixed groups (Sections~\ref{sec:lifting}--\ref{sec:nonsplit}); the bounds for varying groups (Theorem~\ref{the:2}) use part~(1) alone.

We do not need Artin's holomorphy conjecture. By Deuring's reduction to cyclic extensions, as in~\cite{LO77}, the Chebotarev bounds of Section~\ref{sec:chebotarev} need the Riemann hypothesis only for Hecke $L$-functions of finite order, and part~(1) provides it.

\begin{proposition}[RH for Hecke $L$-functions]\label{pro:1.1.2}
Let $E/F$ be a finite abelian extension of number fields and let $\chi \ne \mathbf{1}$ be a character of $\operatorname{Gal}(E/F)$, viewed as a primitive Hecke character of $F$ of finite order with conductor $\mathfrak{f}(\chi)$. Then $L(s,\chi)$ is entire, it satisfies the functional equation with conductor $A(\chi) := |D_F|\, N_{F/\mathbb{Q}}(\mathfrak{f}(\chi))$, and every zero $s$ of $L(s,\chi)$ with $\operatorname{Re}(s) > 0$ lies on the line $\operatorname{Re}(s) = \tfrac12$.
\end{proposition}

\begin{proof}
By Hecke's theorem (see~\cite{IK04}), $L(s,\chi)$ extends to an entire function and satisfies the functional equation with conductor $A(\chi)$ and gamma factor
\[
\Gamma_{\mathbb{R}}(s)^{a^+(\chi)}\,\Gamma_{\mathbb{R}}(s+1)^{a^-(\chi)}\,\Gamma_{\mathbb{C}}(s)^{r_2(F)}, \qquad a^+(\chi) + a^-(\chi) = r_1(F).
\]
By class field theory, the Dedekind zeta function of $E$ factors as
\[
\zeta_E(s) = \zeta_F(s)\prod_{\chi \ne \mathbf{1}} L(s,\chi) \qquad (\operatorname{Re}(s) > 1),
\]
the product running over the nontrivial characters of $\operatorname{Gal}(E/F)$. Multiplying by $s-1$,
\[
Z_E(s) = Z_F(s) \prod_{\chi \ne \mathbf{1}} L(s,\chi),
\]
first for $\operatorname{Re}(s) > 1$ and then, since every factor is entire, on all of $\mathbb{C}$. If $L(s_0,\chi_0) = 0$ for some $\chi_0 \ne \mathbf{1}$ and $\operatorname{Re}(s_0) > 0$, then $Z_E(s_0) = 0$, and Theorem~\ref{the:1.1.1}(1) for $E$ gives $\operatorname{Re}(s_0) = \tfrac12$.
\end{proof}

\section{Effective Chebotarev bounds}\label{sec:chebotarev}

Proposition~\ref{pro:1.1.2} enters our arguments only through an explicit form of the Chebotarev density theorem, in the style of Lagarias--Odlyzko~\cite{LO77}. We need one feature beyond the usual statements: a finite set \(\Omega\) of primes that the prime we find must avoid. Throughout this section, let \(L/k\) be a finite Galois extension of number fields with \(G = \operatorname{Gal}(L/k)\), \(n_k = [k:\mathbb{Q}]\), \(n_L = [L:\mathbb{Q}] = |G|n_k\), and let \(S_{\mathrm{ram}} = S_{\mathrm{ram}}(L/k)\) be the set of finite primes of \(k\) ramifying in \(L/k\). For any finite set of places \(S\) of \(k\), write \(S_{\mathrm{fin}}\) for its finite places and \(Q_S := \prod_{v \in S_{\mathrm{fin}}} Nv\) (with \(Q_S = 1\) if \(S_{\mathrm{fin}} = \emptyset\)), where \(Nv := N_{k/\mathbb{Q}}(v)\).

\begin{lemma}[Discriminants]\label{lem:1.2.1}
Let \(L/k\) be a finite Galois extension with \(G = \operatorname{Gal}(L/k)\), unramified outside a finite set of places \(S\) of \(k\). The relative discriminant \(\mathfrak{d}_{L/k}\) and absolute discriminant \(D_L\) satisfy
\[\log N_{k/\mathbb{Q}}(\mathfrak{d}_{L/k}) \le |G|\left(1 - \frac{1}{|G|}\right) \log Q_{S_{\mathrm{ram}}} + n_L \log |G|,\]
\[\log |D_L| \le |G|\log |D_k| + |G|\left(1 - \frac{1}{|G|}\right)\log Q_{S_{\mathrm{ram}}} + n_L \log |G|.\]
In particular, \(\log |D_L| \le |G|\big(\log |D_k| + \log Q_S + n_k \log |G|\big)\).
\end{lemma}

\begin{theorem}[Chebotarev with an avoided set]\label{the:1.2.2}
There exists an absolute, effectively computable constant \(C_{\mathrm{Cheb}} \ge 1\) such that the following hold for every finite Galois extension \(L/k\) of number fields with \(G = \operatorname{Gal}(L/k)\), every nonempty union of conjugacy classes \(C \subseteq G\), and every finite set \(\Omega\) of finite primes of \(k\). Put
\[\mathcal{B}(L/k) := \log |D_k| + \log Q_{S_{\mathrm{ram}}} + n_k \log(|G| + 2) + 2.\]

\begin{enumerate}
\item
  \emph{(Smoothed count.)} Let \(\Phi \in C_c^3([\tfrac{1}{2}, 1])\) be a fixed nonnegative function with \(\int_{1/2}^1 \Phi(u)\,du = 1\) and \(\|\Phi\|_\infty \le 4\). Then for all \(x \ge 16\),
  \[\sum_{\substack{\mathfrak{q} \notin S_{\mathrm{ram}} \cup \Omega \\ \deg_{\mathbb{Q}}(\mathfrak{q}) = 1}} \Phi\!\left(\frac{N\mathfrak{q}}{x}\right) \mathbf{1}_C(\operatorname{Frob}_{\mathfrak{q}})\,\log N\mathfrak{q} = \frac{|C|}{|G|}\,x + O\!\left(\frac{|C|}{|G|}\,x^{1/2}\big(\log|D_L| + n_L\big) + |\Omega|\log x\right),\]
  where the implied constant depends only on \(\Phi\).
\item
  \emph{(Least prime avoiding \(\Omega\).)} There exists a degree-\(1\) prime ideal \(\mathfrak{q}\) of \(k\), unramified in \(L/k\) and not in \(\Omega\), with \(\operatorname{Frob}_{\mathfrak{q}}(L/k) \subseteq C\) and norm
  \[N\mathfrak{q} \le C_{\mathrm{Cheb}}\left[|G|^2\,\mathcal{B}(L/k)^2 \;+\; \frac{|G|}{|C|}\,|\Omega|\log\!\left(\frac{|G|}{|C|}|\Omega| + 2\right)\right].\]
\item
  \emph{(Discriminant form.)} The prime \(\mathfrak{q}\) in (2) can also be chosen with
  \begin{align*}N\mathfrak{q} &\le C_{\mathrm{Cheb}}\left[\big(\log |D_L| + n_L\big)^2 + \frac{|G|}{|C|}\,|\Omega|\log\!\left(\frac{|G|}{|C|}|\Omega| + 2\right)\right] \\ &\le C_{\mathrm{Cheb}}\left[\big(\log |D_L| + n_L\big)^2 + |G|\,|\Omega|\log(|G||\Omega| + 2)\right].\end{align*}
\end{enumerate}
\end{theorem}

The proofs are standard consequences of Theorem~\ref{the:1.1.1}(1) and Proposition~\ref{pro:1.1.2}; we give them in Appendix~\ref{app:chebotarev}.

\begin{remark}\label{rem:1.2.2}
Part~(3) is the bound of Lagarias--Odlyzko~\cite{LO77}, with the set \(\Omega\) avoided. As in~\cite{LO77}, the proof needs the Riemann hypothesis only for Hecke \(L\)-functions of finite order (Theorem~\ref{the:1.1.1}(1) and Proposition~\ref{pro:1.1.2}): Deuring's reduction replaces \(L/k\) by the cyclic extension \(L/L^{\langle\sigma\rangle}\) for one \(\sigma \in C\) (Appendix~\ref{app:chebotarev}). Part~(2) follows from part~(3) and Lemma~\ref{lem:1.2.1}. Explicit constants are known in special cases, by Bach~\cite{Bac90} and Bach--Sorenson~\cite{BaSo96}.
\end{remark}

\section{Lifting through a split elementary abelian layer}\label{sec:lifting}

This section contains the main construction. Given a Galois extension \(K/k\) with group \(H\) and an \(H\)-module \(A \cong \mathbb{F}_p^m\), we lift \(K\) to an \(A \rtimes H\)-extension with prescribed local behavior, adding only a bounded number of auxiliary primes of controlled size (Theorem~\ref{the:1.3.4} and Figure~\ref{fig:lifting-tower}). The criterion for lifting is Poitou--Tate duality (Lemma~\ref{lem:1.3.1}); the new ingredient is a pure-tensor argument that makes the obstruction functional vanish with at most \(m\) Chebotarev primes, however large the dual space of obstructions is.

Let \(k\) be a number field of degree \(d = [k:\mathbb{Q}]\), let \(p\) be a prime, let \(K/k\) be a finite Galois extension with \(H = \operatorname{Gal}(K/k)\), and let \(A\) be a finite \(\mathbb{F}_p[H]\)-module of \(\mathbb{F}_p\)-dimension \(m = \dim_{\mathbb{F}_p} A \ge 1\). Write \(E := A \rtimes H\) for the split semidirect product, \(A' := \operatorname{Hom}_{\mathbb{Z}}(A, \mu_p)\) for the Cartier dual \(G_k\)-module, and let \(K^\sharp := K(\zeta_e)\) for a fixed positive multiple \(e\) of \(p\) (taking \(e = p\) gives \(K^\sharp = K(\zeta_p)\); taking \(e = \exp(G)\) or \(|G|\) enforces \(Nw \equiv 1 \pmod e\) at primes splitting completely in \(K^\sharp\)). Note that \(G_{K^\sharp}\) acts trivially on both \(A\) and \(A'\), and \(K^\sharp/k\) is Galois of degree \(N^\sharp := [K^\sharp : k] \le \varphi(e)|H|\) and absolute degree \(d^\sharp := [K^\sharp : \mathbb{Q}] = N^\sharp d\).

Let \(S\) be any finite set of places of \(k\) containing \(S_\infty \cup S_e \cup S_{\mathrm{ram}}(K/k)\) (so \(K^\sharp/k\) is unramified outside \(S\), and \(S_p \subseteq S_e \subseteq S\)), and let \(S_0 \subseteq S\) be any subset on which local classes \(x = (x_v)_{v \in S_0} \in \bigoplus_{v \in S_0} \widehat{H}^1(k_v, A)\) are prescribed (here \(\widehat{H}^1(k_v, A) = H^1(k_v, A)\) for finite \(v\), and \(\widehat{H}^1(k_v, A)\) is Tate cohomology for archimedean \(v\), which vanishes at complex places and at all archimedean places when \(p\) is odd).

\begin{lemma}[Poitou--Tate criterion]\label{lem:1.3.1}
For any finite set \(T\) of finite places of \(k\) disjoint from \(S\), put \(\Sigma := S \cup T\) and let \(G_\Sigma := \operatorname{Gal}(k_\Sigma/k)\) be the Galois group of the maximal algebraic extension of \(k\) unramified outside \(\Sigma\). Define the dual obstruction space
\[\mathcal{K}(S_0; S, T) := \ker\!\left(H^1(G_S, A') \xrightarrow{\;\operatorname{loc}_{(S \setminus S_0) \cup T}\;} \bigoplus_{v \in (S \setminus S_0) \cup T} \widehat{H}^1(k_v, A')\right).\]
Then:
\begin{enumerate}
\item Under inflation \(\operatorname{inf} : H^1(G_S, A') \hookrightarrow H^1(G_\Sigma, A')\), we have the exact equality
\[\ker\!\left(H^1(G_\Sigma, A') \xrightarrow{\;\operatorname{loc}_{(S \setminus S_0) \cup T}\;} \bigoplus_{v \in (S \setminus S_0) \cup T} \widehat{H}^1(k_v, A')\right) = \operatorname{inf}\big(\mathcal{K}(S_0; S, T)\big).\]
In particular, \(\mathcal{K}(S_0; S, T)\) shrinks monotonically inside the fixed finite group \(H^1(G_S, A')\) as \(T\) grows.
\item A tuple \(x = (x_v)_{v \in S_0} \in \bigoplus_{v \in S_0} \widehat{H}^1(k_v, A)\) lies in the image of \(\operatorname{loc}_{S_0} : H^1(G_\Sigma, A) \to \bigoplus_{v \in S_0} \widehat{H}^1(k_v, A)\) if and only if
\[\lambda_x(\eta) := \sum_{v \in S_0} \operatorname{inv}_v\!\left(x_v \cup \operatorname{loc}_v(\eta)\right) = 0 \qquad \forall\,\eta \in \mathcal{K}(S_0; S, T).\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), let \(\eta \in H^1(G_\Sigma, A')\) satisfy \(\operatorname{loc}_w(\eta) = 0\) for every \(w \in T\). Since \(w \notin S \supseteq S_p \cup S_{\mathrm{ram}}(K/k)\), the inertia group \(I_w \le G_{k_w}\) acts trivially on \(A'\). Because \(\operatorname{loc}_w(\eta) = 0 \in H^1(k_w, A')\), the restriction \(\eta|_{I_w} \in H^1(I_w, A') = \operatorname{Hom}(I_w, A')\) vanishes for every \(w \in T\). Since \(G_S\) is the quotient of \(G_\Sigma\) by the closed normal subgroup generated by the inertia subgroups \(I_w\) (\(w \in T\)) and their conjugates, the inflation--restriction sequence
\[0 \longrightarrow H^1(G_S, A') \xrightarrow{\;\operatorname{inf}\;} H^1(G_\Sigma, A') \longrightarrow \prod_{w \in T} \operatorname{Hom}(I_w, A')\]
is exact. Thus \(\eta \in \operatorname{inf}(H^1(G_S, A'))\), and since \(\operatorname{loc}_v(\eta) = 0\) also for all \(v \in S \setminus S_0\), we obtain \(\eta \in \operatorname{inf}(\mathcal{K}(S_0; S, T))\). The reverse inclusion is immediate.

For (2), since \(\Sigma \supseteq S_\infty \cup S_p\), the Poitou--Tate nine-term exact sequence \cite[Thm.~8.6.10]{NSW08} gives exactness of
\[H^1(G_\Sigma, A) \xrightarrow{\;\operatorname{loc}_\Sigma\;} \bigoplus_{v \in \Sigma} \widehat{H}^1(k_v, A) \xrightarrow{\;\operatorname{loc}_\Sigma^\vee\;} H^1(G_\Sigma, A')^\vee,\]
where \(\operatorname{loc}_\Sigma^\vee((y_v)_{v\in\Sigma})(\eta) = \sum_{v\in\Sigma} \operatorname{inv}_v(y_v \cup \operatorname{loc}_v(\eta))\). Write \(P := \bigoplus_{v \in S_0} \widehat{H}^1(k_v, A)\) and \(Q := \bigoplus_{v \in (S \setminus S_0) \cup T} \widehat{H}^1(k_v, A)\). By finite-dimensional \(\mathbb{F}_p\)-duality, \(x \in P\) extends to \((x, y) \in \ker(\operatorname{loc}_\Sigma^\vee)\) for some \(y \in Q\) if and only if \(\operatorname{loc}_\Sigma^\vee(x, 0)\) vanishes on the subspace of \(\eta \in H^1(G_\Sigma, A')\) satisfying \(\operatorname{loc}_\Sigma^\vee(0, Q)(\eta) = 0\). By nondegeneracy of local Tate duality at every \(v \in (S \setminus S_0) \cup T\), the condition \(\operatorname{loc}_\Sigma^\vee(0, Q)(\eta) = 0\) holds if and only if \(\operatorname{loc}_v(\eta) = 0\) for all \(v \in (S \setminus S_0) \cup T\). By (1), this subspace is precisely \(\operatorname{inf}(\mathcal{K}(S_0; S, T))\), yielding (2).
\end{proof}

\begin{lemma}[The dual space of obstructions]\label{lem:1.3.2}
Retain the notation above, and put \(\Gamma^\sharp := \operatorname{Gal}(K^\sharp/k)\) and
\[\Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A') := \ker\!\left(H^1(\Gamma^\sharp, A') \longrightarrow \prod_{g \in \Gamma^\sharp} H^1(\langle g \rangle, A')\right).\]
\begin{enumerate}
\item The finite-dimensional \(\mathbb{F}_p\)-vector space \(H^1(G_S, A')\) satisfies
\[\dim_{\mathbb{F}_p} H^1(G_S, A') \le m\Big(N^\sharp + d^\sharp + N^\sharp |S_{\mathrm{fin}}| + \operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp})\Big),\]
where \(\operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp}) := \dim_{\mathbb{F}_p} \mathrm{Cl}(\mathcal{O}_{K^\sharp})[p]\) satisfies the elementary Minkowski--Landau bound
\[\operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp}) \le (d^\sharp + 1)\log |D_{K^\sharp}| \le (d^\sharp + 1) N^\sharp \big(\log |D_k| + \log Q_S + d \log N^\sharp\big).\]
\item For every \(\eta \in H^1(G_S, A')\), the restriction \(\operatorname{res}_{K^\sharp}(\eta) \in \operatorname{Hom}(G_{K^\sharp, S_{K^\sharp}}, A')\) satisfies
\[\eta(\tau \sigma \tau^{-1}) = \tau \cdot \eta(\sigma) \qquad \forall\,\tau \in G_S,\;\sigma \in G_{K^\sharp, S_{K^\sharp}}.\]
Consequently, the fixed field \(L_\eta := k_S^{\ker(\operatorname{res}_{K^\sharp}(\eta))}\) is Galois over \(k\), unramified outside \(S\), and of degree \([L_\eta : k] \le N^\sharp p^m\).
\item For every \(\eta \in H^1(\Gamma^\sharp, A') \setminus \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A')\), there exists \(g \in \Gamma^\sharp\) such that for every unramified prime \(w \notin S\) of \(k\) with \(\operatorname{Frob}_w(K^\sharp/k) \in [g]\), one has \(\operatorname{loc}_w(\eta) \neq 0 \in H^1_{\mathrm{unr}}(k_w, A') \subseteq H^1(k_w, A')\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), the inflation--restriction sequence for \(G_{K^\sharp, S_{K^\sharp}} \trianglelefteq G_S\) with quotient \(\Gamma^\sharp\) gives
\[0 \longrightarrow H^1(\Gamma^\sharp, A') \longrightarrow H^1(G_S, A') \xrightarrow{\;\operatorname{res}_{K^\sharp}\;} H^1(G_{K^\sharp, S_{K^\sharp}}, A')^{\Gamma^\sharp}.\]
First, \(\dim_{\mathbb{F}_p} H^1(\Gamma^\sharp, A') \le \dim_{\mathbb{F}_p} Z^1(\Gamma^\sharp, A') \le m |\Gamma^\sharp| = m N^\sharp\). Second, since \(\mu_p \subset K^\sharp\) and \(G_{K^\sharp, S_{K^\sharp}}\) acts trivially on \(A'\), we have \(H^1(G_{K^\sharp, S_{K^\sharp}}, A') \cong H^1(G_{K^\sharp, S_{K^\sharp}}, \mu_p)^m\). Because \(S_{K^\sharp} \supseteq S_{p, K^\sharp} \cup S_{\infty, K^\sharp}\), Kummer theory yields the exact sequence
\[1 \longrightarrow \mathcal{O}_{K^\sharp, S}^\times / (\mathcal{O}_{K^\sharp, S}^\times)^p \longrightarrow H^1(G_{K^\sharp, S_{K^\sharp}}, \mu_p) \longrightarrow \mathrm{Cl}_{K^\sharp, S}[p] \longrightarrow 1.\]
By Dirichlet's \(S\)-unit theorem (noting \(S_{K^\sharp, \mathrm{fin}} \supseteq S_{p, K^\sharp}\) is nonempty and \(\mu(K^\sharp)\) is finite cyclic), \(\dim_{\mathbb{F}_p} (\mathcal{O}_{K^\sharp, S}^\times / (\mathcal{O}_{K^\sharp, S}^\times)^p) \le r_1(K^\sharp) + r_2(K^\sharp) + |S_{K^\sharp, \mathrm{fin}}| \le d^\sharp + N^\sharp |S_{\mathrm{fin}}|\). Moreover, \(\mathrm{Cl}_{K^\sharp, S}\) is a finite abelian quotient of \(\mathrm{Cl}(\mathcal{O}_{K^\sharp})\); for any surjection \(B_1 \twoheadrightarrow B_2\) of finite abelian groups, \(|B_2[p]| = |B_2/pB_2| \le |B_1/pB_1| = |B_1[p]|\), so \(\dim_{\mathbb{F}_p} \mathrm{Cl}_{K^\sharp, S}[p] \le \operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp})\). Combining these estimates gives the first inequality of (1).

For the Minkowski--Landau bound, every ideal class in \(\mathrm{Cl}(\mathcal{O}_{K^\sharp})\) contains an integral ideal of norm at most \(X := |D_{K^\sharp}|^{1/2} \ge 1\), and the number of integral ideals of \(\mathcal{O}_{K^\sharp}\) of norm at most \(X\) is at most \(\sum_{n \le X} \tau_{d^\sharp}(n) \le X(\log X + 1)^{d^\sharp}\) (by induction on \(d^\sharp\), using \(\sum_{a \le X} 1/a \le \log X + 1\)). Taking base-\(p\) logarithms and using \(\log p \ge \log 2\) and \(\log(u + 1) \le u\) for all \(u \ge 0\), we obtain
\begin{align*}\operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp}) &\le \log_p |\mathrm{Cl}(\mathcal{O}_{K^\sharp})| \le \frac{1}{\log 2}\left(\frac{1}{2}\log |D_{K^\sharp}| + d^\sharp \log\Big(\frac{1}{2}\log |D_{K^\sharp}| + 1\Big)\right) \\ &\le \frac{d^\sharp + 1}{2\log 2}\log |D_{K^\sharp}| \le (d^\sharp + 1)\log |D_{K^\sharp}|.\end{align*}
Substituting Lemma~\ref{lem:1.2.1} for \(K^\sharp/k\) (unramified outside \(S\)) completes the proof of (1).

For (2), since \(G_{K^\sharp, S_{K^\sharp}} \trianglelefteq G_S\) acts trivially on \(A'\), for any \(\tau \in G_S\) and \(\sigma \in G_{K^\sharp, S_{K^\sharp}}\) the cocycle identity gives
\[\eta(\tau \sigma \tau^{-1}) = \eta(\tau) + \tau\cdot \eta(\sigma) + \tau\sigma\cdot \eta(\tau^{-1}) = \eta(\tau) + \tau\cdot \eta(\sigma) + \tau\cdot \eta(\tau^{-1}) = \tau\cdot \eta(\sigma),\]
using \(\tau \cdot \eta(\tau^{-1}) = -\eta(\tau)\) from \(0 = \eta(1) = \eta(\tau\tau^{-1})\). Hence \(\ker(\operatorname{res}_{K^\sharp}(\eta))\) is normal in \(G_S\), so \(L_\eta/k\) is Galois, unramified outside \(S\), and \([L_\eta : K^\sharp] = |\operatorname{im}(\operatorname{res}_{K^\sharp}(\eta))| \le |A'| = p^m\).

For (3), pick \(g \in \Gamma^\sharp\) with \(\eta|_{\langle g \rangle} \neq 0 \in H^1(\langle g \rangle, A')\). For any unramified prime \(w \notin S\) with \(\operatorname{Frob}_w(K^\sharp/k) \in [g]\), choosing a prime of \(K^\sharp\) above \(w\) with Frobenius \(g\) identifies \(H^1_{\mathrm{unr}}(k_w, A') = H^1(\widehat{\mathbb{Z}}, A') = A'/(g-1)A'\) (where \(1 \in \widehat{\mathbb{Z}}\) acts as \(g\)), and inflation \(H^1(\langle g \rangle, A') = \ker(N_g)/(g-1)A' \hookrightarrow A'/(g-1)A'\) (where \(N_g := \sum_{j=0}^{|\langle g \rangle|-1} g^j\) is the norm operator) is injective, so \(\operatorname{loc}_w(\eta) \neq 0\).
\end{proof}

\begin{definition}[\(\Sha^1_{\mathrm{cyc}}\)-compatibility]\label{def:1.3.3}
A local tuple \(x = (x_v)_{v \in S_0} \in \bigoplus_{v \in S_0} \widehat{H}^1(k_v, A)\) is called \emph{\(\Sha^1_{\mathrm{cyc}}\)-compatible} (relative to \(K^\sharp/k\) and \(S\)) if
\[\sum_{v \in S_0} \operatorname{inv}_v\!\left(x_v \cup \operatorname{loc}_v(\eta)\right) = 0 \qquad \forall\,\eta \in \mathcal{K}(S_0; S, \emptyset) \cap \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A').\]
\end{definition}

\begin{remark}\label{rem:1.3.3}
Every unramified place \(w \notin S\) has cyclic decomposition group in \(\Gamma^\sharp\), so every \(\eta \in \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A')\) satisfies \(\operatorname{loc}_w(\eta) = 0\) for all \(w \notin S\). Hence \(\Sha^1_{\mathrm{cyc}}\)-compatibility is necessary for \(x\) to lift to \(H^1(G_{S \cup T}, A)\), for any finite set \(T\) disjoint from \(S\). It holds automatically for every tuple \(x\) in each of the following cases:
\begin{enumerate}
\item[(a)] \(\Gamma^\sharp\) has cyclic Sylow \(p\)-subgroups; in particular, whenever \(e = p\) and \(H\) has cyclic Sylow \(p\)-subgroups, since \([K(\zeta_p):K] \mid (p-1)\) is coprime to \(p\);
\item[(b)] \(A'\) has trivial \(\Gamma^\sharp\)-action;
\item[(c)] every \(v \in S_0\) has a decomposition group in \(\Gamma^\sharp\) with cyclic Sylow \(p\)-subgroup; for example, whenever \(e = p\) and every \(v \in S_0\) has a decomposition group in \(H = \operatorname{Gal}(K/k)\) with cyclic Sylow \(p\)-subgroup, including all primes unramified in \(K/k\), even if \(v \mid p\);
\item[(d)] \(e = p\) and \(\zeta_p \notin K\); then \(H^1(\Gamma^\sharp, A') = 0\) by Sah's lemma~\cite{Sah68} (see Remark~\ref{rem:1.4.1}).
\end{enumerate}
\end{remark}

We can now state the main one-layer lifting theorem in its two quantitative regimes.

\begin{theorem}[Lifting through a split layer]\label{the:1.3.4}
Let \(1 \to A \to E \xrightarrow{\pi} H \to 1\) be a split extension with \(A \cong \mathbb{F}_p^m\) as above, let \(\phi : G_S \twoheadrightarrow H\) be a surjective homomorphism corresponding to \(K/k\) (unramified outside \(S \supseteq S_\infty \cup S_e \cup S_{\mathrm{ram}}(K/k)\)), and let \(x = (x_v)_{v \in S_0} \in \bigoplus_{v \in S_0} \widehat{H}^1(k_v, A)\) be a \(\Sha^1_{\mathrm{cyc}}\)-compatible local tuple. Put \(N^\sharp := [K^\sharp : k] \le \varphi(e)|H|\) and \(d^\sharp := N^\sharp d\). Then \(\phi\) admits a surjective global lift realizing \(x\) on \(S_0\) in each of the following two separate quantitative regimes:

\begin{enumerate}
\item
  \emph{(Few primes, uniformly in \(|S|\) and \(k\).)}
  For every \(\varepsilon > 0\), there exist an explicit constant \(C_2(E, e, d, \varepsilon)\), a finite set \(T\) of degree-\(1\) primes of \(k\) disjoint from \(S\), and a surjective global homomorphism \(\tilde{\phi} = (z, \phi) : G_{S \cup T} \twoheadrightarrow A \rtimes H\) lifting \(\phi\) with \(\operatorname{loc}_v(z) = x_v\) for every \(v \in S_0\), such that
  \[|T| \le 2m + m N^\sharp \le 2m + m\varphi(e)|H| \qquad (\text{independent of } |S| \text{ and } k),\]
  every \(w \in T\) satisfies
  \[Nw \le C_2(E, e, d, \varepsilon)\,\big(|D_k|\,Q_S\big)^{\varepsilon}.\]
  More precisely, \(T\) consists of \(m\) surjectivity primes and at most \(m\) pure-tensor primes, all splitting completely in \(K^\sharp\) (hence \(Nw \equiv 1 \pmod e\)), together with a set \(T_{\mathrm{cyc}}\) of at most \(m N^\sharp\) further primes. If \(x\) is orthogonal to all of \(\mathcal{K}(S_0; S, \emptyset) \cap H^1(\Gamma^\sharp, A')\), then \(T_{\mathrm{cyc}} = \emptyset\), so \(|T| \le 2m\) and every \(w \in T\) splits completely in \(K^\sharp\).
\item
  \emph{(Polylogarithmic primes, without Theorem~\ref{the:1.1.1}(2).)}
  Independently, with \(\overline{N} := \varphi(e)|H| \ge N^\sharp\) and \(\overline{d} := \overline{N}\,d \ge d^\sharp\), there exist explicit elementary constants \(C_{\mathrm{cnt}}'(E, e, d) := 2m(\overline{d} + 2)^2 \overline{N} \log(\overline{N} + 2) + m^2 \overline{N}\) and \(C_{\mathrm{pl}}'(E, e, d)\) (polynomial in \(\overline{N}, p^m, d\); the constant \(C_{\mathrm{tor}}\) does not enter), a (possibly different) finite set \(T'\) of degree-\(1\) primes of \(k\) disjoint from \(S\), and a surjective global homomorphism \(\tilde{\phi}' = (z', \phi) : G_{S \cup T'} \twoheadrightarrow A \rtimes H\) lifting \(\phi\) with \(\operatorname{loc}_v(z') = x_v\) for every \(v \in S_0\), such that
  \[|T'| \le m + m\Big(N^\sharp + d^\sharp + N^\sharp(|S_{\mathrm{fin}}| + m) + \operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp})\Big) \le C_{\mathrm{cnt}}'(E, e, d)\,\big(\log(|D_k| Q_S) + 2\big),\]
  and every \(w \in T'\) satisfies
  \[Nw \le C_{\mathrm{pl}}'(E, e, d)\,\big(\log(|D_k| Q_S) + 2\big)^2.\]
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  font=\small,
  >=Stealth,
  field/.style={draw=slateDraw, fill=slateFill, rounded corners=3pt, inner sep=4.5pt, minimum width=1.1cm, align=center, line width=0.85pt},
  newfield/.style={draw=newDraw, fill=newTint, rounded corners=3pt, inner sep=5pt, minimum width=1.2cm, align=center, line width=1.15pt},
  bridge/.style={draw=newDraw, fill=newTint!55!white, rounded corners=4pt, inner sep=5.5pt, align=center, line width=0.95pt},
  primebox/.style={draw=slateDraw!50, fill=slateFill!45!white, rounded corners=3pt, inner sep=5pt, font=\footnotesize, text width=6.10cm, align=flush left, minimum height=1.52cm},
  newprimebox/.style={draw=newDraw, fill=newTint!50!white, rounded corners=3pt, inner sep=5pt, font=\footnotesize, text width=6.10cm, align=flush left, minimum height=1.52cm, line width=0.9pt},
]
  \definecolor{slateDraw}{RGB}{45,78,112}
  \definecolor{slateFill}{RGB}{236,242,248}
  \definecolor{newDraw}{RGB}{20,102,58}
  \definecolor{newTint}{RGB}{228,243,233}
  \definecolor{mutedTxt}{RGB}{70,80,90}

  \node[field] (k) at (0.55,0.0) {$k$};
  \node[font=\scriptsize, text=mutedTxt, anchor=north] at (0.55,-0.42) {degree $d$; local data $x$ on $S_0 \subseteq S$};

  \node[field] (K) at (0.55,1.70) {$K$};
  \draw[slateDraw, line width=0.95pt] (k) -- node[right=3pt, font=\footnotesize] {$H = \operatorname{Gal}(K/k)$} (K);

  \node[field] (Ksharp) at (-4.55,3.40) {$K^\sharp = K(\zeta_e)$};
  \node[field] (F) at (-4.55,6.35) {$F = k_{\widetilde{S}}^{\bigcap_{\theta \in \overline{V}_0}\ker(\theta)}$};

  \draw[slateDraw, line width=0.95pt] (K) -- node[above right=1pt, pos=0.45, font=\scriptsize, text=mutedTxt] {unram.\ outside $S$} (Ksharp);
  \draw[slateDraw, line width=0.95pt] (Ksharp) -- node[right=3pt, pos=0.30, font=\footnotesize, align=left] {$\Gamma = \operatorname{Gal}(F/K^\sharp)$\\[-1pt]{\scriptsize elem.\ ab.\ $p$-group}\\[-1pt]{\scriptsize unram.\ outside $\widetilde{S}$}} (F);

  \draw[slateDraw!80, line width=0.75pt, dashed] (k.west) to[bend left=20] node[below left=1pt, pos=0.52, font=\scriptsize, align=right] {$\Gamma^\sharp = \operatorname{Gal}(K^\sharp/k)$\\$N^\sharp \le \varphi(e)|H|$} (Ksharp.south west);

  \draw[decorate, decoration={brace, amplitude=5.5pt, mirror}, slateDraw, line width=0.9pt]
    (-6.55,6.65) -- (-6.55,-0.15)
    node[midway, left=6pt, align=right, font=\footnotesize] {%
      \textbf{\color{slateDraw}Dual field degree}\\[2pt]
      $[F:k] = N^\sharp|\Gamma|$\\[-1pt]
      $\le C_*(|D_k|Q_S)^{2\delta}$\\[-1pt]
      {\scriptsize $(\delta = \varepsilon/5)$}\\[5pt]
      {\scriptsize Units:}\\[-1pt]
      {\scriptsize $p^{N^\sharp|\widetilde{S}_{\mathrm{fin}}|} \ll Q_S^\delta$}\\[4pt]
      {\scriptsize Torsion (Thm.~\ref{the:1.1.1}(2)):}\\[-1pt]
      {\scriptsize $|\mathrm{Cl}(\mathcal{O}_{K^\sharp})[p]| \ll (|D_k|Q_S)^\delta$}};

  \node[bridge] (PT) at (1.95,6.35) {%
    {\footnotesize\bfseries\color{newDraw} Pure-tensor surjection}\\[2pt]
    $\Gamma \otimes_{\mathbb{F}_p} A \;\twoheadrightarrow\; \overline{V}_0^\vee$\\[2pt]
    {\footnotesize $\sum_{j=1}^m \gamma_j \otimes a_j \;\longmapsto\; \overline{\lambda}_{\tilde{x}}$}\\[3pt]
    {\scriptsize Thm.~\ref{the:1.2.2}(2) on $F/k$: pick $\le m$ primes $w_j \in T_{\mathrm{PT}}$}\\[-1pt]
    {\scriptsize $\operatorname{Frob}_{w_j}(F/k) = [\gamma_j] \subseteq \Gamma \Rightarrow w_j$ splits completely in $K^\sharp$}};

  \node[newfield] (Ktilde) at (8.40,6.35) {$\widetilde{K}$};
  \node[font=\scriptsize, text=newDraw, align=center, anchor=south] at (8.40,6.88) {realizes $x$ on $S_0$,\\[-1pt]unram.\ outside $S \cup T$};

  \draw[newDraw, line width=1.15pt] (K) -- node[below right=2pt, pos=0.45, font=\footnotesize, text=newDraw] {$A \cong \mathbb{F}_p^m$} (Ktilde.south west);

  \draw[newDraw, line width=0.95pt] (k.east) to[bend right=24] node[below right=2pt, pos=0.50, font=\footnotesize, text=newDraw, align=left] {$E = A \rtimes H$\\{\scriptsize $\tilde{\phi} = (z,\phi) : G_{S\cup T} \twoheadrightarrow E$}} (Ktilde.south east);

  \draw[newDraw, line width=1.05pt, ->] (F.east) -- (PT.west);
  \draw[newDraw, line width=1.05pt, ->] (PT.east) -- node[above=2.5pt, font=\scriptsize, text=newDraw] {Lem.~\ref{lem:1.3.1}(2)} node[below=2.5pt, font=\scriptsize, text=newDraw] {$\lambda_{\tilde{x}}|_{\mathcal{K}_T} = 0$} (Ktilde.west);

  \node[font=\footnotesize\bfseries, anchor=west] at (-10.35,-1.20) {Auxiliary prime set $T = U \sqcup T_{\mathrm{cyc}} \sqcup T_{\mathrm{PT}}$ (degree-$1$, disjoint from $S$; $|T| \le 2m + mN^\sharp \le 2m + m\varphi(e)|H|$):};

  \node[primebox, anchor=north west] (pU) at (-10.35,-1.48) {%
    \textbf{1. Surjectivity primes $U$}\\[2pt]
    $|U| = m$; split completely in $K^\sharp$.\\
    $Nu_j \equiv 1 \bmod e$, $Nu_j \ll \mathcal{L}^2$; $z(G_K) = A$.};

  \node[primebox, anchor=north west] (pC) at (-3.55,-1.48) {%
    \textbf{2. Cyclic-inflation primes $T_{\mathrm{cyc}}$}\\[2pt]
    $|T_{\mathrm{cyc}}| \le mN^\sharp$; $Nw \ll \mathcal{L}^2$; kills non-$\Sha^1_{\mathrm{cyc}}$\\
    in $H^1(\Gamma^\sharp,A')$ ($\emptyset$ if $x \perp \mathcal{K}\cap H^1(\Gamma^\sharp,A')$).};

  \node[newprimebox, anchor=north west] (pP) at (3.25,-1.48) {%
    \textbf{\color{newDraw}3. Pure-tensor primes $T_{\mathrm{PT}}$}\\[2pt]
    $|T_{\mathrm{PT}}| \le m$; split completely in $K^\sharp$; kills $\overline{\lambda}_{\tilde{x}}$.\\
    $Nw_j \equiv 1 \bmod e$ and $Nw_j \le C_2(|D_k|Q_S)^\varepsilon$.};
\end{tikzpicture}}
\caption{The Galois field-extension lattice and pure-tensor lifting mechanism of Theorem~\ref{the:1.3.4}(1). Left: the dual obstruction tower $k \subset K \subset K^\sharp \subset F$, whose degree is kept subpolynomial in $|D_k|Q_S$ by the unit bound and Theorem~\ref{the:1.1.1}(2). Center: dualizing $\overline{V}_0 \hookrightarrow \operatorname{Hom}(\Gamma, A')$ represents $\overline{\lambda}_{\tilde{x}}$ by at most $m$ pure tensors $\gamma_j \otimes a_j$, annihilated by at most $m$ Chebotarev primes $w_j \in T_{\mathrm{PT}}$ splitting completely in $K^\sharp$ of norm $\le C_2(|D_k|Q_S)^\varepsilon$. Right: Poitou--Tate duality (Lemma~\ref{lem:1.3.1}(2)), using $\lambda_{\tilde{x}}|_{\mathcal{K}_T} = 0$ on $\mathcal{K}_T := \mathcal{K}(\widetilde{S}_0; \widetilde{S}, T_{\mathrm{cyc}} \cup T_{\mathrm{PT}})$, yields the split lift $\widetilde{K}/k$ with group $E = A \rtimes H$ and bounded auxiliary ramification $T = U \sqcup T_{\mathrm{cyc}} \sqcup T_{\mathrm{PT}}$. Here $\mathcal{L} := \log(|D_k|Q_S) + 2$.}
\label{fig:lifting-tower}
\end{figure}

\begin{proof}
Both parts begin with the same step, which forces surjectivity. Fix an \(\mathbb{F}_p\)-basis \(a_1, \dots, a_m\) of \(A\). Applying Theorem~\ref{the:1.2.2}(2) sequentially \(m\) times to \(K^\sharp/k\) with \(C = \{1\}\) (avoiding \(S_{\mathrm{fin}} \cup \{u_1, \dots, u_{j-1}\}\)), we select \(m\) distinct degree-\(1\) primes \(U = \{u_1, \dots, u_m\}\) disjoint from \(S\), each splitting completely in \(K^\sharp\) and satisfying
\[Nu_j \le C_{\mathrm{Cheb}}\left[(N^\sharp)^2 \mathcal{B}(K^\sharp/k)^2 + N^\sharp(|S_{\mathrm{fin}}|+m)\log\big(N^\sharp(|S_{\mathrm{fin}}|+m)+2\big)\right].\]
Since every finite prime satisfies \(Nv \ge 2\), we have directly \(|S_{\mathrm{fin}}| \le (\log Q_S)/\log 2 \le 2\log Q_S\), and therefore \(Nu_j \ll_{E,e,d} (\log(|D_k| Q_S) + 2)^2\) for each \(1 \le j \le m\). Because \(u_j\) splits completely in \(K^\sharp \supseteq K(\zeta_p)\), we have \(G_{k_{u_j}} \subseteq G_K\) (so \(G_{k_{u_j}}\) acts trivially on \(A\)) and \(Nu_j \equiv 1 \pmod p\); hence the tame quotient \(G_{k_{u_j}}^{\mathrm{tame}}\) admits a homomorphism to \(A\) sending a fixed generator of the tame inertia subgroup \(I_{u_j}^{\mathrm{tame}} \subseteq G_{k_{u_j}}^{\mathrm{tame}}\) to \(a_j \in A\), defining a tamely ramified local class \(x_{u_j} \in H^1(k_{u_j}, A)\). Set \(\widetilde{S}_0 := S_0 \cup U\) and \(\widetilde{S} := S \cup U\), and extend \(x\) to \(\tilde{x} := (x, (x_{u_j})_{j=1}^m)\) on \(\widetilde{S}_0\).

We check that \(\tilde{x}\) preserves \(\Sha^1_{\mathrm{cyc}}\)-compatibility and enforces surjectivity. Because every \(u_j\) splits completely in \(K^\sharp\), every \(\eta \in H^1(\Gamma^\sharp, A')\) satisfies \(\operatorname{loc}_{u_j}(\eta) = 0\), whence \(\operatorname{inv}_{u_j}(x_{u_j} \cup \operatorname{loc}_{u_j}(\eta)) = 0\). Moreover, any \(\eta \in \mathcal{K}(\widetilde{S}_0; \widetilde{S}, \emptyset) \cap \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A')\) lies in \(H^1(\Gamma^\sharp, A')\) and is therefore already unramified at \(U\), so it lies in \(\mathcal{K}(S_0; S, \emptyset) \cap \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A')\), where \(\lambda_{\tilde{x}}(\eta) = \lambda_x(\eta) = 0\). Thus \(\tilde{x}\) remains \(\Sha^1_{\mathrm{cyc}}\)-compatible on \((\widetilde{S}_0, \widetilde{S})\). Furthermore, for any finite set \(T^*\) of primes disjoint from \(\widetilde{S}\) and any global lift \(z \in H^1(G_{\widetilde{S} \cup T^*}, A)\) of \(\tilde{x}\), since \(u_j\) splits completely in \(K\) we have \(I_{u_j} \subseteq G_K\), so \(a_j \in z(I_{u_j}) \subseteq z(G_K)\) for \(1 \le j \le m\); hence \(z(G_K) = A\) and \(\tilde{\phi} = (z, \phi) : G_{\widetilde{S} \cup T^*} \twoheadrightarrow A \rtimes H\) is surjective.

\smallskip\noindent\emph{Proof of part~(1).}
First, eliminate all non-\(\Sha^1_{\mathrm{cyc}}\) classes in \(H^1(\Gamma^\sharp, A')\): note \(\dim_{\mathbb{F}_p} H^1(\Gamma^\sharp, A') \le \dim_{\mathbb{F}_p} Z^1(\Gamma^\sharp, A') \le m N^\sharp\). Applying Lemma~\ref{lem:1.3.2}(3) and Theorem~\ref{the:1.2.2}(2) sequentially at most \(r_0 \le m N^\sharp\) times on \(K^\sharp/k\) (avoiding \(\widetilde{S}_{\mathrm{fin}}\) and previously chosen primes) yields a set \(T_{\mathrm{cyc}}\) of at most \(m N^\sharp\) degree-\(1\) primes, disjoint from \(\widetilde{S}\), each of norm
\[Nw \ll_{E,e,d} \big(\log(|D_k| Q_S) + 2\big)^2,\]
such that
\[\mathcal{K}(\widetilde{S}_0; \widetilde{S}, T_{\mathrm{cyc}}) \cap H^1(\Gamma^\sharp, A') \subseteq \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A').\]
\emph{(If \(x\) is already orthogonal to \(\mathcal{K}(S_0; S, \emptyset) \cap H^1(\Gamma^\sharp, A')\), set \(T_{\mathrm{cyc}} := \emptyset\).)}

Now put \(V_0 := \mathcal{K}(\widetilde{S}_0; \widetilde{S}, T_{\mathrm{cyc}}) \subseteq H^1(G_{\widetilde{S}}, A')\), and let \(\overline{V}_0 := \operatorname{res}_{K^\sharp}(V_0) \subseteq \operatorname{Hom}(G_{K^\sharp, \widetilde{S}_{K^\sharp}}, A')\). We claim that \(\ker(\operatorname{res}_{K^\sharp}) \cap V_0 = V_0 \cap H^1(\Gamma^\sharp, A') \subseteq \ker(\lambda_{\tilde{x}})\). If \(T_{\mathrm{cyc}}\) was constructed by the elimination step above, then \(V_0 \cap H^1(\Gamma^\sharp, A') \subseteq V_0 \cap \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A') \subseteq \ker(\lambda_{\tilde{x}})\) by \(\Sha^1_{\mathrm{cyc}}\)-compatibility. If instead \(T_{\mathrm{cyc}} = \emptyset\) under the orthogonality hypothesis, then every \(\eta \in V_0 \cap H^1(\Gamma^\sharp, A')\) is unramified outside \(S\), and since \(\widetilde{S} \setminus \widetilde{S}_0 = S \setminus S_0\) we have \(\eta \in \mathcal{K}(S_0; S, \emptyset) \cap H^1(\Gamma^\sharp, A')\), while \(\eta\) vanishes at \(U\) because each \(u_j\) splits completely in \(K^\sharp\); hence \(\lambda_{\tilde{x}}(\eta) = \lambda_x(\eta) = 0\). In either case, \(\lambda_{\tilde{x}} : V_0 \to \mathbb{F}_p\) factors through a well-defined functional \(\overline{\lambda}_{\tilde{x}} \in \overline{V}_0^\vee\).

Let \(F := k_{\widetilde{S}}^{\bigcap_{\theta \in \overline{V}_0} \ker(\theta)}\) and \(\Gamma := \operatorname{Gal}(F/K^\sharp)\). By Lemma~\ref{lem:1.3.2}(2), each \(\ker(\theta)\) is normal in \(G_{\widetilde{S}}\), so \(F/k\) is Galois, unramified outside \(\widetilde{S}\), and \(\Gamma\) is a finite elementary abelian \(p\)-group. As in the proof of Lemma~\ref{lem:1.3.2}(1), Kummer theory over \(K^\sharp\) (since \(\mu_p \subset K^\sharp\) and \(\widetilde{S} \supseteq S_p \cup S_\infty\)) gives
\[|\Gamma| \le \big|H^1(G_{K^\sharp, \widetilde{S}_{K^\sharp}}, \mu_p)\big| \le p^{d^\sharp + N^\sharp |\widetilde{S}_{\mathrm{fin}}|}\,\big|\mathrm{Cl}(\mathcal{O}_{K^\sharp})[p]\big|.\]
Fix \(\delta := \varepsilon / 5 > 0\).
\begin{enumerate}
\item[(i)] \emph{(The unit part.)} Set \(R := \lceil p^{N^\sharp / \delta}\rceil\). Since every rational prime has at most \(d\) primes of \(k\) above it, at most \(d R\) finite primes of \(k\) have norm \(\le R\). Every remaining prime in \(S_{\mathrm{fin}}\) has norm \(> R\), so \(Q_S \ge R^{|S_{\mathrm{fin}}| - dR}\), which gives
\[p^{N^\sharp |S_{\mathrm{fin}}|} \le R^{\delta |S_{\mathrm{fin}}|} \le R^{\delta d R}\,Q_S^\delta.\]
As \(|\widetilde{S}_{\mathrm{fin}}| = |S_{\mathrm{fin}}| + m\), we have \(p^{N^\sharp |\widetilde{S}_{\mathrm{fin}}|} \le p^{m N^\sharp} R^{\delta d R}\,Q_S^\delta\).
\item[(ii)] \emph{(The class-group part.)} Choose the integer \(g := \lceil N^\sharp / \delta \rceil\). By Theorem~\ref{the:1.1.1}(2) applied to \(K^\sharp\) (degree \(d^\sharp\), \(\ell = p\)) and Lemma~\ref{lem:1.2.1} applied to \(K^\sharp/k\) (which is unramified outside \(S\)),
\[\big|\mathrm{Cl}(\mathcal{O}_{K^\sharp})[p]\big| \le C_{\mathrm{tor}}\big((d^\sharp + 1)p, g\big)\,|D_{K^\sharp}|^{\frac{1}{g+1}} \le C_{\mathrm{tor}}\big((d^\sharp + 1)p, g\big)\,(N^\sharp)^{d^\sharp/(g+1)}\,\big(|D_k| Q_S\big)^{\delta}.\]
\end{enumerate}

Combining (i) and (ii) (using \(N^\sharp \le \overline{N} = \varphi(e)|H|\) and \(d^\sharp \le \overline{d} = \overline{N}d\)) gives an explicit constant \(C_*(E, e, d, \delta)\) such that
\[[F : k] = N^\sharp |\Gamma| \le C_*(E, e, d, \delta)\,\big(|D_k| Q_S\big)^{2\delta}.\]

Now apply the pure-tensor surjection: fix a primitive \(p\)-th root of unity \(\zeta_p \in \mu_p \subset K^\sharp\) to identify \((A')^\vee = \operatorname{Hom}_{\mathbb{F}_p}(A', \mathbb{F}_p) \cong A\) as \(\mathbb{F}_p\)-vector spaces via \(\zeta_p^{\langle a, f \rangle} = f(a)\). The tautological evaluation map embeds \(\overline{V}_0 \hookrightarrow \operatorname{Hom}_{\mathbb{F}_p}(\Gamma, A') \cong \Gamma^\vee \otimes_{\mathbb{F}_p} A'\); dualizing over \(\mathbb{F}_p\) yields a surjection
\[\Gamma \otimes_{\mathbb{F}_p} A \twoheadrightarrow \overline{V}_0^\vee.\]
With our fixed basis \(a_1, \dots, a_m\) of \(A\), lift \(\overline{\lambda}_{\tilde{x}} \in \overline{V}_0^\vee\) to an element \(\sum_{j=1}^m \gamma_j \otimes a_j \in \Gamma \otimes_{\mathbb{F}_p} A\) (with \(\gamma_j \in \Gamma\)). For each \(j \in \{1, \dots, m\}\) with \(\gamma_j \neq 0\), apply Theorem~\ref{the:1.2.2}(2) to \(F/k\) with conjugacy class \(C_j := [\gamma_j]_{\operatorname{Gal}(F/k)}\) and avoided set \(\Omega_j := \widetilde{S}_{\mathrm{fin}} \cup T_{\mathrm{cyc}} \cup \{w_1, \dots, w_{j-1}\}\) to obtain a degree-\(1\) prime \(w_j \notin \Omega_j\) with \(\operatorname{Frob}_{w_j}(F/k) = C_j\). Let \(T_{\mathrm{PT}}\) be the set of these at most \(m\) primes, and set \(T := U \cup T_{\mathrm{cyc}} \cup T_{\mathrm{PT}}\), so \(|T| \le 2m + m N^\sharp\).

We verify Lemma~\ref{lem:1.3.1}(2) for \(\tilde{x}\) on \((\widetilde{S}_0, \widetilde{S})\) with auxiliary set \(T_{\mathrm{cyc}} \cup T_{\mathrm{PT}}\). Let \(\eta \in \mathcal{K}(\widetilde{S}_0; \widetilde{S}, T_{\mathrm{cyc}} \cup T_{\mathrm{PT}})\). Then:
\begin{enumerate}
\item \(\eta \in \mathcal{K}(\widetilde{S}_0; \widetilde{S}, T_{\mathrm{cyc}}) = V_0\);
\item For each \(w_j \in T_{\mathrm{PT}}\), \(\operatorname{loc}_{w_j}(\eta) = 0 \in H^1(k_{w_j}, A')\). Choosing a prime \(\mathfrak{W}_j \mid w_j\) of \(F\) (equivalently, an embedding \(G_{k_{w_j}} \hookrightarrow G_k\)) whose Frobenius in \(\operatorname{Gal}(F/k)\) equals \(\gamma_j \in \Gamma = \operatorname{Gal}(F/K^\sharp)\), the prime \(w_j\) splits completely in \(K^\sharp\) (hence \(G_{k_{w_j}} \subseteq G_{K^\sharp}\) acts trivially on \(A'\), so \(B^1(G_{k_{w_j}}, A') = 0\), and \(Nw_j \equiv 1 \pmod e\)). Because \(\eta\) is unramified at \(w_j\), \(\operatorname{loc}_{w_j}(\eta)\) lies in \(H^1_{\mathrm{unr}}(k_{w_j}, A') = \operatorname{Hom}(\widehat{\mathbb{Z}}, A') \cong A'\) via evaluation at \(\operatorname{Frob}_{w_j} \mapsto \eta(\gamma_j)\). Thus \(\operatorname{loc}_{w_j}(\eta) = 0\) forces \(\eta(\gamma_j) = 0 \in A'\) for every \(j \in \{1, \dots, m\}\) with \(\gamma_j \neq 0\);
\item Consequently, by the definition of the lift \(\overline{\lambda}_{\tilde{x}} = \sum_{j=1}^m \gamma_j \otimes a_j\),
\[\lambda_{\tilde{x}}(\eta) = \overline{\lambda}_{\tilde{x}}(\operatorname{res}_{K^\sharp}(\eta)) = \sum_{j=1}^m \langle a_j,\; \eta(\gamma_j) \rangle = 0.\]
\end{enumerate}
Hence \(\mathcal{K}(\widetilde{S}_0; \widetilde{S}, T_{\mathrm{cyc}} \cup T_{\mathrm{PT}}) \subseteq \ker(\lambda_{\tilde{x}})\), and Lemma~\ref{lem:1.3.1}(2) produces a global lift \(z \in H^1(G_{S \cup T}, A)\) of \(\tilde{x}\), yielding the surjective homomorphism \(\tilde{\phi} = (z, \phi) : G_{S \cup T} \twoheadrightarrow A \rtimes H\).

Finally, since \(S \supseteq S_p\) implies \(|D_k| Q_S \ge p \ge 2\), we verify the norm bound on every \(w_j \in T_{\mathrm{PT}}\). By Theorem~\ref{the:1.2.2}(2) applied to \(F/k\) (where \(|C_j| \ge 1\), \([F:k] \le C_*(|D_k| Q_S)^{2\delta}\), \(\mathcal{B}(F/k) \le \log|D_k| + \log Q_{\widetilde{S}} + d\log([F:k]+2) + 2 \ll_{E,e,d,\delta} (|D_k|Q_S)^{\delta/2}\), and \(|\Omega_j| \le |S_{\mathrm{fin}}| + 2m + mN^\sharp \ll_{E,e,d,\delta} (|D_k|Q_S)^{\delta/2}\) using the elementary bound \(|S_{\mathrm{fin}}| \le (\log Q_S)/\log 2\)), we obtain
\begin{align*}Nw_j &\le C_{\mathrm{Cheb}}\Big([F:k]^2 \mathcal{B}(F/k)^2 + [F:k]|\Omega_j|\log([F:k]|\Omega_j|+2)\Big) \\ &\le C_2(E, e, d, \varepsilon)\,\big(|D_k| Q_S\big)^{5\delta} = C_2(E, e, d, \varepsilon)\,\big(|D_k| Q_S\big)^{\varepsilon}.\end{align*}
The primes in \(U\) and \(T_{\mathrm{cyc}}\) satisfy the stronger polylogarithmic bound \(\ll_{E,e,d} (\log(|D_k|Q_S) + 2)^2 \ll_{E,e,d,\varepsilon} (|D_k|Q_S)^\varepsilon\), proving (1).

The proof of part~(2) is in Appendix~\ref{app:sequential}.
\end{proof}

\section{Iterated split solvable groups}\label{sec:split}

This section proves Theorem~\ref{thm:B} of the introduction (Theorem~\ref{the:1A}(1) below). An iterated split solvable group is built from elementary abelian layers by split extensions, so Theorem~\ref{the:1.3.4} applies at every layer. The only new point is the compatibility condition (Definition~\ref{def:1.4.1b}): it is formulated so that the compatibility of Definition~\ref{def:1.3.3} holds at every layer, whatever fields the earlier layers produce, and it holds automatically in the cases of Remark~\ref{rem:1.4.1crit}.

\begin{definition}[Iterated split solvable groups]\label{def:1.4.1}
A finite group \(G\) is called \emph{iterated split solvable} of length \(r \ge 1\) if there exists a chain of quotients \(1 = G_0 \twoheadleftarrow G_1 \twoheadleftarrow \cdots \twoheadleftarrow G_r = G\) such that each step fits in a split short exact sequence
\[1 \longrightarrow A_i \longrightarrow G_i \xrightarrow{\;\pi_i\;} G_{i-1} \longrightarrow 1 \qquad (1 \le i \le r),\]
where \(A_i \cong \mathbb{F}_{p_i}^{m_i}\) is a finite elementary abelian \(p_i\)-group (with \(G_{i-1}\)-action).
\end{definition}

Examples include all abelian groups of squarefree exponent; all groups of squarefree order (for example \(D_{2n}\) for odd squarefree \(n\)); \(D_{4n} \cong D_{2n} \times C_2\) for odd squarefree \(n\), and \(D_8 = V_4 \rtimes C_2\); the groups \(S_3\), \(A_4\), \(S_4\); all solvable groups with elementary abelian Sylow subgroups, by Gasch\"utz's theorem~\cite{Gas52}, including the Frobenius groups \(\mathbb{F}_q \rtimes H\) with \(H\) iterated split solvable; all split metabelian groups whose kernel and quotient have squarefree exponent; and all iterated wreath products \(A \wr H\) with \(A\) elementary abelian and \(H\) iterated split solvable.

Let \(k\) be a number field of degree \(d = [k:\mathbb{Q}]\), let \(S_0\) be a finite set of places of \(k\), and let \(\psi = (\psi_v : G_{k_v} \to G)_{v \in S_0}\) be a tuple of local continuous homomorphisms, corresponding to local \(G\)-\'etale algebras \((L_v/k_v)_{v \in S_0}\) (each \(L_v \cong \prod^{[G:D_v]} F_v\) with \(\operatorname{Gal}(F_v/k_v) = D_v := \operatorname{im}(\psi_v)\) and relative local discriminant norm \(N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v}) := N_{k/\mathbb{Q}}(\mathfrak{d}_{F_v/k_v})^{|G|/|D_v|}\)). For each \(i \in \{1, \dots, r\}\), writing \(\psi_{v,i} := \operatorname{proj}_{G_i} \circ \psi_v\), the splitting \(G_i = A_i \rtimes G_{i-1}\) represents \(\psi_{v,i}\) uniquely as a pair \((x_{i,v}, \psi_{v,i-1})\) with \(x_{i,v} \in Z^1(G_{k_v}, A_i)\) (defining a class \([x_{i,v}] \in \widehat{H}^1(k_v, A_i)\) for the \(G_{k_v}\)-action via \(\psi_{v,i-1}\)). Write \(\chi_{p_i} : G_k \twoheadrightarrow \operatorname{Gal}(k(\zeta_{p_i})/k) \hookrightarrow \mathbb{F}_{p_i}^\times\) for the mod-\(p_i\) cyclotomic character and \(\Psi_{v,i} := (\psi_{v,i-1}, \chi_{p_i}|_{G_{k_v}}) : G_{k_v} \to G_{i-1} \times \operatorname{Gal}(k(\zeta_{p_i})/k)\).

\begin{definition}[Layerwise compatibility]\label{def:1.4.1b}
We say that \(\psi = (\psi_v)_{v \in S_0}\) is \emph{layerwise \(\Sha^1_{\mathrm{cyc}}\)-compatible} if at each layer \(i \in \{1, \dots, r\}\), for every subgroup \(\Gamma_i' \subseteq G_{i-1} \times \operatorname{Gal}(k(\zeta_{p_i})/k)\) projecting surjectively onto both \(G_{i-1}\) and \(\operatorname{Gal}(k(\zeta_{p_i})/k)\) and containing \(\Psi_{v,i}(G_{k_v})\) for all \(v \in S_0\), every \(\eta \in \Sha^1_{\mathrm{cyc}}(\Gamma_i', A_i')\), and every tuple \((\tilde{g}_v)_{v \in S_0} \in (\Gamma_i')^{S_0}\), written \(\tilde{g}_v = (g_v, c_v)\) with \(g_v \in G_{i-1}\) and \(c_v \in \operatorname{Gal}(k(\zeta_{p_i})/k)\),
\[\sum_{v \in S_0} \chi_{p_i}(c_v)\,\operatorname{inv}_v\!\big([x_{i,v}] \cup [\eta \circ \Psi_{v,i}]\big) = 0.\]
The condition is quantified over all \(\tilde{g}_v\) because the conjugating elements arise only during the construction (proof of Theorem~\ref{the:1A}); \(\tilde{g}_v\) enters only through the scalar \(\chi_{p_i}(c_v)\), because conjugation by \(\tilde{g}_v\) multiplies the pairing \(A_i \times A_i' \to \mu_{p_i}\) by \(\chi_{p_i}(c_v)\).
\end{definition}

\begin{remark}[Sah's lemma]\label{rem:1.4.1}
Suppose \(\ker(\Gamma_i' \twoheadrightarrow G_{i-1}) \neq \{1\}\). (When \(\Gamma_i' = \operatorname{Gal}(K_{i-1}(\zeta_{p_i})/k)\) for a \(G_{i-1}\)-extension \(K_{i-1}/k\), as in the proof of Theorem~\ref{the:1A}, this means \(\zeta_{p_i} \notin K_{i-1}\).) Then any nontrivial \(z = (1, c) \in \ker(\Gamma_i' \twoheadrightarrow G_{i-1})\) is central in \(\Gamma_i'\) and acts on \(A_i' = \operatorname{Hom}(A_i, \mu_{p_i})\) as scalar multiplication by \(u := \chi_{p_i}(c) \in \mathbb{F}_{p_i}^\times \setminus \{1\}\). For any \(\eta \in Z^1(\Gamma_i', A_i')\) and \(\gamma \in \Gamma_i'\), \(\eta(\gamma) + \gamma\cdot\eta(z) = \eta(\gamma z) = \eta(z\gamma) = \eta(z) + u\,\eta(\gamma)\) gives \(\eta(\gamma) = (\gamma - 1)((u-1)^{-1}\eta(z)) \in B^1(\Gamma_i', A_i')\), so \(H^1(\Gamma_i', A_i') = 0\) identically (Sah's lemma~\cite{Sah68}). Hence the condition is vacuous unless \(\Gamma_i' \xrightarrow{\sim} G_{i-1}\) is an isomorphism (in the setting above, \(\zeta_{p_i} \in K_{i-1}\)), in which case \(c_v\) is uniquely determined by \(g_v\), and the sum reduces to \(\sum_v \operatorname{inv}_v([x_{i,v}] \cup [\eta \circ \Psi_{v,i}]) = 0\) whenever \(p_i = 2\) or \(\mu_{p_i} \subset k\).\end{remark}

\begin{remark}[Automatic compatibility]\label{rem:1.4.1crit}
Layerwise \(\Sha^1_{\mathrm{cyc}}\)-compatibility holds automatically for every local tuple \((\psi_v)_{v \in S_0}\) whenever, for each \(i = 1, \dots, r\), at least one of the following holds:
\begin{itemize}
\item[(a)] \(G_{i-1}\) has cyclic Sylow \(p_i\)-subgroups \emph{(since \(|\ker(\Gamma_i' \to G_{i-1})| \mid (p_i - 1)\) is coprime to \(p_i\), \(\Gamma_i'\) then has cyclic Sylow \(p_i\)-subgroups, forcing \(\Sha^1_{\mathrm{cyc}}(\Gamma_i', A_i') = 0\); this holds in particular whenever \(p_i \nmid |G_{i-1}|\), or for \(S_3, A_4, S_4, D_8\), \(D_{2n}\) and \(D_{4n}\) for odd squarefree \(n\), and all squarefree-order groups)};
\item[(b)] \(A_i'\) is a trivial \(\Gamma_i'\)-module \emph{(forcing \(\Sha^1_{\mathrm{cyc}}(\Gamma_i', A_i') = 0\), e.g.~\(p_i = 2\) with \(A_i\) central in \(G_i\), or \(\mu_{p_i} \subset k\) with \(A_i\) central in \(G_i\))};
\item[(c)] every \(v \in S_0\) has a local decomposition group \(\operatorname{im}(\psi_{v,i-1}) \le G_{i-1}\) with cyclic Sylow \(p_i\)-subgroup \emph{(since \(|\ker(\Gamma_i' \to G_{i-1})| \mid (p_i - 1)\) is coprime to \(p_i\), the Sylow \(p_i\)-subgroup \(P_v\) of \(\Psi_{v,i}(G_{k_v}) \le \Gamma_i'\) is cyclic, so restriction--corestriction \(H^1(\Psi_{v,i}(G_{k_v}), A_i') \hookrightarrow H^1(P_v, A_i')\) forces \([\eta \circ \Psi_{v,i}] = 0\) for every \(\eta \in \Sha^1_{\mathrm{cyc}}(\Gamma_i', A_i')\) and every \(v \in S_0\) individually---covering all unramified local prescriptions at arbitrarily many primes \(S_0\), including \(v \mid p_i\), for every iterated split solvable group \(G\))};
\item[(d)] \(G_{i-1}\) admits no surjective homomorphism onto \(\operatorname{Gal}(k(\zeta_{p_i})/k)\) \emph{(since \(\Gamma_i'\) projects surjectively onto both \(G_{i-1}\) and \(\operatorname{Gal}(k(\zeta_{p_i})/k)\), it cannot project isomorphically onto \(G_{i-1}\), forcing \(\ker(\Gamma_i' \twoheadrightarrow G_{i-1}) \neq \{1\}\) and hence \(H^1(\Gamma_i', A_i') = 0\) by Remark~\ref{rem:1.4.1})}.
\end{itemize}
\end{remark}

Iterating Theorem~\ref{the:1.3.4} layer by layer yields our effective Grunwald--Wang theorem for iterated split solvable groups.

\begin{theorem}[Iterated split solvable groups]\label{the:1A}
Let \(G\) be an iterated split solvable group of length \(r\) with elementary abelian layers \(A_i \cong \mathbb{F}_{p_i}^{m_i}\) (\(1 \le i \le r\)), let \(k\) be a number field of degree \(d = [k:\mathbb{Q}]\), let \(S_0\) be any finite set of places of \(k\) with \(Q_{S_0} := \prod_{v \in S_{0,\mathrm{fin}}} Nv\), and let \(\psi = (\psi_v : G_{k_v} \to G)_{v \in S_0}\) be any layerwise \(\Sha^1_{\mathrm{cyc}}\)-compatible local tuple (for instance, any local tuple when one of the criteria of Remark~\ref{rem:1.4.1crit} holds at each layer). Put
\[\Delta_{\min}(k, \psi) := |D_k|^{|G|} \prod_{v \in S_{0,\mathrm{fin}}} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v}), \qquad \mathcal{L}_0^* := \log(|D_k|\,Q_{S_0}) + 2.\]
Then the local tuple \(\psi\) admits a global \(G\)-realization over \(k\) in each of the following two separate effective regimes:

\begin{enumerate}
\item
  \emph{(Near-minimal discriminant, uniformly in \(|S_0|\) and \(k\).)}
  For every \(\varepsilon > 0\), there exist an explicit constant \(C_{\mathrm{unif}}(G, d, \varepsilon)\), a finite set \(T\) of degree-\(1\) tame primes disjoint from \(S_0 \cup S_{|G|}\), and a global Galois extension \(L/k\) with \(\operatorname{Gal}(L/k) \cong G\) whose localizations at every \(v \in S_0\) realize \(\psi_v\) (up to \(G\)-conjugacy), unramified outside \(S_0 \cup S_\infty \cup S_{|G|} \cup T\), such that
  \[|T| \le \sum_{i=1}^r \Big(2 m_i + m_i |G_{i-1}|\,\varphi(p_i)\Big) \le 2|G|\log_2|G| \qquad (\text{independent of } |S_0| \text{ and } k),\]
  and
  \[|D_L| \le C_{\mathrm{unif}}(G, d, \varepsilon)\,\Delta_{\min}(k, \psi)\,\big(|D_k|\,Q_{S_0}\big)^{\varepsilon}.\]
\item
  \emph{(Polylogarithmic auxiliary primes, without Theorem~\ref{the:1.1.1}(2).)}
  Independently, there exist explicit elementary constants \(C_{\mathrm{cnt}}(G, d)\), \(C_{\mathrm{pl}}(G, d)\), and \(C_{\mathrm{disc}}(G, d)\) (depending only on \(G\) and \(d\); the constant \(C_{\mathrm{tor}}\) does not enter), a (possibly different) finite set \(T'\) of degree-\(1\) tame primes disjoint from \(S_0 \cup S_{|G|}\), and a global Galois extension \(L'/k\) with \(\operatorname{Gal}(L'/k) \cong G\) whose localizations at every \(v \in S_0\) realize \(\psi_v\) (up to \(G\)-conjugacy), unramified outside \(S_0 \cup S_\infty \cup S_{|G|} \cup T'\), such that
  \[|T'| \le C_{\mathrm{cnt}}(G, d)\,\mathcal{L}_0^*\,\big(\log(\mathcal{L}_0^* + 2)\big)^{r-1}, \qquad \max_{w \in T'} Nw \le C_{\mathrm{pl}}(G, d)\,(\mathcal{L}_0^*)^2\,\big(\log(\mathcal{L}_0^* + 2)\big)^{2(r-1)},\]
  and
  \[\log |D_{L'}| - \log \Delta_{\min}(k, \psi) \le C_{\mathrm{disc}}(G, d)\,\mathcal{L}_0^*\,\big(\log(\mathcal{L}_0^* + 2)\big)^{r}.\]
  In particular, for a single elementary abelian layer (\(r = 1\), \(G = \mathbb{F}_p^m\)), we have the sharpened count \(|T'| \ll_{G,d} |S_0| + \operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{k(\zeta_p)}) + 1\) and \(\max_{w \in T'} Nw \le C_{\mathrm{pl}}(G, d)(\mathcal{L}_0^*)^2\).
\end{enumerate}
\end{theorem}

Part~(1) of Theorem~\ref{the:1A} contains Theorem~\ref{thm:B} of the introduction.

\begin{proof}[Proof of Theorem~\ref{the:1A}]
Both parts are proved by the same induction on the layers, using Theorem~\ref{the:1.3.4}(1), respectively Theorem~\ref{the:1.3.4}(2), at each step; part~(1) produces \((L, T)\) and part~(2) produces \((L', T')\). Set \(S^{(0)} := S_0 \cup S_\infty \cup S_{|G|}\), so \(Q_{S^{(0)}} \le Q_{S_0} \cdot |G|^d\) and \(|S^{(0)}| \le |S_0| + d(1 + \omega(|G|))\), where \(\omega(n)\) denotes the number of distinct prime divisors of \(n\). We construct inductively for \(i = 0, 1, \dots, r\) a finite set \(T^{(i)}\) of degree-\(1\) primes disjoint from \(S^{(0)}\) (with \(T^{(0)} = \emptyset\), \(S^{(i)} := S^{(0)} \cup T^{(i)}\)) and a surjective homomorphism \(\phi_i : G_{S^{(i)}} \twoheadrightarrow G_i\) whose restriction to \(G_{k_v}\) is \(G_i\)-conjugate to \(\psi_{v,i}\) for every \(v \in S_0\).

The base case \(i = 0\) (\(G_0 = \{1\}\)) is trivial with \(T^{(0)} = \emptyset\) and \(\phi_0 = 1\). Suppose \(\phi_{i-1} : G_{S^{(i-1)}} \twoheadrightarrow G_{i-1}\) has been constructed with fixed field \(K_{i-1}/k\) (unramified outside \(S^{(i-1)}\)) such that for every \(v \in S_0\), \(\phi_{i-1}|_{G_{k_v}} = g_v\,\psi_{v,i-1}\,g_v^{-1}\) for some \(g_v \in G_{i-1}\). Letting \(s_i : G_{i-1} \hookrightarrow G_i\) be the chosen splitting section, conjugate \(\psi_{v,i}\) by \(s_i(g_v) \in G_i\) to obtain \(\psi'_{v,i} := s_i(g_v)\psi_{v,i}s_i(g_v)^{-1}\) (which lies in the same \(G_i\)-conjugacy class and therefore represents the same local \(G_i\)-\'etale algebra \(L_{v,i}/k_v\), while projecting identically onto \(\phi_{i-1}|_{G_{k_v}}\)). Under \(G_i = A_i \rtimes G_{i-1}\), write \(\psi'_{v,i} = (x'_{i,v}, \phi_{i-1}|_{G_{k_v}})\) with \(x'_{i,v} = g_v \cdot x_{i,v} \in Z^1(G_{k_v}, A_i)\), defining a class \([x'_{i,v}] \in H^1(G_{k_v}, A_i) = \widehat{H}^1(k_v, A_i)\) (noting that in degree \(1\), Tate cohomology \(\widehat{H}^1(\mathbb{R}, A_i)\) coincides with ordinary cohomology \(H^1(\mathbb{R}, A_i)\) at real archimedean places).

Let \(\Gamma_i' := \operatorname{Gal}(K_{i-1}(\zeta_{p_i})/k) \subseteq G_{i-1} \times \operatorname{Gal}(k(\zeta_{p_i})/k)\) and \(\Phi_{v,i} := (\phi_{i-1}|_{G_{k_v}}, \chi_{p_i}|_{G_{k_v}}) : G_{k_v} \to \Gamma_i'\). Note that \(\Gamma_i'\) projects surjectively onto both \(G_{i-1}\) and \(\operatorname{Gal}(k(\zeta_{p_i})/k)\). Pick a lift \(\tilde{g}_v = (g_v, c_v) \in \Gamma_i'\) for each \(v \in S_0\); because \(\operatorname{Gal}(k(\zeta_{p_i})/k)\) is abelian, \(\tilde{g}_v^{-1}\Phi_{v,i}\tilde{g}_v = (\psi_{v,i-1}, \chi_{p_i}|_{G_{k_v}}) = \Psi_{v,i}\), so \(\Psi_{v,i}(G_{k_v}) \subseteq \Gamma_i'\). For any \(\eta \in \Sha^1_{\mathrm{cyc}}(\Gamma_i', A_i')\), the cocycle identity gives \(\eta(\Phi_{v,i}(\sigma)) = \eta(\tilde{g}_v \Psi_{v,i}(\sigma) \tilde{g}_v^{-1}) = \tilde{g}_v \cdot \eta(\Psi_{v,i}(\sigma)) + (1 - \Phi_{v,i}(\sigma))\cdot \eta(\tilde{g}_v)\), so \([\operatorname{loc}_v(\eta)] = [\eta \circ \Phi_{v,i}] = [\tilde{g}_v \cdot (\eta \circ \Psi_{v,i})] \in H^1(G_{k_v}, A_i')\). Since the pairing \(A_i \times A_i' \to \mu_{p_i}\) satisfies \((\tilde{g}_v \cdot f)(g_v \cdot a) = \chi_{p_i}(c_v) f(a)\) and scalar multiplication by \(\chi_{p_i}(c_v) \in \mathbb{F}_{p_i}^\times\) commutes with \(G_{k_v}\) on \(\mu_{p_i}\), we obtain
\[\sum_{v \in S_0} \operatorname{inv}_v\!\big([x'_{i,v}] \cup \operatorname{loc}_v(\eta)\big) = \sum_{v \in S_0} \chi_{p_i}(c_v)\,\operatorname{inv}_v\!\big([x_{i,v}] \cup [\eta \circ \Psi_{v,i}]\big) = 0\]
by layerwise \(\Sha^1_{\mathrm{cyc}}\)-compatibility. Thus the conjugated local tuple \(([x'_{i,v}])_{v \in S_0}\) is \(\Sha^1_{\mathrm{cyc}}\)-compatible relative to \(K_{i-1}(\zeta_{p_i})/k\).

Note that \(S^{(i-1)} \supseteq S_\infty \cup S_{p_i} \cup S_{\mathrm{ram}}(K_{i-1}/k)\). Apply Theorem~\ref{the:1.3.4} to the split extension \(1 \to A_i \to G_i \to G_{i-1} \to 1\) with \(e = p_i\) (so \(K_{i-1}^\sharp = K_{i-1}(\zeta_{p_i})\), \(N_i^\sharp \le \varphi(p_i)|G_{i-1}|\)), base ramification set \(S = S^{(i-1)}\), prescribed subset \(S_0 \subseteq S^{(i-1)}\), and local cohomology tuple \(([x'_{i,v}])_{v \in S_0}\). This produces a finite set \(T_i\) of degree-\(1\) primes disjoint from \(S^{(i-1)}\) and a surjective lift \(\phi_i = (z_i, \phi_{i-1}) : G_{S^{(i)}} \twoheadrightarrow G_i\) (where \(T^{(i)} := T^{(i-1)} \cup T_i\) and \(S^{(i)} := S^{(i-1)} \cup T_i\)) such that \([z_i|_{G_{k_v}}] = [x'_{i,v}] \in H^1(G_{k_v}, A_i)\) for every \(v \in S_0\). For each \(v \in S_0\), there thus exists \(b_v \in A_i\) with \(z_i(\sigma) = x'_{i,v}(\sigma) + (1 - \phi_{i-1}(\sigma)) b_v\) for all \(\sigma \in G_{k_v}\), which is the identity \(\phi_i|_{G_{k_v}} = (b_v, 1)\,\psi'_{v,i}\,(b_v, 1)^{-1}\) in \(A_i \rtimes G_{i-1}\). Hence \(\phi_i|_{G_{k_v}}\) is \(G_i\)-conjugate to \(\psi_{v,i}\) for every \(v \in S_0\), closing the inductive step.

At \(i = r\), let \(L := \overline{k}^{\ker(\phi_r)}\) and \(T := T^{(r)}\). Then \(\operatorname{Gal}(L/k) \cong G\), \(L/k\) realizes \(\psi_v\) at every \(v \in S_0\), and \(L/k\) is unramified outside \(S_0 \cup S_\infty \cup S_{|G|} \cup T\). We compute the global discriminant via the tower formula \(|D_L| = |D_k|^{|G|} \prod_{v \text{ fin}} N_{k/\mathbb{Q}}(\mathfrak{d}_{L/k, v})\):
\begin{itemize}
\item For \(v \in S_{0,\mathrm{fin}}\) (tame or wild): the local factor is exact, equal to \(N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v})\).
\item For \(v \in S_{|G|} \setminus S_0\): by the per-place bound in the proof of Lemma~\ref{lem:1.2.1} (Hensel's wild ramification bound), summed over \(v \mid |G|\), the product over all \(v \in S_{|G|} \setminus S_0\) is at most \(|G|^{2 d |G|}\).
\item For every \(w \in T\): since \(w \notin S_{|G|}\), \(L/k\) is tamely ramified at \(w\), so \(w(\mathfrak{d}_{L/k}) = |G|(1 - 1/e_w) \le |G| - 1\), contributing at most \(Nw^{|G|-1}\).
\end{itemize}

Hence, writing \((L, T)\) for the extension and the set of auxiliary primes obtained (\((L, T)\) in part~(1), \((L', T')\) in part~(2)), we have the global discriminant inequality
\begin{equation}|D_L| \le |G|^{2 d |G|}\,\Delta_{\min}(k, \psi)\,\left(\prod_{w \in T} Nw\right)^{|G|-1}. \label{eq:1A-star}\end{equation}

\smallskip\noindent\emph{Proof of part~(1).}
At each layer \(i = 1, \dots, r\), invoke Theorem~\ref{the:1.3.4}(1) with parameter \(\varepsilon_i > 0\) (chosen below). Then \(|T_i| \le t_i := 2m_i + m_i |G_{i-1}|\varphi(p_i)\), so
\[|T| = \sum_{i=1}^r |T_i| \le \sum_{i=1}^r t_i \le 2|G|\log_2|G|\]
(using \(\sum m_i \le \log_2|G|\) and \(2 + |G_{i-1}|\varphi(p_i) \le 2 + |G_i| - 1 \le 2|G|\)). Moreover, every \(w \in T_i\) satisfies \(Nw \le C_2(G_i, p_i, d, \varepsilon_i)(|D_k| Q_{S^{(i-1)}})^{\varepsilon_i}\), hence
\[Q_{S^{(i)}} = Q_{S^{(i-1)}} \prod_{w \in T_i} Nw \le C_2(G_i, p_i, d, \varepsilon_i)^{t_i}\cdot |D_k|^{t_i \varepsilon_i}\cdot Q_{S^{(i-1)}}^{1 + t_i \varepsilon_i}.\]
Multiplying by \(|D_k|\), we obtain the multiplicative recursion
\[|D_k|\,Q_{S^{(i)}} \le B_i\,\big(|D_k|\,Q_{S^{(i-1)}}\big)^{1 + t_i \varepsilon_i}, \qquad B_i := C_2(G_i, p_i, d, \varepsilon_i)^{t_i}.\]
Assume without loss of generality that \(\varepsilon \le 1\) (for \(\varepsilon > 1\), apply the bound for \(\varepsilon = 1\)). Choose \(\varepsilon_1, \dots, \varepsilon_r > 0\) by setting \(\varepsilon_0 := \frac{\varepsilon}{2 r |G| \max_j t_j}\) and \(\varepsilon_i := \varepsilon_0 / 2\) (so \(1 + t_i \varepsilon_i \le 1 + \frac{\varepsilon}{4 r |G|}\), and \(\prod_{i=1}^r (1 + t_i \varepsilon_i) \le \exp(\frac{\varepsilon}{4|G|}) \le 1 + \frac{\varepsilon}{2|G|}\)). Iterating the recursion from \(Q_{S^{(0)}} \le |G|^d Q_{S_0}\) yields
\[\prod_{w \in T} Nw = \frac{Q_{S^{(r)}}}{Q_{S^{(0)}}} \le \frac{|D_k| Q_{S^{(r)}}}{|D_k| Q_{S^{(0)}}} \le B(G, d, \varepsilon)\,\big(|D_k|\,Q_{S_0}\big)^{\frac{\varepsilon}{|G|-1}},\]
and substituting into \eqref{eq:1A-star} proves part~(1).

Part~(2) is proved in Appendix~\ref{app:sequential}.
\end{proof}

\begin{remark}[Minimality, and the two regimes cannot be combined]\label{rem:1A}
By the discriminant tower formula, every global \(G\)-extension \(L/k\) realizing \(\psi\) at \(S_0\) satisfies \(|D_L| \ge \Delta_{\min}(k, \psi)\). Thus part~(1) produces a realization \((L, T)\) that meets this lower bound up to a factor \(C_{\mathrm{unif}}(G,d,\varepsilon)\,(|D_k|Q_{S_0})^\varepsilon\), uniformly in \(|S_0|\) and \(k\), with \(O_G(1)\) extra tame primes. Part~(2) independently produces a realization \((L', T')\) with polylogarithmic auxiliary primes and \(\log|D_{L'}| - \log\Delta_{\min}(k,\psi) \ll_{G,d} \mathcal{L}_0^* (\log(\mathcal{L}_0^*+2))^r\), with elementary constants that use only Theorem~\ref{the:1.1.1}(1).

In general, no single pair \((L, T)\) has both \(O_G(1)\) auxiliary primes, as in part~(1), and auxiliary primes of polylogarithmic norm, as in part~(2). Let \(G = C_2\) and \(k = \mathbb{Q}(\sqrt{-P})\), where \(P\) is the product of the first \(t\) primes \(p_1, \dots, p_t \equiv 1 \pmod 4\), so that \(|D_k| = 4P\) and \(\log|D_k| = O(t\log(t+2))\). By genus theory, \(F := k(\sqrt{p_1}, \dots, \sqrt{p_t})\) is unramified over \(k\) with \(\operatorname{Gal}(F/k) \cong V := (\mathbb{Z}/2\mathbb{Z})^t\), and the Artin map gives a surjection \(\mathrm{Cl}(\mathcal{O}_k)/2\mathrm{Cl}(\mathcal{O}_k) \twoheadrightarrow V\). By Theorem~\ref{the:1.2.2}(2) applied to \(F/k\) with \(\Omega = S_2\), each \(\sigma \in V\) is the image of the class of an odd degree-\(1\) prime \(v_\sigma\) of \(k\) with \(\log Nv_\sigma = O(\log|D_k|)\) (so \(\mathcal{L}_0^* = O(\log|D_k| + 2)\)). Fix \(\sigma\) and prescribe a ramified quadratic extension at \(S_0 = \{v_\sigma\}\) (Theorem~\ref{the:1A} applies, by Remark~\ref{rem:1.4.1crit}(a)). A realization \(L = k(\sqrt{a})\), unramified outside \(\{v_\sigma\} \cup S_2 \cup S_\infty \cup T\), has \((a) = \mathfrak{a}^2\, v_\sigma\, \mathfrak{b}\) with \(\mathfrak{b}\) supported on \(S_2 \cup T\), so \(\sigma\) lies in the \(\mathbb{F}_2\)-span of the images in \(V\) of the primes in \(S_2 \cup T\).

Suppose that \(|T| \le c\) and \(Nw \le X := c\,(\log|D_k| + 2)^2\) for every \(w \in T\), for a constant \(c \ge 1\). Since \(|S_2| = 1\) and \(k\) has at most \(2X\) primes of norm at most \(X\), all such spans together contain at most \(2(1 + 2X)^{c}\) elements of \(V\), fewer than \(|V| = 2^t\) for large \(t\). So for some \(\sigma\), no realization of the datum at \(v_\sigma\) has both properties.
\end{remark}

\section{Annihilating the global obstruction}\label{sec:obstruction}

This section shows how to kill the global obstruction \(\xi \in \Sha^2\) to lifting through a non-split layer with at most \(m\) auxiliary primes (Theorem~\ref{the:2.3}). The auxiliary primes split completely in \(L_0 = K(\zeta_M)\), so they cannot see the part of \(\Sha^1\) inflated from \(\operatorname{Gal}(L_0/k)\); Lemma~\ref{lem:2.1} shows that this part vanishes under a cyclotomic disjointness condition.

Throughout Sections~\ref{sec:obstruction}--\ref{sec:varying}, \(k\) is a number field of degree \(d = [k:\mathbb{Q}]\), the notation \(S_{\mathrm{fin}}\), \(S_\infty\), \(S_m\), \(Q_S\), \(G_S\) is that of Sections~\ref{sec:intro}--\ref{sec:lifting} (with \(Q_S = 1\) if \(S_{\mathrm{fin}} = \emptyset\)), and local discriminant norms \(N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v})\) are defined as in Section~\ref{sec:split}. For a finite \(G_S\)-module \(N\) we write
\[\Sha^i_S(k, N) := \ker\!\left(H^i(G_S, N) \xrightarrow{\;\operatorname{loc}_S\;} \bigoplus_{v \in S} \widehat{H}^i(k_v, N)\right) \qquad (i = 1, 2).\]
We use Theorem~\ref{the:1.2.2}(2) in the following form. For a finite Galois extension \(F/k\) with Galois group \(\mathcal{G} = \operatorname{Gal}(F/k)\), a conjugacy class \(C \subseteq \mathcal{G}\), and a finite set \(\Omega\) of finite places of \(k\), put
\[M_{\mathrm{cond}}(F/k) := |\mathcal{G}| \cdot |D_k|^{1/d} \cdot \prod_{q \in \mathcal{P}(F/k)} q,\]
where \(\mathcal{P}(F/k)\) is the set of rational primes divisible by a finite place of \(k\) ramifying in \(F/k\). Since \(\mathcal{B}(F/k) \ll d \log(M_{\mathrm{cond}}(F/k)|\mathcal{G}|d + 3)\), Theorem~\ref{the:1.2.2}(2) gives a finite place \(w \notin \Omega\) of \(k\), unramified in \(F/k\), with \(\operatorname{Frob}_w(F/k) = C\) and
\begin{equation}Nw \;\le\; c_1 \left(|\mathcal{G}|^2 d^2 \big(\log(M_{\mathrm{cond}}(F/k)|\mathcal{G}| d + 3)\big)^2 \;+\; \frac{|\mathcal{G}|}{|C|} (|\Omega| + 1) \log\!\big(|\mathcal{G}|(|\Omega| + 2)\big)\right), \label{eq:2.1}\end{equation}
for an explicit absolute constant \(c_1 > 0\). Theorem~\ref{the:1.1.1}(2) says that for all integers \(d_0, \ell \ge 1\) and \(g \ge 0\) and every number field \(F\) of degree \(d_0\),
\begin{equation}|\mathrm{Cl}(\mathcal{O}_F)[\ell]| \;\le\; C_{\mathrm{tor}}\big((d_0 + 1)\ell, \, g\big) \cdot |D_F|^{1/(g+1)}. \label{eq:2.2}\end{equation}

Let \(K/k\) be a finite Galois extension with Galois group \(H = \operatorname{Gal}(K/k)\), let \(p\) be a rational prime, and let \(A\) be a finite \(\mathbb{F}_p[H]\)-module of \(\mathbb{F}_p\)-dimension \(m = \dim_{\mathbb{F}_p} A \ge 1\). Denote by \(A' := \operatorname{Hom}(A, \mu_p)\) its Cartier dual \(G_k\)-module (\(\dim_{\mathbb{F}_p} A' = m\)). Let \(M \ge 1\) be any positive integer divisible by \(p\) (or \(M = 1\) when \(\mu_p \subset k\)), and put
\[L_0 := K(\zeta_M), \qquad \Pi := \operatorname{Gal}(L_0/k).\]
In either case we have \(\mu_p \subset L_0\), so \(G_{L_0}\) acts trivially on both \(A\) and \(A'\).

\begin{lemma}[Cyclotomic disjointness]\label{lem:2.1}
Suppose \(\mu_p \not\subset k\) and \(K \cap k(\zeta_M) = k\). Then
\[H^1(\Pi, A') = 0.\]
\end{lemma}

\begin{proof}
Because \(K \cap k(\zeta_M) = k\), the natural restriction map yields a direct product decomposition \(\Pi = \operatorname{Gal}(L_0/k) \cong H \times \Gamma_M\), where \(\Gamma_M := \operatorname{Gal}(k(\zeta_M)/k)\) is abelian. Let \(N := \operatorname{Gal}(k(\zeta_M)/k(\zeta_p)) \trianglelefteq \Gamma_M\) and \(Q := \Gamma_M / N \cong \operatorname{Gal}(k(\zeta_p)/k)\). Since \(\mu_p \not\subset k\), the group \(Q\) is nontrivial, and its order divides \(p - 1\), so \(\gcd(|Q|, p) = 1\).

Consider the normal subgroup \(H \times N \trianglelefteq H \times \Gamma_M = \Pi\) with quotient \(Q\). Because \(p A' = 0\) and \(\gcd(|Q|, p) = 1\), we have \(H^1(Q, (A')^{H \times N}) = H^2(Q, (A')^{H \times N}) = 0\), so the inflation--restriction exact sequence gives an isomorphism
\[H^1(\Pi, A') \;\xrightarrow{\;\sim\;}\; H^1(H \times N, A')^Q.\]
Since \(\Gamma_M\) is abelian, conjugation by \(Q\) on \(H \times N\) is trivial. On the other hand, \(Q\) acts trivially on \(A\) (which is inflated from \(H\)) and faithfully on \(\mu_p\) via the cyclotomic character \(\chi_{\mathrm{cyc}} : Q \hookrightarrow \mathbb{F}_p^\times\). Thus each \(\sigma \in Q\) acts on \(A' = \operatorname{Hom}(A, \mu_p)\)---and hence on \(H^1(H \times N, A')\)---by scalar multiplication by \(\chi_{\mathrm{cyc}}(\sigma) \in \mathbb{F}_p^\times\). Choosing \(\sigma \in Q\) with \(\chi_{\mathrm{cyc}}(\sigma) \neq 1\), no nonzero vector in \(H^1(H \times N, A')\) is fixed by \(\sigma\), so \(H^1(H \times N, A')^Q = 0\).
\end{proof}

\begin{remark}[Necessity of \(K \cap k(\zeta_M) = k\)]\label{rem:2.1a}
Even when \(\gcd(|H|\,|A|, |\mu(k)|) = 1\), the hypothesis \(\mu_p \not\subset k\) alone does not force \(H^1(\Pi, A') = 0\) if \(K \cap k(\zeta_M) \neq k\). For example, over \(k = \mathbb{Q}(\sqrt{-7})\) (\(|\mu(k)| = 2\)), take \(p = 7\) (\([k(\zeta_7):k] = 3\), odd), a cyclic degree-\(7\) extension \(K_7/k\) disjoint from \(k(\zeta_7)\), and \(K = k(\zeta_7) \cdot K_7\) with \(H = C_7 \times C_3\), and \(A = \mu_7\) (with \(C_3\) acting by \(\chi_{\mathrm{cyc}}\) and \(C_7\) trivially); then \(A' \cong \mathbb{F}_7\) has trivial \(\Pi\)-action and \(H^1(\Pi, A') = \operatorname{Hom}(\Pi, \mathbb{F}_7) \supseteq \operatorname{Hom}(\operatorname{Gal}(K_7/k), \mathbb{F}_7) \neq 0\). Maintaining the inductive invariant \(K_i \cap k(\zeta_M) = k\) (invariant (I2) in the proof of Theorem~\ref{the:1Bi}) prevents this pathology.
\end{remark}

\begin{lemma}[The field cut out by \(\Sha^1\)]\label{lem:2.2}
Let \(\Sigma\) be a finite set of places of \(k\) containing \(S_\infty \cup S_p \cup S_{\mathrm{ram}}(L_0/k)\). Let
\begin{gather*}U := \operatorname{im}\!\left(\operatorname{res}_{L_0} : \Sha^1_\Sigma(k, A') \longrightarrow \operatorname{Hom}_\Pi(G_{L_0}, A')\right), \\ \mathcal{K}_{\mathrm{inf}}(\Sigma, L_0, A') := \ker\!\left(\operatorname{res}_{L_0}|_{\Sha^1_\Sigma(k, A')}\right) = \Sha^1_\Sigma(k, A') \cap \operatorname{inf}\!\left(H^1(\Pi, A')\right).\end{gather*}
Let \(H_U / L_0\) be the fixed field of \(\bigcap_{\phi \in U} \ker(\phi) \subseteq G_{L_0}\), and put \(\Gamma_U := \operatorname{Gal}(H_U / L_0)\). Then:
\begin{enumerate}
\item \(H_U / k\) is finite Galois, and \(H_U / L_0\) is an everywhere-unramified elementary abelian \(p\)-extension; in particular, \(H_U \subseteq H_p(L_0)\) (the maximal elementary abelian \(p\)-Hilbert class field of \(L_0\)).
\item The degree \([H_U : L_0]\) satisfies
\begin{equation}\label{eq:2.3}\begin{split}[H_U : L_0] \;\le\; |\mathrm{Cl}(\mathcal{O}_{L_0})[p]| \;\le\; \min\!\Big(&C_{\mathrm{tor}}\big(([L_0:\mathbb{Q}] + 1)p, \, g\big) |D_{L_0}|^{1/(g+1)}, \\ &|D_{L_0}|^{1/2} \big(\tfrac12(\log |D_{L_0}| + 2)\big)^{[L_0:\mathbb{Q}]}\Big)\end{split}\end{equation}
for every integer \(g \ge 1\).
\item Since \(H_U / L_0\) is everywhere unramified, we have \(S_{\mathrm{ram}}(H_U / k) = S_{\mathrm{ram}}(L_0 / k)\) and \(|D_{H_U}| = |D_{L_0}|^{[H_U : L_0]}\), and
\begin{equation}M_{\mathrm{cond}}(H_U / k) \;\le\; [H_U : k] \cdot |D_{L_0}|. \label{eq:2.4}\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{enumerate}
\item
  Every \(\eta \in \Sha^1_\Sigma(k, A')\) is unramified outside \(\Sigma\) and locally trivial at every place \(v \in \Sigma\); hence its restriction \(\phi = \operatorname{res}_{L_0}(\eta) \in \operatorname{Hom}_\Pi(G_{L_0}, A')\) is locally trivial at every place of \(L_0\) above \(\Sigma\) and unramified outside \(\Sigma\), hence unramified at every finite and archimedean place of \(L_0\). Since \(p A' = 0\), every \(\phi \in U\) factors through \(\operatorname{Gal}(H_p(L_0) / L_0) \cong \mathrm{Cl}(\mathcal{O}_{L_0}) / p\mathrm{Cl}(\mathcal{O}_{L_0})\). Hence \(\bigcap_{\phi \in U} \ker(\phi) \supseteq \operatorname{Gal}(\overline{k} / H_p(L_0))\), so \(H_U \subseteq H_p(L_0)\). Moreover, since each \(\phi \in U\) is \(\Pi\)-equivariant (\(\phi(\delta g \delta^{-1}) = \delta \cdot \phi(g)\) for all \(\delta \in G_k, g \in G_{L_0}\)), \(\ker(\phi)\) is normal in \(G_k\); thus \(\bigcap_{\phi \in U} \ker(\phi) \trianglelefteq G_k\) and \(H_U / k\) is Galois.
\item
  For any finite abelian group \(B\), \(|B / p B| = |B[p]|\), so \([H_U : L_0] \le [H_p(L_0) : L_0] = |\mathrm{Cl}(\mathcal{O}_{L_0})[p]|\). The first upper bound in \eqref{eq:2.3} is \eqref{eq:2.2} applied to \(F = L_0\) and \(\ell = p\). The second (used in Theorem~\ref{the:2} for varying \(G\)) is the elementary Minkowski--Landau bound from the proof of Lemma~\ref{lem:1.3.2}(1): every ideal class in \(\mathrm{Cl}(\mathcal{O}_{L_0})\) contains an integral ideal of norm at most \(|D_{L_0}|^{1/2}\), and the number of integral ideals of \(L_0\) of norm at most \(X \ge 1\) is at most \(\sum_{n \le X} \tau_{[L_0:\mathbb{Q}]}(n) \le X (\log X + 1)^{[L_0:\mathbb{Q}]}\). With \(X = |D_{L_0}|^{1/2}\) we have \(\log X + 1 = \tfrac12(\log|D_{L_0}| + 2)\), which gives the second bound in~\eqref{eq:2.3}.
\item
  Since \(H_U / L_0\) is unramified at all finite places, \(\mathcal{P}(H_U / k) = \mathcal{P}(L_0 / k)\), and every rational prime \(q \in \mathcal{P}(L_0/k)\) divides \(N_{k/\mathbb{Q}}(\mathfrak{d}_{L_0/k})\), so \(|D_k|^{1/d} \prod_{q \in \mathcal{P}(H_U/k)} q \le |D_k|^{[L_0:k]} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_0/k}) = |D_{L_0}|\), giving \eqref{eq:2.4}. \qedhere
\end{enumerate}
\end{proof}

Combining Lemmas~\ref{lem:2.1} and~\ref{lem:2.2} with the pure-tensor decomposition kills any global \(\Sha^2\)-obstruction using at most \(m\) auxiliary primes.

\begin{theorem}[Killing a \(\Sha^2\)-obstruction with \(m\) primes]\label{the:2.3}
Keep the setup of Lemma~\ref{lem:2.2}, and let \(\xi \in \Sha^2_\Sigma(k, A)\) correspond under the Poitou--Tate duality isomorphism \(\Sha^2_\Sigma(k, A) \xrightarrow{\sim} \Sha^1_\Sigma(k, A')^\vee\) \cite[Thm.~8.6.7]{NSW08} to the \(\mathbb{F}_p\)-linear functional \(\varphi_\xi : \Sha^1_\Sigma(k, A') \to \mathbb{F}_p\). Assume that
\begin{equation}\varphi_\xi\big(\mathcal{K}_{\mathrm{inf}}(\Sigma, L_0, A')\big) = 0 \label{eq:2.5}\end{equation}
\emph{(which holds automatically whenever \(\mu_p \not\subset k\) and \(K \cap k(\zeta_M) = k\), by Lemma~\ref{lem:2.1})}. Let \(\Omega \supseteq \Sigma_{\mathrm{fin}}\) be any finite set of finite places of \(k\) to avoid.

Then there is a set \(T_{\mathrm{obs}} = \{w_1, \dots, w_t\}\) of \(t \le \min\!\big(m,\, \dim_{\mathbb{F}_p} \Gamma_U\big) \le \min\!\big(m,\, \log_2 |\mathrm{Cl}(\mathcal{O}_{L_0})[p]|\big)\) distinct finite places of \(k\), disjoint from \(\Omega\), such that:
\begin{enumerate}
\item \emph{(Complete splitting in \(L_0\).)} Every \(w_j \in T_{\mathrm{obs}}\) splits completely in \(L_0 = K(\zeta_M)\) (in particular, \(Nw_j \equiv 1 \pmod M\) and \(D_{w_j}(K/k) = \{1\}\)).
\item \emph{(Annihilation of \(\xi\).)} Setting \(\Sigma' := \Sigma \cup T_{\mathrm{obs}}\), the inflation of \(\xi\) satisfies
\[\operatorname{inf}_{\Sigma, \Sigma'}(\xi) = 0 \;\in\; \Sha^2_{\Sigma'}(k, A) \;\subseteq\; H^2(G_{\Sigma'}, A).\]
\item \emph{(Norm bounds.)}
\begin{itemize}
\item \emph{(Fixed \(G\).)} For every integer \(g \ge 1\), every \(w_j \in T_{\mathrm{obs}}\) satisfies
\begin{multline}\label{eq:2.6}Nw_j \;\le\; c_2(d, |H|, M, g) \cdot \Big(|D_{L_0}|^{2/(g+1)} \big(\log(|D_{L_0}| + 3)\big)^2 \\ \;+\; |D_{L_0}|^{1/(g+1)} (|\Omega| + t) \log\!\big(|D_{L_0}|(|\Omega| + t + 2)\big)\Big),\end{multline}
where
\begin{multline*}c_2(d, |H|, M, g) := c_1' \, d^2 [L_0:k]^2 \, C_{\mathrm{tor}}\big(([L_0:\mathbb{Q}]+1)p, g\big)^2 \\ \cdot \Big(\log\big(d[L_0:k]\, C_{\mathrm{tor}}(([L_0:\mathbb{Q}]+1)p, g) + 3\big)\Big)^2\end{multline*}
with \(c_1' := 16 c_1\), where \(c_1\) is the constant in \eqref{eq:2.1} (note that \([L_0:k] \le |H|\varphi(M)\) and \(p \le \max(M, d+1)\), so \(c_2\) is bounded in terms of \(d, |H|, M, g\) alone).
In particular, for every \(\varepsilon > 0\) (with implied constant independent of \(m\)),
\begin{equation}Nw_j \;\ll_{d, |H|, M, \varepsilon}\; |D_{L_0}|^{\varepsilon} \cdot \big(1 + |\Omega| \log(|\Omega| + 2)\big). \label{eq:2.7}\end{equation}
\item \emph{(Varying \(G\); only Theorem~\ref{the:1.1.1}(1) is used.)} With an absolute constant \(c_3 > 0\),
\begin{multline}\label{eq:2.8}Nw_j \;\le\; c_3 \, d^2 [L_0:k]^2 \Big(|D_{L_0}| \big(\log|D_{L_0}| + 2\big)^{2[L_0:\mathbb{Q}] + 2} \\ \;+\; |D_{L_0}|^{1/2} \big(\log|D_{L_0}| + 2\big)^{[L_0:\mathbb{Q}] + 1} (|\Omega| + t) \log(|\Omega| + t + 2)\Big).\end{multline}
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
If \(\xi = 0\), take \(T_{\mathrm{obs}} = \emptyset\) (\(t = 0\)). Assume \(\xi \neq 0\).

\emph{Step 1 (Poitou--Tate functoriality on \(\Sigma \subset \Sigma'\)).} For any finite set \(T\) of finite places disjoint from \(\Sigma\), put \(\Sigma' = \Sigma \cup T\). For each \(w \in T\), \(\xi\) is unramified at \(w\), so \(\operatorname{loc}_w(\operatorname{inf}_{\Sigma,\Sigma'}(\xi))\) lies in the image of \(H^2(G_{k_w}^{\mathrm{unr}}, A) \to H^2(k_w, A)\). Since \(G_{k_w}^{\mathrm{unr}} \cong \widehat{\mathbb{Z}}\) has cohomological dimension \(1\), \(H^2(G_{k_w}^{\mathrm{unr}}, A) = 0\); hence \(\operatorname{inf}_{\Sigma, \Sigma'}(\xi) \in \Sha^2_{\Sigma'}(k, A)\). Conversely, any \(\eta \in \Sha^1_{\Sigma'}(k, A')\) is locally trivial (hence unramified) at every \(w \in T\), so
\begin{equation}\Sha^1_{\Sigma'}(k, A') \;=\; \ker\!\left(\Sha^1_\Sigma(k, A') \xrightarrow{\;\operatorname{loc}_T\;} \bigoplus_{w \in T} H^1_{\mathrm{unr}}(k_w, A')\right). \label{eq:2.9}\end{equation}
By functoriality of the Poitou--Tate pairing \cite[Thm.~8.6.7 and Thm.~8.6.10]{NSW08}, \(\operatorname{inf}_{\Sigma, \Sigma'}(\xi) = 0\) in \(\Sha^2_{\Sigma'}(k, A)\) if and only if \(\varphi_\xi\) vanishes on \(\Sha^1_{\Sigma'}(k, A')\).

\emph{Step 2 (Pure-tensor decomposition of rank \(t \le m\)).} By hypothesis \eqref{eq:2.5}, \(\varphi_\xi\) factors through a linear functional \(\bar\varphi_\xi \in U^\vee\), where \(U \hookrightarrow \operatorname{Hom}(\Gamma_U, A') \cong \Gamma_U^\vee \otimes_{\mathbb{F}_p} A'\) (evaluating \(\phi \in U\) on \(\Gamma_U = \operatorname{Gal}(H_U / L_0)\)). Fixing a primitive \(p\)-th root \(\zeta_p \in \mu_p \subset L_0\) to identify \((A')^\vee \cong A\) via \(\zeta_p^{\langle a, f \rangle} = f(a)\) and dualizing over \(\mathbb{F}_p\) yields a surjection
\[\Gamma_U \otimes_{\mathbb{F}_p} A \;\cong\; (\Gamma_U^\vee \otimes_{\mathbb{F}_p} A')^\vee \;\twoheadrightarrow\; U^\vee, \qquad \gamma \otimes a \longmapsto \big(\phi \mapsto \langle a, \phi(\gamma)\rangle\big).\]
Choosing an \(\mathbb{F}_p\)-basis of \(A\) (of size \(m\)) or an \(\mathbb{F}_p\)-basis of \(\Gamma_U\) (of size \(\dim_{\mathbb{F}_p} \Gamma_U \le \log_2 |\mathrm{Cl}(\mathcal{O}_{L_0})[p]|\)), every element of \(\Gamma_U \otimes_{\mathbb{F}_p} A\) can be written as a sum of at most \(\min(m, \dim_{\mathbb{F}_p} \Gamma_U)\) pure tensors. Discarding zero terms, \(\bar\varphi_\xi\) is represented by a sum of \(t \le \min(m, \dim_{\mathbb{F}_p} \Gamma_U)\) pure tensors:
\begin{equation}\varphi_\xi(\eta) \;=\; \sum_{j=1}^t\big\langle a_j,\, \operatorname{res}_{L_0}(\eta)(\gamma_j) \big\rangle \qquad \forall\,\eta \in \Sha^1_\Sigma(k, A'), \label{eq:2.10}\end{equation}
with \(\gamma_1, \dots, \gamma_t \in \Gamma_U \setminus \{1\}\) and \(a_1, \dots, a_t \in A\).

\emph{Step 3 (Chebotarev prime selection and \(\Pi\)-conjugacy invariance).} For each \(j = 1, \dots, t\) sequentially, let \(C_j \subseteq \operatorname{Gal}(H_U / k)\) be the conjugacy class of \(\gamma_j \in \Gamma_U \trianglelefteq \operatorname{Gal}(H_U / k)\). Apply \eqref{eq:2.1} to \(H_U / k\) with conjugacy class \(C_j\) and avoided set \(\Omega_j := \Omega \cup \{w_1, \dots, w_{j-1}\}\) (of size \(\le |\Omega| + t - 1\)) to obtain a finite place \(w_j \notin \Omega_j\) unramified in \(H_U / k\) with \(\operatorname{Frob}_{w_j}(H_U / k) = C_j\).
\begin{itemize}
\item Since \(\gamma_j \in \Gamma_U = \operatorname{Gal}(H_U / L_0) \trianglelefteq \operatorname{Gal}(H_U / k)\), the entire conjugacy class \(C_j\) lies in \(\Gamma_U\), so \(w_j\) splits completely in \(L_0\).
\item Choosing a prime \(\mathfrak{w}_j\) of \(L_0\) above \(w_j\) whose Frobenius in \(\Gamma_U\) equals \(\gamma_j\), every \(\eta \in \Sha^1_{\Sigma'}(k, A')\) (\(\Sigma' = \Sigma \cup \{w_1, \dots, w_t\}\)) satisfies \(\operatorname{loc}_{w_j}(\eta) = 0\) by \eqref{eq:2.9}; restricting to the decomposition group of \(\mathfrak{w}_j\) (which equals \(G_{k_{w_j}} \subseteq G_{L_0}\) since \(w_j\) splits completely in \(L_0\)) yields \(\operatorname{res}_{L_0}(\eta)(\gamma_j) = 0\) for every \(j = 1, \dots, t\).
\item Substituting into \eqref{eq:2.10} gives \(\varphi_\xi(\eta) = 0\) for all \(\eta \in \Sha^1_{\Sigma'}(k, A')\), hence \(\operatorname{inf}_{\Sigma, \Sigma'}(\xi) = 0\) by Step 1.
\end{itemize}

\emph{Step 4 (Norm bounds).} Substituting \(|\operatorname{Gal}(H_U/k)| = [L_0 : k] [H_U : L_0]\) for \(|\mathcal{G}|\), \(|C_j| \ge 1\), \eqref{eq:2.3}, and \eqref{eq:2.4} into \eqref{eq:2.1} yields \eqref{eq:2.6} and \eqref{eq:2.8} directly (for \eqref{eq:2.8}, the factor \(2^{-[L_0:\mathbb{Q}]}\) in the second bound of \eqref{eq:2.3} absorbs the term \([L_0:\mathbb{Q}]\log(\log|D_{L_0}|+2)\) that \(\log|\mathcal{G}|\) contributes). For \eqref{eq:2.7}, choosing \(g = \lceil 4/\varepsilon \rceil\) in \eqref{eq:2.3} gives \(t \le \log_2 |\mathrm{Cl}(\mathcal{O}_{L_0})[p]| \ll_{d, |H|, M, \varepsilon} \log(|D_{L_0}| + 3)\), which is absorbed into the \(|D_{L_0}|^{\varepsilon}\) factor with no dependence on \(m\).
\end{proof}

\section{Cyclically nonsplit solvable groups}\label{sec:nonsplit}

This section treats non-split layers and proves Theorem~\ref{thm:A} of the introduction (Theorem~\ref{the:1Bi} below). The new point is that the auxiliary primes added at earlier layers must remain locally liftable at every later non-split layer (Lemma~\ref{lem:2.4}); the class of cyclically nonsplit groups (Definition~\ref{def:2.5}) is designed to make this automatic.

\begin{lemma}[Cyclic local lifts]\label{lem:2.4}
Let \(G\) be any finite group of exponent \(M = \exp(G)\), let \(\pi : G \twoheadrightarrow H\) be a surjection, and let \(w \nmid M\) be a finite place of \(k\) such that \(Nw \equiv 1 \pmod M\) (equivalently, \(w\) splits completely in \(k(\zeta_M)\)). Let \(\psi : G_{k_w} \to H\) be a tamely ramified homomorphism whose image \(D := \operatorname{im}(\psi) \subseteq H\) is cyclic. Then \(\psi\) lifts to a tamely ramified homomorphism \(\widetilde{\psi} : G_{k_w} \to G\) (\(\pi \circ \widetilde{\psi} = \psi\)) whose image \(\operatorname{im}(\widetilde{\psi}) \subseteq G\) is again cyclic.
\end{lemma}

\begin{proof}
Since \(w \nmid M\) and \(\psi\) is tamely ramified, \(\psi\) factors through the tame quotient \(G_{k_w}^{\mathrm{tame}}\), topologically generated by an inertia generator \(\tau\) and a Frobenius lift \(\sigma\) subject to \(\sigma \tau \sigma^{-1} = \tau^{Nw}\). Let \(h \in H\) be a generator of the cyclic group \(D = \operatorname{im}(\psi)\), and write \(\psi(\tau) = h^{a_1}\) and \(\psi(\sigma) = h^{a_2}\) for integers \(a_1, a_2 \ge 0\). Choose any preimage \(g \in G\) with \(\pi(g) = h\). Since \(M = \exp(G)\), we have \(g^M = 1\), and because \(Nw \equiv 1 \pmod M\),
\[g^{a_2} g^{a_1} g^{-a_2} \;=\; g^{a_1} \;=\; (g^{a_1})^{Nw}.\]
Hence \(\widetilde{\psi}(\tau) := g^{a_1}\), \(\widetilde{\psi}(\sigma) := g^{a_2}\) respects the defining relation of \(G_{k_w}^{\mathrm{tame}}\) (factoring through its finite abelian quotient \(\mathbb{Z}/M\mathbb{Z} \times \mathbb{Z}/M\mathbb{Z}\)), defining a continuous tamely ramified homomorphism \(\widetilde{\psi} : G_{k_w} \to G\) with \(\pi \circ \widetilde{\psi} = \psi\) and cyclic image \(\operatorname{im}(\widetilde{\psi}) \subseteq \langle g \rangle\).
\end{proof}

\begin{definition}[Cyclically nonsplit solvable groups]\label{def:2.5}
A finite solvable group \(G\) is called \emph{cyclically nonsplit} if it admits a normal series
\[1 = G_r \trianglelefteq G_{r-1} \trianglelefteq \dots \trianglelefteq G_1 \trianglelefteq G_0 = G\]
with elementary abelian quotients \(A_i := G_{i-1}/G_i \cong \mathbb{F}_{p_i}^{m_i}\) (\(H_i := G/G_i\); here the quotient \(H_i\) plays the role of \(G_i\) in Definition~\ref{def:1.4.1}) such that for every non-split extension \(1 \to A_j \to H_j \to H_{j-1} \to 1\), every earlier factor \(A_i\) (\(1 \le i < j\)) is cyclic (\(m_i = 1\)).

This class includes:
\begin{enumerate}
\item every finite nilpotent group (in particular, every finite \(p\)-group of arbitrary nilpotency class, since every \(p\)-group admits a central series with \(m_i = 1\) at every step);
\item every finite supersolvable group (including all dihedral, metacyclic, squarefree-order, and prime-field upper-triangular groups \(B_n(\mathbb{F}_p)\) for prime \(p\), since every chief factor has \(m_i = 1\));
\item every iterated split solvable group (including \(S_3, A_4, S_4\), and iterated wreath products of elementary abelian groups, which have no non-split steps);
\item every iterated split extension of arbitrary elementary abelian modules over a supersolvable or nilpotent base (such as \(\mathrm{AGL}_1(\mathbb{F}_q) = \mathbb{F}_q \rtimes \mathbb{F}_q^\times\), \(\mathbb{F}_q^m \rtimes P\) for any \(p\)-group \(P\), and every solvable Frobenius group \(\mathbb{F}_q \rtimes H\) with nilpotent or supersolvable complement \(H\)), as well as every non-split extension of a supersolvable or nilpotent group by an arbitrary elementary abelian module \(A_r \cong \mathbb{F}_{p_r}^{m_r}\).
\end{enumerate}
\end{definition}

\begin{proposition}[One layer]\label{pro:2.6}
Let \(G\) be a finite solvable group of exponent \(M = \exp(G)\), let \(1 \to A \to E \xrightarrow{\pi} H \to 1\) be a quotient step of \(G\) (\(A \cong \mathbb{F}_p^m\)), and let \(K/k\) be a finite Galois extension with \(\bar\phi : G_\Sigma \twoheadrightarrow H = \operatorname{Gal}(K/k)\), ramified outside a finite set \(S^{\mathrm{aug}} \supseteq S_\infty \cup S_{|G|}\) only at a finite set \(T_0\) of finite places disjoint from \(S^{\mathrm{aug}}\). Set \(\Sigma := S^{\mathrm{aug}} \cup T_0\). Let \(L_0 = K(\zeta_{M_0})\) be a finite cyclotomic extension with \(p \mid M_0 \mid M\) (so \(\mu_p \subset L_0\); when \(\mu_p \subset k\) we permit \(M_0 = 1\), i.e., \(L_0 = K\)), let \(L_{\mathrm{disj}} = K(\zeta_{M_1}) \supseteq L_0\) be an auxiliary cyclotomic extension with \(M_0 \mid M_1 \mid M\), and set \(\Pi := \operatorname{Gal}(L_0/k)\). Suppose:
\begin{itemize}
\item[(H1)] \emph{(Local lifts on \(\Sigma\).)} For every \(v \in \Sigma\), a local homomorphism \(\psi_v : G_{k_v} \to E\) lifting \(\bar\phi|_{G_{k_v}} : G_{k_v} \to H\) is given.
\item[(H2)] \emph{(Cyclotomic condition.)} \(H^1(\Pi, A') = 0\).
\end{itemize}

Then there exist a set \(U_{\mathrm{surj}} = \{u_1, \dots, u_m\}\) of \(m\) finite places disjoint from \(\Sigma\), splitting completely in \(L_{\mathrm{disj}}\); a set \(T_{\mathrm{new}} = T_{\mathrm{obs}} \cup T_{\mathrm{loc}}\) of at most \(2m\) finite places (at most \(m\) if \(1 \to A \to E \to H \to 1\) splits) disjoint from \(\Sigma \cup U_{\mathrm{surj}}\); and a surjective global homomorphism \(\phi : G_{\Sigma \cup T_{\mathrm{new}}} \twoheadrightarrow E\) lifting \(\bar\phi\), defining \(K_E/k\) with \(\operatorname{Gal}(K_E/k) = E\), such that:
\begin{enumerate}
\item \emph{(Exact local match on \(\Sigma\).)} For every \(v \in \Sigma\), \(\phi|_{G_{k_v}}\) is \(A\)-conjugate (hence \(E\)-conjugate) to \(\psi_v\); in particular, \(K_E / k\) is unramified outside \(\Sigma \cup T_{\mathrm{new}}\) (and unramified at \(U_{\mathrm{surj}}\)).
\item \emph{(Preserved cyclotomic disjointness.)} If \(K \cap k(\zeta_{M_1}) = k\), then \(K_E \cap k(\zeta_{M_1}) = k\).
\item \emph{(Splitting and cyclic decomposition on \(T_{\mathrm{new}}\).)} Every \(w \in T_{\mathrm{new}}\) splits completely in \(L_0\) (hence satisfies \(Nw \equiv 1 \pmod{M_0}\) and \(D_w(K_E/k) \subseteq A\)); in particular, if \(m = 1\), then \(D_w(K_E/k)\) is cyclic of order dividing \(p\).
\item \emph{(Uniform norm bounds on \(T_{\mathrm{new}}\).)}
\begin{itemize}
\item \emph{(Fixed \(G\).)} For every \(\varepsilon > 0\) and every \(w \in T_{\mathrm{new}}\),
\begin{equation}Nw \;\le\; C_{\mathrm{step}}(|G|, d, \varepsilon) \cdot \big(|D_{L_0}| \cdot Q_\Sigma\big)^{\varepsilon}. \label{eq:2.11}\end{equation}
\item \emph{(Varying \(G\), when \(S^{\mathrm{aug}} = S_{|G|} \cup S_\infty\); only Theorem~\ref{the:1.1.1}(1) is used.)} For every \(w \in T_{\mathrm{new}}\),
\begin{multline}\label{eq:2.12}\log(Nw) \;\le\; \log |D_{L_0}| \\ \;+\; c_4 \, [L_0:\mathbb{Q}] \Big((|T_0| + m + \omega(|G|) + 1)\log(|G| + 2) + \log\log(|D_{L_0}| + Q_{T_0} + 3)\Big),\end{multline}
for an explicit absolute constant \(c_4 > 0\).
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{pro:2.6}]
\emph{Step 1 (Eliminate the global \(\Sha^2\) obstruction).} Let \(\xi \in H^2(G_\Sigma, A)\) be the pullback along \(\bar\phi\) of the extension class \([E] \in H^2(H, A)\). By (H1), \(\operatorname{loc}_v(\xi) = 0\) for all \(v \in \Sigma\), so \(\xi \in \Sha^2_\Sigma(k, A)\). (If \(E \to H\) splits, \(\xi = 0\) and we set \(T_{\mathrm{obs}} = \emptyset\).) Otherwise, Theorem~\ref{the:2.3} applies with \(\Omega = \Sigma_{\mathrm{fin}}\): its hypothesis \eqref{eq:2.5} holds because \(\mathcal{K}_{\mathrm{inf}}(\Sigma, L_0, A') \subseteq \operatorname{inf}(H^1(\Pi, A')) = 0\) by (H2). So there exists a set \(T_{\mathrm{obs}}\) of at most \(m\) finite places disjoint from \(\Sigma\), splitting completely in \(L_0\), such that \(\operatorname{inf}_{\Sigma, \Sigma_1}(\xi) = 0\) in \(H^2(G_{\Sigma_1}, A)\) for \(\Sigma_1 := \Sigma \cup T_{\mathrm{obs}}\). Hence there exists a global homomorphism \(\phi^{(0)} : G_{\Sigma_1} \to E\) lifting \(\bar\phi\).

\emph{Step 2 (Unramified surjectivity and disjointness primes \(U_{\mathrm{surj}}\)).} Applying \eqref{eq:2.1} sequentially \(m\) times to \(L_{\mathrm{disj}} / k\) with \(C = \{1\}\) and avoided set \(\Sigma_{1,\mathrm{fin}} \cup \{u_1, \dots, u_{j-1}\}\), choose \(m\) distinct finite places \(U_{\mathrm{surj}} = \{u_1, \dots, u_m\}\) disjoint from \(\Sigma_1\) splitting completely in \(L_{\mathrm{disj}}\) (hence also in \(L_0 \subseteq L_{\mathrm{disj}}\)), each with
\begin{multline}\label{eq:2.13}Nu_j \;\le\; c_1 \Big([L_{\mathrm{disj}}:k]^2 d^2 (\log(|D_{L_{\mathrm{disj}}}|[L_{\mathrm{disj}}:k]^2 d+3))^2 \\ + [L_{\mathrm{disj}}:k](|\Sigma_{1,\mathrm{fin}}|+m)\log([L_{\mathrm{disj}}:k](|\Sigma_{1,\mathrm{fin}}|+m+2))\Big).\end{multline}
For each \(u_j \in U_{\mathrm{surj}}\), \(\phi^{(0)}\) is unramified at \(u_j\) and \(\bar\phi(\operatorname{Frob}_{u_j}) = 1\), so \(b_j := \phi^{(0)}(\operatorname{Frob}_{u_j}) \in A\). Fixing an \(\mathbb{F}_p\)-basis \(\{a_1, \dots, a_m\}\) of \(A\), define the unramified local cocycle \(x_{u_j} \in H^1_{\mathrm{unr}}(k_{u_j}, A) \cong A\) by \(x_{u_j}(\operatorname{Frob}_{u_j}) := a_j - b_j\). For each \(v \in \Sigma\), since \(\psi_v\) and \(\phi^{(0)}|_{G_{k_v}}\) both lift \(\bar\phi|_{G_{k_v}}\) to \(E\), their ratio defines a local class \(x_v \in \widehat{H}^1(k_v, A)\) with \(\psi_v = x_v \cdot \phi^{(0)}|_{G_{k_v}}\) (up to \(A\)-conjugacy).

\emph{Step 3 (Local matching via pure-tensor dual projection).} Set \(S^* := \Sigma \cup U_{\mathrm{surj}}\); every place of \(S^*\) now carries a local class \(x_v\). Let \(M_{\mathrm{loc}} / L_0\) be the maximal elementary abelian \(p\)-extension of \(L_0\) unramified outside \(S^*_{L_0}\) (including archimedean places of \(L_0\), allowing real-place ramification when \(p = 2\)), with \(\Gamma_{\mathrm{loc}} := \operatorname{Gal}(M_{\mathrm{loc}} / L_0)\). Since \(S^*\) is \(G_k\)-stable, \(M_{\mathrm{loc}} / k\) is finite Galois. Put \(V_0 := \mathcal{K}(S^*; S^*, \emptyset) = H^1(G_{S^*}, A')\) and define the linear functional
\[\lambda_x^* : V_0 \longrightarrow \mathbb{F}_p, \qquad \lambda_x^*(\eta) := \sum_{v \in S^*} \operatorname{inv}_v\!\big(x_v \cup \operatorname{loc}_v(\eta)\big).\]
By (H2), \(\ker(\operatorname{res}_{L_0}|_{V_0}) = V_0 \cap \operatorname{inf}(H^1(\Pi, A')) = 0\). Thus \(\lambda_x^*\) factors through \(V := \operatorname{im}(\operatorname{res}_{L_0} : V_0 \to \operatorname{Hom}(\Gamma_{\mathrm{loc}}, A')) \hookrightarrow \Gamma_{\mathrm{loc}}^\vee \otimes_{\mathbb{F}_p} A'\). As in Step 2 of Theorem~\ref{the:2.3}, \(\lambda_x^*\) lifts to a tensor \(\sum_{j=1}^{t'} \gamma'_j \otimes a'_j \in \Gamma_{\mathrm{loc}} \otimes_{\mathbb{F}_p} A\) of rank \(t' \le m\). Applying \eqref{eq:2.1} to \(M_{\mathrm{loc}} / k\) with conjugacy classes \(C'_j = [\gamma'_j]_{\operatorname{Gal}(M_{\mathrm{loc}}/k)} \subseteq \Gamma_{\mathrm{loc}}\) and avoided set \(\Sigma_{1,\mathrm{fin}} \cup U_{\mathrm{surj}} \cup \{w'_1, \dots, w'_{j-1}\}\), we obtain \(T_{\mathrm{loc}} = \{w'_1, \dots, w'_{t'}\}\) disjoint from \(\Sigma_1 \cup U_{\mathrm{surj}}\), each splitting completely in \(L_0\).

Set \(\Sigma_2 := \Sigma_1 \cup U_{\mathrm{surj}} \cup T_{\mathrm{loc}} = S^* \cup T_{\mathrm{new}}\), where \(T_{\mathrm{new}} := T_{\mathrm{obs}} \cup T_{\mathrm{loc}}\). By Lemma~\ref{lem:1.3.1}(1)--(2) applied to \((S^*; S^*, T_{\mathrm{new}})\), the tuple \((x_v)_{v \in S^*}\) lies in the image of \(\operatorname{loc}_{S^*} : H^1(G_{\Sigma_2}, A) \to \bigoplus_{v \in S^*} \widehat{H}^1(k_v, A)\) if and only if \(\lambda_x^*\) vanishes on \(\mathcal{K}(S^*; S^*, T_{\mathrm{new}}) \subseteq V_0\). For every \(\eta \in \mathcal{K}(S^*; S^*, T_{\mathrm{new}})\), we have \(\operatorname{loc}_{w'_j}(\eta) = 0\) for all \(1 \le j \le t'\); by \(\Pi\)-equivariance (as in Step 3 of Theorem~\ref{the:2.3}), this forces \(\operatorname{res}_{L_0}(\eta)(\gamma'_j) = 0\) for all \(1 \le j \le t'\), hence \(\lambda_x^*(\eta) = 0\). Therefore there exists a global cocycle \(\alpha \in H^1(G_{\Sigma_2}, A)\) with \(\operatorname{loc}_v(\alpha) = x_v\) for every \(v \in S^*\).

\emph{Step 4 (Verification of properties (1)--(3)).} Define \(\phi := \alpha \cdot \phi^{(0)} : G_{\Sigma_2} \to E\).
\begin{itemize}
\item At every \(v \in \Sigma\), \(\phi|_{G_{k_v}}\) is \(A\)-conjugate to \(\psi_v\).
\item At every \(u_j \in U_{\mathrm{surj}}\), both \(\phi^{(0)}\) and \(\alpha\) are unramified (since \(x_{u_j} \in H^1_{\mathrm{unr}}(k_{u_j}, A)\)), so \(\phi\) factors through \(G_{\Sigma \cup T_{\mathrm{new}}}\) and \(\phi(\operatorname{Frob}_{u_j}) = (a_j - b_j) + b_j = a_j \in A\).
\item Since each \(u_j\) splits completely in \(L_{\mathrm{disj}} = K(\zeta_{M_1})\), \(\operatorname{Frob}_{u_j} \in G_{k(\zeta_{M_1})}\). Since \(\phi(G_{\Sigma \cup T_{\mathrm{new}}})\) contains the basis \(\{a_1, \dots, a_m\}\) of \(A = \ker(\pi)\) and \(\pi \circ \phi = \bar\phi\) surjects onto \(H\), \(\phi\) is surjective onto \(E\) in all cases. When in addition \(K \cap k(\zeta_{M_1}) = k\), we have \(\bar\phi(G_{k(\zeta_{M_1})}) = H\); since the elements \(\operatorname{Frob}_{u_j}\) lie in \(G_{k(\zeta_{M_1})}\), the image \(\phi(G_{k(\zeta_{M_1})})\) contains \(A\) and maps onto \(H\), so \(\phi(G_{k(\zeta_{M_1})}) = E\), proving \(K_E \cap k(\zeta_{M_1}) = k\).
\item Every \(w \in T_{\mathrm{new}}\) splits completely in \(L_0 = K(\zeta_{M_0})\), so \(Nw \equiv 1 \pmod{M_0}\) and \(D_w(K_E/k) \subseteq \ker(\pi) = A\) (which is cyclic whenever \(m = 1\)).
\end{itemize}

\emph{Step 5 (Degree, conductor, and norm bounds for \(M_{\mathrm{loc}} / L_0\)).}
Since \(\mu_p \subset L_0\) and \(S^*_{L_0} \supseteq S_{p, L_0} \cup S_{\infty, L_0}\), Kummer theory gives the exact sequence
\[1 \longrightarrow \mathcal{O}_{L_0, S^*}^\times / (\mathcal{O}_{L_0, S^*}^\times)^p \longrightarrow H^1(G_{L_0, S^*}, \mu_p) \longrightarrow \mathrm{Cl}_{L_0, S^*}[p] \longrightarrow 1.\]
By Dirichlet's \(S\)-unit theorem, \(|\mathcal{O}_{L_0, S^*}^\times / (\mathcal{O}_{L_0, S^*}^\times)^p| \le p^{r_1(L_0) + r_2(L_0) + |S^*_{\mathrm{fin}, L_0}|} \le p^{[L_0:\mathbb{Q}] + |S^*_{\mathrm{fin}, L_0}|}\). For the \(S^*\)-class group \(\mathrm{Cl}_{L_0, S^*}\), quotient-torsion monotonicity (for any surjection \(B_1 \twoheadrightarrow B_2\) of finite abelian groups, \(|B_2[p]| = |B_2/pB_2| \le |B_1/pB_1| = |B_1[p]|\), as in the proof of Lemma~\ref{lem:1.3.2}(1)) gives \(|\mathrm{Cl}_{L_0, S^*}[p]| \le |\mathrm{Cl}(\mathcal{O}_{L_0})[p]|\). Therefore
\begin{equation}[M_{\mathrm{loc}} : L_0] \;=\; |H^1(G_{L_0, S^*}, \mu_p)| \;\le\; |\mathrm{Cl}(\mathcal{O}_{L_0})[p]| \cdot p^{[L_0:\mathbb{Q}] + |S^*_{\mathrm{fin}, L_0}|}. \label{eq:2.14}\end{equation}
Furthermore, \(M_{\mathrm{loc}} / L_0\) is ramified at finite places only in \(S^*_{\mathrm{fin}, L_0}\), so
\begin{equation}M_{\mathrm{cond}}(M_{\mathrm{loc}} / k) \;\le\; [M_{\mathrm{loc}} : k] \cdot |D_{L_0}| \cdot Q_{S^*}. \label{eq:2.15}\end{equation}
\begin{itemize}
\item \emph{The bound \eqref{eq:2.11} for fixed \(G\).} Since \(|S^*_{\mathrm{fin}, L_0}| \le [L_0:k] |S^*_{\mathrm{fin}}|\) and by Chebyshev's bound \(\sum_{q \le x} \log q \gg x\) (with at most \(d\) primes of \(k\) above each rational prime \(q\)), the product \(Q_\Sigma\) of the \(|\Sigma_{\mathrm{fin}}|\) finite places in \(\Sigma\) satisfies \(|\Sigma_{\mathrm{fin}}| \ll_d \frac{\log(Q_\Sigma + 3)}{\log\log(Q_\Sigma + 16)}\). Hence \(p^{|S^*_{\mathrm{fin}, L_0}|} \ll_{|G|, d, \varepsilon} Q_\Sigma^{\varepsilon/4}\). Combining this with \eqref{eq:2.2} (taking \(g = \lceil 8/\varepsilon \rceil\)), \eqref{eq:2.13}, \eqref{eq:2.14}, \eqref{eq:2.15}, and \eqref{eq:2.1} yields \(Nw \ll_{|G|, d, \varepsilon} (|D_{L_0}| Q_\Sigma)^\varepsilon\) for every \(w \in T_{\mathrm{loc}}\), and \eqref{eq:2.7} gives the same bound for every \(w \in T_{\mathrm{obs}}\), establishing \eqref{eq:2.11}.
\item \emph{The bound \eqref{eq:2.12} for varying \(G\).} When \(S^{\mathrm{aug}} = S_{|G|} \cup S_\infty\), every place in \(S_{|G|, L_0}\) lies above a rational prime dividing \(|G|\) (at most \([L_0:\mathbb{Q}] \omega(|G|)\) such places of \(L_0\)), while each place in \(T_0 \cup U_{\mathrm{surj}}\) has at most \([L_0:k]\) places of \(L_0\) above it; thus
\[|S^*_{\mathrm{fin}, L_0}| \;\le\; [L_0:\mathbb{Q}] \omega(|G|) + [L_0:k](|T_0| + m) \;\le\; [L_0:\mathbb{Q}] \big(\omega(|G|) + |T_0| + m\big).\]
Write \(n_0 := [L_0:\mathbb{Q}]\) and \(\mathcal{G} := \operatorname{Gal}(M_{\mathrm{loc}}/k)\). Substituting this and the second (Minkowski--Landau) bound of \eqref{eq:2.3} into \eqref{eq:2.14} gives
\begin{multline*}\log|\mathcal{G}| \;\le\; \log[L_0:k] + \tfrac12 \log|D_{L_0}| + n_0 \log\big(\log|D_{L_0}| + 2\big) \\ + n_0\big(1 + \omega(|G|) + |T_0| + m\big)\log p. \tag{\(\ast\)}\end{multline*}
Apply \eqref{eq:2.1} to \(M_{\mathrm{loc}}/k\) with \(|C'_j| \ge 1\) and the avoided set of Step~3, whose size is at most \(|\Sigma_{1,\mathrm{fin}}| + 2m \le |T_0| + d\,\omega(|G|) + 3m\). Taking logarithms in \eqref{eq:2.1}, with \(\log(X+Y) \le \log 2 + \max(\log X, \log Y)\) for its two terms, gives
\begin{multline*}\log(Nw) \;\le\; \log(4c_1) + 2\log d + 2\log|\mathcal{G}| \\ + 2\log\log\big(M_{\mathrm{cond}}(M_{\mathrm{loc}}/k)|\mathcal{G}|d+3\big) + 2\log\big(|T_0| + d\,\omega(|G|) + 3m + 2\big).\end{multline*}
By \eqref{eq:2.15}, \(\log M_{\mathrm{cond}}(M_{\mathrm{loc}}/k) \le \log|\mathcal{G}| + \log|D_{L_0}| + \log Q_{S^*}\), where \(\log Q_{S^*} = \log Q_\Sigma + \log Q_{U_{\mathrm{surj}}}\), \(\log Q_\Sigma \le d\log|G| + \log Q_{T_0}\), and (by \eqref{eq:2.13} and \(\log|D_{L_{\mathrm{disj}}}| \le M_1 \log|D_{L_0}| + n_0 M_1 \log M_1\), noting \(\log(|T_0|+2) \ll \log\log(Q_{T_0}+3)\) since \(Q_{T_0} \ge 2^{|T_0|}\))
\[\log Q_{U_{\mathrm{surj}}} \;\le\; m \max_j \log Nu_j \;\ll\; m\big(\log(n_0|G|+2) + \log\log(|D_{L_0}| + Q_{T_0} + 3)\big).\]
By \eqref{eq:2.15} and \((\ast)\), the double logarithm therefore contributes \(O\big(\log(n_0|G| + 2) + \log\log(|D_{L_0}| + Q_{T_0} + 3)\big)\). Inserting \((\ast)\) into \(2\log|\mathcal{G}|\), using \(p \le |G|\), \(d \le n_0\), \(\log[L_0:k] \le n_0\log(|G|+2)\) and \(\log(\log|D_{L_0}| + 2) \ll \log\log(|D_{L_0}| + Q_{T_0} + 3)\), and absorbing all constants into \(c_4\), we obtain \eqref{eq:2.12} for \(w \in T_{\mathrm{loc}}\).

For \(w \in T_{\mathrm{obs}}\), Step~1 applied Theorem~\ref{the:2.3} with \(\Omega = \Sigma_{\mathrm{fin}}\), so \(|\Omega| + t \le |T_0| + d\,\omega(|G|) + m\); taking logarithms in \eqref{eq:2.8}, the first term contributes \(\log|D_{L_0}| + (2n_0+2)\log(\log|D_{L_0}|+2)\), the second at most \(\tfrac12\log|D_{L_0}| + (n_0+1)\log(\log|D_{L_0}|+2) + 2\log(|T_0| + d\,\omega(|G|) + m + 2)\), and \(\log(2c_3 d^2[L_0:k]^2)\) is absorbed as above, which gives \eqref{eq:2.12} again. \qedhere
\end{itemize}
\end{proof}

\begin{remark}\label{rem:2.6}
(a)~The main case is \(L_{\mathrm{disj}} = L_0\) with \(M_1 = M_0 = M\); Theorem~\ref{the:1Bii} uses \(L_{\mathrm{disj}} \neq L_0\).

(b)~Hypothesis (H2) holds whenever \(\mu_p \not\subset k\) and \(K \cap k(\zeta_{M_0}) = k\), by Lemma~\ref{lem:2.1}.

(c)~\emph{(General form, used only in Remarks~\ref{rem:1Bii-gen} and~\ref{rem:1Bii-dem}.)} Let \(S_{\mathrm{pres}} \subseteq \Sigma\) be a subset containing \(T_0\) on which local lifts are prescribed, and leave the places of \(S_{\mathrm{unp}} := \Sigma \setminus S_{\mathrm{pres}} \subseteq S_{|G|} \cup S_\infty\) unprescribed. With \(\mathcal{K}_{\mathrm{inf}}(\Sigma, L_0, A')\) as in Lemma~\ref{lem:2.2}, put \(\mathcal{K}_{\mathrm{loc}}(S_{\mathrm{pres}}; \Sigma, L_0, A') := \mathcal{K}(S_{\mathrm{pres}}; \Sigma, \emptyset) \cap \operatorname{inf}(H^1(\Pi, A'))\), and replace (H2) by:
\begin{itemize}
\item[(H2a)] \(\varphi_\xi|_{\mathcal{K}_{\mathrm{inf}}(\Sigma, L_0, A')} = 0\) for the pullback obstruction \(\xi = \bar\phi^*([E]) \in \Sha^2_\Sigma(k, A)\);
\item[(H2b)] for one (equivalently, for every) lift \(\phi^{(0)} : G_{\Sigma \cup T_{\mathrm{obs}}} \to E\) of \(\bar\phi\), with \(T_{\mathrm{obs}}\) a finite set of places splitting completely in \(L_0\), and local difference cocycles \(x_v \in \widehat{H}^1(k_v, A)\) satisfying \(\psi_v = x_v \cdot \phi^{(0)}|_{G_{k_v}}\) (\(v \in S_{\mathrm{pres}}\)), the pairing \(\lambda_x(\eta) := \sum_{v \in S_{\mathrm{pres}}} \operatorname{inv}_v(x_v \cup \operatorname{loc}_v(\eta))\) vanishes on \(\mathcal{K}_{\mathrm{loc}}(S_{\mathrm{pres}}; \Sigma, L_0, A')\).
\end{itemize}
Then the proof above gives all conclusions, with (1) on \(S_{\mathrm{pres}}\). In Step~1, (H2a) replaces (H2) as the hypothesis \eqref{eq:2.5} of Theorem~\ref{the:2.3}. In Steps~2--4, local classes \(x_v\) are prescribed only on \(S^*_{\mathrm{pres}} := S_{\mathrm{pres}} \cup U_{\mathrm{surj}}\), and \(V_0 := \mathcal{K}(S^*_{\mathrm{pres}}; S^*, \emptyset)\); an element \(\eta \in V_0 \cap \operatorname{inf}(H^1(\Pi, A'))\) is unramified outside \(\Sigma\) and trivial at every \(u_j\), so it lies in \(\mathcal{K}_{\mathrm{loc}}(S_{\mathrm{pres}}; \Sigma, L_0, A')\) and \(\lambda^*_x(\eta) = \lambda_x(\eta) = 0\) by (H2b). Under (H1) and (H2a), a lift \(\phi^{(0)}\) as in (H2b) exists, by Step~1.

The condition in (H2b) does not depend on the lift. Indeed, every \(\eta \in \mathcal{K}_{\mathrm{loc}}(S_{\mathrm{pres}}; \Sigma, L_0, A')\) is inflated from \(\operatorname{Gal}(L_0/k)\), so it vanishes locally at the places of \(T_{\mathrm{obs}}\), which split completely in \(L_0\); it also vanishes at \(S_{\mathrm{unp}}\) by definition. Thus \(\operatorname{loc}_v(\eta) = 0\) at all \(v \in S_{\mathrm{unp}} \cup T_{\mathrm{obs}}\), and if \(\phi^{(1)} = \beta \cdot \phi^{(0)}\) (\(\beta \in H^1(G_{\Sigma_1}, A)\), \(\Sigma_1 := \Sigma \cup T_{\mathrm{obs}}\)) is another lift, global reciprocity on \(\Sigma_1\) gives \(\sum_{v \in S_{\mathrm{pres}}} \operatorname{inv}_v(\operatorname{loc}_v(\beta) \cup \operatorname{loc}_v(\eta)) = \sum_{v \in \Sigma_1} \operatorname{inv}_v(\operatorname{loc}_v(\beta) \cup \operatorname{loc}_v(\eta)) = 0\).
\end{remark}

Iterating Proposition~\ref{pro:2.6} along a cyclically nonsplit normal series yields our effective Grunwald--Wang theorem for cyclically nonsplit solvable groups.

\begin{theorem}[Cyclically nonsplit groups]\label{the:1Bi}
Let \(k\) be a number field of degree \(d\) and discriminant \(D_k\), and let \(G\) be any finite cyclically nonsplit solvable group (Definition~\ref{def:2.5}; for example, any nilpotent or supersolvable group, or any iterated split solvable group) with \(\gcd(|G|, |\mu(k)|) = 1\); in particular \(|G|\) is odd, since \(-1 \in \mu(k)\). Let \(S\) be any finite set of places of \(k\) (wild and archimedean places permitted), and let \((\psi_v : G_{k_v} \to G)_{v \in S}\) be any family of local homomorphisms (corresponding to local \'etale \(G\)-algebras \((L_v / k_v)_{v \in S}\)).

Then for every \(\varepsilon > 0\), there exists a global Galois extension \(L/k\) with \(\operatorname{Gal}(L/k) \cong G\) such that:
\begin{enumerate}
\item \emph{(Exact local realization at \(S\).)} For every \(v \in S\), the completion \(L \otimes_k k_v\) is \(G\)-isomorphic to \(L_v/k_v\).
\item \emph{(Complete splitting at remaining wild and archimedean places.)} Every place \(v \in (S_{|G|} \cup S_\infty) \setminus S\) splits completely in \(L/k\).
\item \emph{(Bounded auxiliary tame ramification, uniform in \(|S|\) and \(|D_k|\).)} Outside \(S\), \(L/k\) is ramified only at a finite set \(T\) of tame places \(w \notin S \cup S_{|G|} \cup S_\infty\) satisfying
\[|T| \;\le\; 2 \log_2 |G| \qquad (\text{and } |T| \le \log_2 |G| \text{ if } G \text{ is iterated split solvable}),\]
with \(Nw \equiv 1 \pmod{\exp(G)}\) for every \(w \in T\).
\item \emph{(Near-minimal global discriminant.)}
\begin{equation}|D_L| \;\le\; C(G, d, \varepsilon) \cdot \left(|D_k|^{|G|} \prod_{v \in S_{\mathrm{fin}}} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v})\right) \cdot \big(|D_k| Q_S\big)^{\varepsilon}, \label{eq:2.16}\end{equation}
where \(C(G, d, \varepsilon) > 0\) is an explicit effective constant depending only on \((G, d, \varepsilon)\) (independent of \(S\), \(|S|\), and \(k\)).
\end{enumerate}
\end{theorem}

Theorem~\ref{the:1Bi} contains Theorem~\ref{thm:A} of the introduction.

\begin{proof}[Proof of Theorem~\ref{the:1Bi}]
Set \(M := \exp(G)\). Because \(\gcd(|G|, |\mu(k)|) = 1\), we have \(\mu_p \not\subset k\) for every prime \(p \mid |G|\). Augment \(S\) to \(S^{\mathrm{aug}} := S \cup S_{|G|} \cup S_\infty\) by setting \(\psi_v := 1\) (trivial local homomorphism) for every \(v \in (S_{|G|} \cup S_\infty) \setminus S\); note \(Q_{S^{\mathrm{aug}}} \le Q_S \cdot |G|^d\).

Choose a cyclically nonsplit normal series \(1 = G_r \trianglelefteq \dots \trianglelefteq G_0 = G\) with \(A_i = G_{i-1}/G_i \cong \mathbb{F}_{p_i}^{m_i}\) and \(H_i = G/G_i\) (\(\sum_{i=1}^r m_i \le \log_2 |G|\)). Let \(\pi_i : G \twoheadrightarrow H_i\) be the projections. We construct by induction on \(i = 0, 1, \dots, r\) a Galois extension \(K_i / k\) with \(\operatorname{Gal}(K_i / k) = H_i\) and a set \(T_i\) of finite places disjoint from \(S^{\mathrm{aug}}\) satisfying:
\begin{itemize}
\item \emph{(I1)} \(\phi_i|_{G_{k_v}} \sim \pi_i \circ \psi_v\) for all \(v \in S^{\mathrm{aug}}\), and \(K_i / k\) is unramified outside \(S^{\mathrm{aug}} \cup T_i\);
\item \emph{(I2)} \(K_i \cap k(\zeta_M) = k\);
\item \emph{(I3)} \(|T_i| \le 2 \sum_{j=1}^i m_j\), every \(w \in T_i\) satisfies \(Nw \equiv 1 \pmod M\), and if there exists any non-split layer \(j > i\), then \(D_w(K_i / k)\) is cyclic for every \(w \in T_i\);
\item \emph{(I4)} Every \(w \in T_i\) satisfies \(Nw \le C_i(G, d, \varepsilon) (|D_k| Q_S)^{\delta_i}\), where \(\delta_i\) is chosen below.
\end{itemize}

\emph{Base case \(i = 0\).} \(K_0 = k\), \(H_0 = 1\), \(T_0 = \emptyset\); all invariants (I1)--(I4) hold trivially.

\emph{Inductive step \(i - 1 \to i\).} We verify hypotheses (H1)--(H2) of Proposition~\ref{pro:2.6} (with \(L_0 = L_{\mathrm{disj}} = K_{i-1}(\zeta_M)\)) for \(1 \to A_i \to H_i \to H_{i-1} \to 1\) over \(K_{i-1}/k\):
\begin{itemize}
\item[(H1)] At every \(v \in S^{\mathrm{aug}}\), invariant (I1) gives \(\phi_{i-1}|_{G_{k_v}} = h_v (\pi_{i-1} \circ \psi_v) h_v^{-1}\) for some \(h_v \in H_{i-1}\). Choosing any preimage \(\tilde{h}_v \in H_i\) of \(h_v\) and setting \(\psi'_v := \tilde{h}_v (\pi_i \circ \psi_v) \tilde{h}_v^{-1} : G_{k_v} \to H_i\) gives a local homomorphism \(H_i\)-conjugate to \(\pi_i \circ \psi_v\) lifting \(\phi_{i-1}|_{G_{k_v}}\). At every \(w \in T_{i-1}\):
\begin{itemize}
\item if \(1 \to A_i \to H_i \to H_{i-1} \to 1\) splits, choose \(\psi'_w := s_i \circ \phi_{i-1}|_{G_{k_w}}\) via a section \(s_i : H_{i-1} \hookrightarrow H_i\) (preserving cyclicity of \(D_w\));
\item if \(1 \to A_i \to H_i \to H_{i-1} \to 1\) is non-split, then by (I3) \(D_w(K_{i-1}/k)\) is cyclic and \(Nw \equiv 1 \pmod M\); by Lemma~\ref{lem:2.4}, \(\phi_{i-1}|_{G_{k_w}}\) lifts to a tamely ramified \(\psi'_w : G_{k_w} \to H_i\) with cyclic image.
\end{itemize}
\item[(H2)] Since \(\mu_{p_i} \not\subset k\) and \(K_{i-1} \cap k(\zeta_M) = k\) by (I2), Lemma~\ref{lem:2.1}, applied with \(L_0 = K_{i-1}(\zeta_M)\), gives \(H^1(\operatorname{Gal}(L_0/k), A_i') = 0\).
\end{itemize}

Applying Proposition~\ref{pro:2.6} with \(\varepsilon = \varepsilon_i\) produces \(K_i / k\) (\(\operatorname{Gal}(K_i / k) = H_i\)) and \(T_{\mathrm{new}}\) (\(|T_{\mathrm{new}}| \le 2 m_i\), or \(\le m_i\) if split); set \(T_i := T_{i-1} \cup T_{\mathrm{new}}\), which satisfies (I1) and (I2). For (I3), at every \(w \in T_{i-1}\), \(D_w(K_i/k) = \operatorname{im}(\psi'_w)\) remains cyclic whenever a non-split layer \(j > i\) exists; and at every \(w \in T_{\mathrm{new}}\), if any non-split layer \(j > i\) exists, then Definition~\ref{def:2.5} guarantees \(m_i = 1\), so \(D_w(K_i/k) \subseteq A_i \cong \mathbb{Z}/p_i\mathbb{Z}\) is cyclic.

\emph{Discriminant telescoping (I4) and \eqref{eq:2.16}.} Assume without loss of generality that \(\varepsilon \le 1\) (for \(\varepsilon > 1\), apply the bound for \(\varepsilon = 1\)). By Hensel's local discriminant bound (Lemma~\ref{lem:1.2.1}), for every \(v \in S_{\mathrm{fin}}\) (tame or wild), \(N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v}) \le (Nv)^{|G|(1 + d \log_2 |G|)}\), hence \(\prod_{v \in S_{\mathrm{fin}}} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v}) \le Q_S^{|G|(1 + d \log_2 |G|)}\). Set \(\Lambda := |D_k| Q_S\) and \(\kappa := |G|(2 + d \log_2 |G|) \cdot \varphi(M)\). Then at layer \(i - 1\), \(|D_{K_{i-1}}| \le |D_k|^{|G|} \cdot Q_S^{|G|(1+d\log_2|G|)} \cdot \prod_{w \in T_{i-1}} (Nw)^{|G|}\), so with \(L_0 = K_{i-1}(\zeta_M)\) we have
\[|D_{L_0}| \cdot Q_{\Sigma} \;\ll_{G, d}\; \Lambda^{\kappa} \cdot \left(\prod_{w \in T_{i-1}} Nw\right)^{|G|\varphi(M) + 1}.\]
Choose \(\varepsilon_i := \varepsilon' := \frac{\varepsilon}{8 |G| \kappa \log_2(|G|+2)}\) at every layer, and put \(c := 2\log_2|G|\,(|G|\varphi(M) + 1)\). Since \(|G|\varphi(M) + 1 \le 2|G|\varphi(M)\), \(\kappa \ge 2\varphi(M)\) and \(\varepsilon \le 1\), we have \(c\,\varepsilon' \le \frac{\varphi(M)\,\varepsilon}{2\kappa} \le \frac14\). We show by induction on \(i\) that (I4) holds with \(\delta_0 := 0\) and \(\delta_i := \max\big(\delta_{i-1},\, \varepsilon'(\kappa + c\,\delta_{i-1})\big)\). For \(w \in T_{i-1}\) this is (I4) at layer \(i-1\). For \(w \in T_{\mathrm{new}}\), \eqref{eq:2.11} with \(\varepsilon = \varepsilon'\), the display above, \(|T_{i-1}| \le 2\log_2|G|\) and (I4) at layer \(i-1\) give
\[Nw \;\ll_{G,d,\varepsilon}\; \Big(\Lambda^{\kappa} \cdot \Lambda^{\delta_{i-1}|T_{i-1}|(|G|\varphi(M)+1)}\Big)^{\varepsilon'} \;\le\; \Lambda^{\varepsilon'(\kappa + c\,\delta_{i-1})}.\]
Since \(\delta_0 = 0\), induction gives \(\delta_i \le 2\varepsilon' \kappa\) for every \(i\): if \(\delta_{i-1} \le 2\varepsilon' \kappa\), then \(\varepsilon'(\kappa + c\,\delta_{i-1}) \le \varepsilon' \kappa (1 + 2c\,\varepsilon') \le 2\varepsilon' \kappa\), so \(\delta_i \le 2\varepsilon' \kappa\). Hence \(\delta_i \le 2\varepsilon' \kappa = \frac{\varepsilon}{4 |G| \log_2(|G|+2)}\) for every \(i \le r\), and \(Nw \ll_{G,d,\varepsilon} \Lambda^{\varepsilon / (4 |G| \log_2(|G|+2))}\) for every \(w \in T_r\).
Finally, since \(L = K_r\) is unramified outside \(S_{\mathrm{fin}} \cup T_r\), tamely ramified at \(T_r\) (exponent \(< |G|\) per prime), and locally isomorphic to \(L_v/k_v\) at every \(v \in S_{\mathrm{fin}}\), the discriminant tower formula gives
\begin{align*}|D_L| &\;=\; |D_k|^{|G|} \cdot \left(\prod_{v \in S_{\mathrm{fin}}} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v})\right) \cdot \left(\prod_{w \in T_r} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_w/k_w})\right) \\ &\;\le\; \left(|D_k|^{|G|} \prod_{v \in S_{\mathrm{fin}}} N_{k/\mathbb{Q}}(\mathfrak{d}_{L_v/k_v})\right) \cdot \prod_{w \in T_r} (Nw)^{|G|},\end{align*}
and \(\prod_{w \in T_r} (Nw)^{|G|} \ll_{G,d,\varepsilon} \Lambda^{|T_r| \cdot \varepsilon / (4 \log_2(|G|+2))} \le \Lambda^{\varepsilon/2}\), proving \eqref{eq:2.16}.
\end{proof}

We now drop the coprimality hypothesis \(\gcd(|G|, |\mu(k)|) = 1\) and specialize to iterated split solvable groups in order to handle even-order groups such as \(S_3\), \(A_4\), and \(S_4\) over arbitrary number fields.

\begin{theorem}[Even order, and roots of unity in \(k\)]\label{the:1Bii}
Let \(k\) be a number field of degree \(d\) and let \(G\) be a finite iterated split solvable group with split series \(1 = G_r \trianglelefteq \dots \trianglelefteq G_0 = G\) (\(A_i \cong \mathbb{F}_{p_i}^{m_i}\), \(H_i = G/G_i\)); we do not assume \(\gcd(|G|, |\mu(k)|) = 1\). Put \(M_{\mathrm{odd}} := \prod_{q \mid |G|\text{ prime},\, \mu_q \not\subset k} q\) (empty product \(= 1\)). Suppose that for each layer \(i\) with \(\mu_{p_i} \subset k\), either:
\begin{itemize}
\item[(a)] \(i = 1\), or
\item[(b)] \(H_{i-1}\) contains a normal subgroup \(N_{i-1} \trianglelefteq H_{i-1}\) of order coprime to \(p_i\) with \((A_i')^{N_{i-1}} = 0\) (which implies \(H^1(H_{i-1}, A_i') = 0\) by Hochschild--Serre: \(H^1(N_{i-1}, A_i') = 0\) and \(H^1(H_{i-1}/N_{i-1}, (A_i')^{N_{i-1}}) = 0\)).
\end{itemize}
Then for every finite set \(S\) of places of \(k\), every local tuple \((\psi_v : G_{k_v} \to G)_{v \in S}\), and every \(\varepsilon > 0\), there exists a global Galois extension \(L/k\) with \(\operatorname{Gal}(L/k) \cong G\) satisfying conclusions (1) (exact local realization at \(S\)), (2) (complete splitting at every place in \((S_{|G|} \cup S_\infty) \setminus S\)), and (4) (global discriminant bound \eqref{eq:2.16}) of Theorem~\ref{the:1Bi}, ramified outside \(S\) only at a set \(T\) of at most \(\log_2 |G|\) tame places \(w \notin S \cup S_{|G|} \cup S_\infty\). Moreover, each auxiliary prime \(w \in T\) added at layer \(i\) splits completely in the layer field \(L_{0,i}\)---namely, \(L_{0,i} = K_{i-1}(\zeta_{M_{\mathrm{odd}}})\) (yielding \(Nw \equiv 1 \pmod{M_{\mathrm{odd}}}\)) when \(\mu_{p_i} \not\subset k\), and \(L_{0,i} = K_{i-1}\) (with no cyclotomic congruence on \(Nw\)) when \(\mu_{p_i} \subset k\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{the:1Bii}]
Because every step \(1 \to A_i \to H_i \to H_{i-1} \to 1\) is split, no cyclic-lifting condition is needed on \(T_{i-1}\); we maintain the single cyclotomic-disjointness invariant \(K_i \cap k(\zeta_{M_{\mathrm{odd}}}) = k\) across all layers \(i = 0, 1, \dots, r\) by invoking Proposition~\ref{pro:2.6} with auxiliary disjointness field \(L_{\mathrm{disj}, i} := K_{i-1}(\zeta_{M_{\mathrm{odd}}})\) and conjugated lifts \(\psi'_v := \tilde{h}_v (\pi_i \circ \psi_v) \tilde{h}_v^{-1}\) at every \(v \in S^{\mathrm{aug}}\), selecting \(L_{0, i}\) at layer \(i\) as follows:
\begin{itemize}
\item If \(\mu_{p_i} \not\subset k\), set \(L_{0,i} := K_{i-1}(\zeta_{M_{\mathrm{odd}}}) = L_{\mathrm{disj}, i}\) (so \(p_i \mid M_{\mathrm{odd}}\) and \(K_{i-1} \cap k(\zeta_{M_{\mathrm{odd}}}) = k\)); Lemma~\ref{lem:2.1} gives \(H^1(\operatorname{Gal}(L_{0,i}/k), A_i') = 0\).
\item If \(\mu_{p_i} \subset k\), set \(L_{0,i} := K_{i-1}\) (so \(\Pi_i = H_{i-1}\)). The primes \(U_{\mathrm{surj}}\) still split completely in \(L_{\mathrm{disj}, i} = K_{i-1}(\zeta_{M_{\mathrm{odd}}})\); this preserves \(K_i \cap k(\zeta_{M_{\mathrm{odd}}}) = k\) without adding to \(\Pi_i\) any \(p_i\)-torsion from the group \(\operatorname{Gal}(k(\zeta_{M_{\mathrm{odd}}})/k)\). Under (a), \(H_0 = 1\), so \(H^1(\Pi_1, A_1') = 0\); under (b), \(N_{i-1} \trianglelefteq H_{i-1}\) has \(\gcd(|N_{i-1}|, p_i) = 1\) and \((A_i')^{N_{i-1}} = 0\), so Hochschild--Serre gives \(H^1(\Pi_i, A_i') = H^1(H_{i-1}, A_i') = 0\).
\end{itemize}
Thus (H1)--(H2) of Proposition~\ref{pro:2.6} hold automatically at every layer \(i = 1, \dots, r\), with \(|T_{\mathrm{new}, i}| \le m_i\) primes splitting completely in \(L_{0,i}\), and the discriminant telescoping is identical to Theorem~\ref{the:1Bi}.
\end{proof}

\needspace{5\baselineskip}
\begin{remark}[The groups \(S_3\), \(A_4\), \(S_4\) over every number field]\label{rem:1Bii-ex}
Theorem~\ref{the:1Bii} applies to \(S_3\), \(A_4\) and \(S_4\) over every number field \(k\):
\begin{itemize}
\item \(S_3 = C_3 \rtimes C_2\): Layer 1 (\(C_2\), \(p=2\)) satisfies (a) with \(L_{0,1} = k\). Layer 2 (\(C_3\), \(p=3\), \(H_1 = C_2\)): if \(\mu_3 \not\subset k\), Lemma~\ref{lem:2.1} applies with \(L_{0,2} = K_1(\zeta_3)\); if \(\mu_3 \subset k\), then \(C_2\) acts trivially on \(\mu_3\) and by inversion on \(C_3\), hence by inversion on \(A_2'\), so \(N_1 = C_2 \trianglelefteq H_1\) (\(\gcd(2,3)=1\)) has \((A_2')^{N_1} = 0\), satisfying (b) with \(L_{0,2} = K_1\).
\item \(A_4 = V_4 \rtimes C_3\): Layer 1 (\(C_3\), \(p=3\)) uses Lemma~\ref{lem:2.1} with \(L_{0,1} = k(\zeta_3)\) when \(\mu_3 \not\subset k\), and satisfies (a) with \(L_{0,1} = k\) when \(\mu_3 \subset k\). Layer 2 (\(V_4\), \(p=2\), \(H_1 = C_3\)) satisfies (b) with \(N_1 = C_3\) since \((V_4')^{C_3} \cong V_4^{C_3} = 0\), with \(L_{0,2} = K_1\).
\item \(S_4 = V_4 \rtimes S_3\): Layers 1--2 (\(S_3\)) as above; Layer 3 (\(V_4\), \(p=2\), \(H_2 = S_3\)) satisfies (b) with \(N_2 = C_3 \trianglelefteq S_3\) since \((V_4')^{C_3} \cong V_4^{C_3} = 0\), with \(L_{0,3} = K_2\).
\end{itemize}
\end{remark}

\begin{remark}[The congruence on auxiliary primes in Theorem~\ref{the:1Bii}]\label{rem:1Bii-nec}
Requiring \(Nw \equiv 1 \pmod{\exp(G)}\) at layers with \(\mu_{p_i} \subset k\) is impossible in general together with conclusion~(2). For instance, let \(G = S_3\), \(k = \mathbb{Q}\) and \(S = \{3\}\), with the unramified local datum at \(3\) whose Frobenius is a transposition, so that the quadratic subfield \(\mathbb{Q}(\sqrt{D})\) (with fundamental discriminant \(D\)) of \(L\) is inert at \(3\). By conclusion~(2), the places \(2\) and \(\infty\) split completely in \(L\); hence \(\mathbb{Q}(\sqrt{D})\) is real and unramified at \(2\) and \(3\), so \(D > 0\) is the product of the auxiliary primes \(q\) ramified in \(\mathbb{Q}(\sqrt{D})\). If every such \(q\) satisfied \(q \equiv 1 \pmod 6\), then \(D \equiv 1 \pmod 3\) and \(3\) splits in \(\mathbb{Q}(\sqrt{D})\), a contradiction. (The reality of \(\mathbb{Q}(\sqrt{D})\) is needed: \(3\) is inert in \(\mathbb{Q}(\sqrt{-7})\), which is ramified only at \(7 \equiv 1 \pmod 6\).)

Similarly, let \(G = S_4\), \(k = \mathbb{Q}\) and \(S = \{\infty\}\), with complex conjugation mapping to a transposition. Then the quadratic subfield \(\mathbb{Q}(\sqrt{D})\) of \(L\) is imaginary, so its fundamental discriminant satisfies \(D < 0\); by conclusion~(2), \(2\) and \(3\) split completely in \(\mathbb{Q}(\sqrt{D})\), so \(D \equiv 1 \pmod 8\) (in particular \(D\) is odd, squarefree and \(D \equiv 1 \pmod 4\)). Hence \(D = -\prod q\) over the auxiliary primes \(q\) ramified in \(\mathbb{Q}(\sqrt{D})\); if every such \(q\) satisfied \(q \equiv 1 \pmod{12}\), then every \(q \equiv 1 \pmod 4\), giving \(D \equiv -1 \pmod 4\), contradicting \(D \equiv 1 \pmod 8\).
\end{remark}

\begin{remark}[General cyclically nonsplit groups]\label{rem:1Bii-gen}
The proof of Theorem~\ref{the:1Bi} extends, under hypotheses (i)--(ii) below, to every finite cyclically nonsplit solvable group \(G\) over any number field \(k\). We do not state this as a theorem, because (i)--(ii) concern the fields \(K_{i-1}\) and the sets \(T_{i-1}\) built during the construction, so they can only be checked along the way.

Let \((\psi_v)_{v \in S}\) be a local tuple, and choose at each layer \(i\) a cyclotomic field \(L_{0,i} = K_{i-1}(\zeta_{M_{0,i}})\), with \(M_{0,i} = M = \exp(G)\) at every layer \(i\) strictly preceding a non-split layer \(j > i\), and any \(p_i \mid M_{0,i} \mid M\) (or \(M_{0,i} = 1\), i.e., \(L_{0,i} = K_{i-1}\), when \(\mu_{p_i} \subset k\)) at every other layer; so \(\mu_{p_i} \subset L_{0,i}\) at every layer. Fix a subset \(S_{\mathrm{pres}} \subseteq S^{\mathrm{aug}}\) containing \(S\), put \(\psi_v := 1\) at every \(v \in S_{\mathrm{pres}} \setminus S\), and leave \(S_{\mathrm{unp}} = S^{\mathrm{aug}} \setminus S_{\mathrm{pres}} \subseteq (S_{|G|} \cup S_\infty) \setminus S\) unprescribed. Assume that at every layer \(i = 1, \dots, r\):
\begin{itemize}
\item[(i)] hypothesis (H1) of Proposition~\ref{pro:2.6} holds at every place \(v \in S^{\mathrm{aug}} \cup T_{i-1}\); and
\item[(ii)] hypotheses (H2a)--(H2b) of Remark~\ref{rem:2.6}(c) hold relative to \(L_{0,i}\) and \(S_{\mathrm{pres}} \cup T_{i-1}\).
\end{itemize}
Then Proposition~\ref{pro:2.6} in the general form of Remark~\ref{rem:2.6}(c), applied at each layer as in the proof of Theorem~\ref{the:1Bi}, gives a global Galois \(G\)-extension \(L/k\) realizing \((\psi_v)_{v \in S}\), unramified outside \(S^{\mathrm{aug}} \cup T\) with \(|T| \le 2\log_2|G|\) tame auxiliary places (each prime added at layer \(i\) splitting completely in \(L_{0,i}\), hence satisfying \(Nw \equiv 1 \pmod{M_{0,i}}\)), splitting completely at every place in \(S_{\mathrm{pres}} \setminus S\), and satisfying the discriminant bound \eqref{eq:2.16} (the unprescribed wild places in \(S_{\mathrm{unp}}\) contribute at most \(|G|^{2d|G|}\) by Lemma~\ref{lem:1.2.1}, which is absorbed into \(C(G, d, \varepsilon)\)).

Hypothesis (i) holds on \(S_{\mathrm{pres}}\) and on \(T_{i-1}\) as in the proof of Theorem~\ref{the:1Bi} (the conjugated lifts \(\psi'_v = \tilde{h}_v(\pi_i \circ \psi_v)\tilde{h}_v^{-1}\); a splitting section or Lemma~\ref{lem:2.4}). At an unprescribed place \(v \in S_{\mathrm{unp}}\) it asks for a local lift \(\psi'_v : G_{k_v} \to H_i\) of \(\phi_{i-1}|_{G_{k_v}}\); this is automatic at every split layer, and at every layer when \(S_{\mathrm{unp}} = \emptyset\) or compatible final local \(G\)-homomorphisms are fixed on \(S^{\mathrm{aug}}\).
\end{remark}

\begin{remark}[Demeio's theorem and Wang's \(C_8\) example]\label{rem:1Bii-dem}
By Demeio \cite[Cor.~1.3]{Dem26}, for any finite solvable group scheme \(G\) over a number field \(k\), the image of \(H^1(G_k, G)\) is dense in the Brauer--Manin set \(\big(\prod_v H^1(G_{k_v}, G)\big)^{\mathrm{Br}}\): the Brauer--Manin obstruction is the only qualitative obstruction to the Grunwald problem for solvable groups. Given (H1), hypotheses (H2a)--(H2b) of Remark~\ref{rem:2.6}(c) are stronger than the Brauer--Manin condition, because the auxiliary primes of layer \(i\) must split completely in \(L_{0,i}\) (this is what gives \(|T| \le 2\log_2|G|\) and \eqref{eq:2.16}); the following example shows the difference.

Let \(G = C_8\), \(k = \mathbb{Q}\) and \(S = \{2\}\), with \(L_2/\mathbb{Q}_2\) unramified of degree \(8\), and take \(L_{0,1} = \mathbb{Q}(\zeta_8)\) at the quadratic layer \(H_1 = C_2\). Then \(\eta = [\mathbb{Q}(\sqrt{2})] \in H^1(\operatorname{Gal}(\mathbb{Q}(\zeta_8)/\mathbb{Q}), \mu_2) = \mathcal{K}_{\mathrm{loc}}\) pairs nontrivially with the unramified quadratic class \(x_2\), since \((5, 2)_2 = -1\). So \(x_2\) cannot be realized with auxiliary primes splitting completely in \(\mathbb{Q}(\zeta_8)\), although \(\mathbb{Q}(\sqrt{5})\) realizes it, ramified at \(5 \not\equiv 1 \pmod 8\); Wang's obstruction \cite{Wan48,Wan50} arises only for the full group \(C_8\). If \(2 \notin S\), leaving \(2\) unprescribed makes this kernel vanish, because \(\operatorname{Gal}(\mathbb{Q}_2(\zeta_8)/\mathbb{Q}_2) = \operatorname{Gal}(\mathbb{Q}(\zeta_8)/\mathbb{Q})\).
\end{remark}

\begin{remark}[The group \(5^{1+2}_+ \rtimes C_3\)]\label{rem:2.7}
Definition~\ref{def:2.5} excludes groups every normal series of which places a non-split step above a multi-dimensional factor \(A_i\) (\(m_i \ge 2\)), such as the odd-order group \(G = 5^{1+2}_+ \rtimes C_3\) (order \(375\), where \(C_3\) acts irreducibly on \(5^{1+2}_+ / Z(5^{1+2}_+) \cong \mathbb{F}_5^2\) and trivially on \(Z = C_5\)) or \(\mathrm{SL}_2(\mathbb{F}_3) = Q_8 \rtimes C_3\). The reason is that, in \(G = 5^{1+2}_+ \rtimes C_3\) over \(\mathbb{Q}\), any new tame prime \(w \neq 5\) that is unramified in the earlier \(C_3\) quotient \(K_1/\mathbb{Q}\) and has nontrivial inertia in the kernel \(\mathbb{F}_5^2\) of the intermediate \(\mathbb{F}_5^2 \rtimes C_3\)-extension \(K_2/K_1\) must split completely in \(K_1(\zeta_5)\). Indeed, any \(\sigma \in C_3 \setminus \{1\}\) has minimal polynomial \(X^2 + X + 1\) on \(\mathbb{F}_5^2\), which is irreducible over \(\mathbb{F}_5\) (as \(5 \equiv 2 \pmod 3\)), so \(\sigma\) has no eigenvectors in \(\mathbb{F}_5^2 \setminus \{0\}\), and the tame relation \(\sigma \tau \sigma^{-1} = \tau^w\) forces \(\operatorname{Frob}_w(K_1/\mathbb{Q}) = 1\) and \(w \equiv 1 \pmod 5\).

At such a prime \(w\), \(D_w(K_2/\mathbb{Q}) \subseteq \mathbb{F}_5^2\) is generated by \(a_{\mathrm{ram}}\) and \(a_{\mathrm{unr}}\), and the local obstruction to lifting to \(5^{1+2}_+\) is the symplectic pairing \(\omega(a_{\mathrm{ram}}, a_{\mathrm{unr}}) \in \mathbb{F}_5\), which vanishes if and only if \(D_w(K_2/\mathbb{Q})\) is cyclic.

Forcing \(\omega(a_{\mathrm{ram}}, a_{\mathrm{unr}}) = 0\) at the auxiliary primes needs Scholz's power reciprocity~\cite{Sch37}, Shafarevich's shrinking procedure~\cite[Ch.~IX, \S6]{NSW08}, or Demeio's R\'edei triple variation~\cite{Dem26}; none of these is supplied by the Poitou--Tate argument of Theorem~\ref{the:2.3}. The symplectic pairing in \(5^{1+2}_+ \rtimes C_3\) (illustrated in Figure~\ref{fig:nonsplit-boundary}) shows why Definition~\ref{def:2.5} imposes \(m_i = 1\) before non-split steps: this makes local liftability automatic (Lemma~\ref{lem:2.4}), with \(|T| \le 2 \log_2 |G|\) and \(|D_L| \ll_{G, d, \varepsilon} \Delta_{\min}(k, \psi)\,(|D_k| Q_S)^\varepsilon\).
\end{remark}

\begin{figure}[t]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  grp/.style={draw=slateDraw, fill=slateFill, rounded corners=3pt, inner sep=4pt, minimum width=1.45cm, align=center, line width=0.8pt},
  newgrp/.style={draw=newDraw, fill=newTint, rounded corners=3pt, inner sep=4.5pt, minimum width=1.45cm, align=center, line width=1.0pt},
  badgrp/.style={draw=noRedDark, fill=noRedTint, rounded corners=3pt, inner sep=4.5pt, minimum width=1.90cm, align=center, line width=1.0pt},
  notebox/.style={draw=newDraw, fill=newTint!60!white, rounded corners=3pt, inner sep=5.5pt, align=center, line width=0.9pt},
  badbox/.style={draw=noRedDark, fill=noRedTint!70!white, rounded corners=3pt, inner sep=5.5pt, align=center, line width=0.9pt},
  surj/.style={-{Stealth[length=4.2pt,width=3.4pt] Stealth[length=4.2pt,width=3.4pt]}},
]
  \definecolor{slateDraw}{RGB}{45,78,112}
  \definecolor{slateFill}{RGB}{236,242,248}
  \definecolor{newDraw}{RGB}{20,102,58}
  \definecolor{newFill}{RGB}{16,112,58}
  \definecolor{newTint}{RGB}{228,243,233}
  \definecolor{noRed}{RGB}{204,58,58}
  \definecolor{noRedDark}{RGB}{150,30,30}
  \definecolor{noRedTint}{RGB}{252,235,235}
  \definecolor{mutedTxt}{RGB}{72,82,92}

  \draw[slateDraw!35, line width=0.7pt, dashed] (0,-0.80) -- (0,7.38);

  \node[font=\small\bfseries] at (-4.35,7.20) {(a) Cyclically nonsplit series (Definition~\ref{def:2.5})};

  \fill[newTint!45!white, rounded corners=4pt] (-8.45,-0.75) rectangle (-0.22,3.68);
  \draw[newDraw!55, line width=0.65pt, dashed, rounded corners=4pt] (-8.45,-0.75) rectangle (-0.22,3.68);
  \node[font=\scriptsize\bfseries, text=newDraw, anchor=south west] at (-8.30,-0.66) {cyclic-kernel zone ($i < j^*$: every $m_i = 1$)};

  \draw[slateDraw!65, line width=0.75pt, dotted] (-8.45,3.98) -- (-0.22,3.98);
  \node[font=\scriptsize, text=slateDraw, fill=white, inner sep=2pt] at (-4.30,3.98) {last non-split step $j^*$};

  \node[grp] (H0) at (-7.05,0.14) {$H_0 = 1$};
  \node[grp] (H1) at (-7.05,1.22) {$H_1$};
  \node[font=\footnotesize, text=slateDraw, inner sep=1pt] (Hdots) at (-7.05,2.16) {$\vdots$};
  \node[grp] (Hjm) at (-7.05,3.24) {$H_{j^*-1}$};
  \node[newgrp] (Hj) at (-7.05,5.08) {$H_{j^*}$};
  \node[newgrp] (Hr) at (-7.05,6.54) {$H_r = G$};

  \draw[slateDraw, line width=0.85pt, surj] (H1) -- node[right=3pt, pos=0.46, font=\scriptsize, text=mutedTxt] {$A_1 \cong \mathbb{F}_{p_1}$} (H0);
  \draw[slateDraw, line width=0.85pt, surj] (Hdots) -- (H1);
  \draw[slateDraw, line width=0.85pt, surj] (Hjm) -- node[right=3pt, pos=0.48, font=\scriptsize, text=mutedTxt] {$A_{j^*-1} \cong \mathbb{F}_{p_{j^*-1}}$} (Hdots);
  \draw[newDraw, line width=1.15pt, surj] (Hj) -- node[right=3pt, pos=0.25, font=\scriptsize, text=newDraw, align=left] {non-split\\[-1pt]$A_{j^*} \cong \mathbb{F}_{p_{j^*}}^{m_{j^*}}$} (Hjm);
  \draw[newDraw, line width=0.95pt, surj] (Hr) -- node[right=3pt, pos=0.50, font=\scriptsize, text=mutedTxt, align=left] {iterated split\\[-1pt](any $m_j \ge 1$)} (Hj);

  \node[font=\scriptsize\bfseries, text=newDraw] at (-2.55,3.34) {1D cyclic line $D_w(K_i/k) \subseteq \mathbb{F}_{p_i}$};
  \draw[newDraw!50, line width=0.9pt] (-4.05,2.30) -- (-1.05,2.30);
  \foreach \k in {0,1,2,3,4} {
    \fill[newDraw] (-3.75 + 0.60*\k, 2.30) circle (0.055);
  }
  \node[font=\scriptsize, text=mutedTxt, below=3pt] at (-3.75,2.30) {$0$};
  \draw[newDraw, line width=1.45pt, ->] (-3.75,2.30) -- (-2.55,2.30);
  \node[font=\scriptsize\bfseries, text=newDraw, below=3pt] at (-3.15,2.30) {$a_{\mathrm{ram}}$};
  \draw[newDraw!75!black, line width=1.05pt, ->] (-3.75,2.56) -- (-1.38,2.56);
  \node[font=\scriptsize, text=newDraw!75!black, above=2pt] at (-2.55,2.58) {$a_{\mathrm{unr}}$ (collinear)};

  \node[font=\scriptsize, text=mutedTxt, align=center] at (-2.55,1.08) {%
    $w$ splits in $L_{0,i} = K_{i-1}(\zeta_M)$\\
    $\Rightarrow Nw \equiv 1 \pmod M$, $D_w$ cyclic\\
    (no $2$D commutator pairing)};

  \node[notebox] (lem71) at (-2.55,5.55) {%
    \textbf{\color{newDraw}Lemma~\ref{lem:2.4}: automatic lift}\\[2pt]
    {\scriptsize $g^{a_2} g^{a_1} g^{-a_2} = g^{a_1} = (g^{a_1})^{Nw}$}\\[1pt]
    {\scriptsize cyclic $D_w$ lifts through step $j^*$}};

  \draw[newDraw, line width=1.25pt, ->] (-2.55,3.68) -- node[right=3pt, pos=0.62, font=\scriptsize\bfseries, text=newDraw] {lifts} (lem71.south);

  \node[font=\small\bfseries] at (4.35,7.20) {(b) Obstruction in $5^{1+2}_+ \rtimes C_3$ (Remark~\ref{rem:2.7})};

  \draw[noRedDark!60, line width=0.75pt, dotted] (0.25,3.98) -- (8.45,3.98);
  \node[font=\scriptsize, text=noRedDark, fill=white, inner sep=2pt] at (3.62,3.98) {non-split step};

  \node[grp, minimum width=1.55cm] (G0) at (1.55,0.22) {$1$};
  \node[grp, minimum width=1.55cm] (G1) at (1.55,1.56) {$C_3$};
  \node[grp, minimum width=1.85cm] (G2) at (1.55,3.18) {$\mathbb{F}_5^2 \rtimes C_3$};
  \node[badgrp] (G3) at (1.55,5.55) {$5^{1+2}_+ \rtimes C_3$};

  \draw[slateDraw, line width=0.85pt, surj] (G1) -- node[right=3pt, pos=0.45, font=\scriptsize, text=mutedTxt] {$C_3$ ($K_1/\mathbb{Q}$)} (G0);
  \draw[slateDraw, line width=0.85pt, surj] (G2) -- node[right=3pt, pos=0.46, font=\scriptsize, text=mutedTxt, align=left] {split, {\color{noRedDark}\textbf{$m_2 = 2$}}\\[-1pt]{\scriptsize irred.\ $X^2{+}X{+}1$}} (G1);
  \draw[noRed, line width=1.15pt, dashed, surj] (G3) -- node[right=4pt, pos=0.28, font=\scriptsize, text=noRedDark, align=left] {non-split\\[-1pt]$Z = C_5$} (G2);
  \draw[noRedDark, line width=1.6pt] (1.37,4.28) -- (1.73,4.64) (1.73,4.28) -- (1.37,4.64);

  \begin{scope}[shift={(4.95,0.38)}, scale=0.68]
    \draw[slateDraw!25, line width=0.45pt] (0,0) grid (4,4);
    \fill[noRedTint] (0,0) -- (2,0) -- (3,2) -- (1,2) -- cycle;
    \fill[pattern=north west lines, pattern color=noRed!70] (0,0) -- (2,0) -- (3,2) -- (1,2) -- cycle;
    \draw[noRedDark, line width=0.95pt] (0,0) -- (2,0) -- (3,2) -- (1,2) -- cycle;

    \draw[newDraw!55, line width=1.1pt] (0,0) -- (4,0);

    \foreach \x in {0,1,2,3,4} {
      \foreach \y in {0,1,2,3,4} {
        \fill[slateDraw!65] (\x,\y) circle (0.068);
      }
    }
    \foreach \x in {0,1,2,3,4} {
      \fill[newDraw] (\x,0) circle (0.088);
    }
    \fill[black] (0,0) circle (0.105);

    \draw[newDraw, line width=1.6pt, ->] (0,0) -- (2,0);
    \draw[noRedDark, line width=1.6pt, ->] (0,0) -- (1,2);

    \node[font=\scriptsize, text=black, anchor=north east] at (-0.06,-0.08) {$0$};
    \node[font=\scriptsize\bfseries, text=newDraw, anchor=north] at (1.0,-0.14) {$a_{\mathrm{ram}}$};
    \node[font=\scriptsize\bfseries, text=noRedDark, anchor=east] at (-0.14,1.28) {$a_{\mathrm{unr}}$};
    \node[font=\scriptsize, text=newDraw, anchor=north] at (3.15,-0.14) {$\omega = 0$ (lifts)};
    \node[font=\scriptsize\bfseries, text=noRedDark, fill=white, rounded corners=1.5pt, inner sep=1.2pt, anchor=south] at (2.00,3.12) {$\omega(a_{\mathrm{ram}},a_{\mathrm{unr}}) \neq 0$};
    \draw[noRedDark, line width=0.7pt, ->] (2.26,3.08) -- (1.84,1.52);
    \node[font=\scriptsize\bfseries, text=slateDraw, anchor=south] at (2.0,4.18) {Symplectic plane $(\mathbb{F}_5^2, \omega)$};
  \end{scope}

  \node[badbox] (obs) at (6.15,5.55) {%
    \textbf{\color{noRedDark}Commutator obstruction}\\[2pt]
    {\scriptsize $w \equiv 1 \pmod 5,\;\operatorname{Frob}_w(K_1/\mathbb{Q}) = 1$}\\[1pt]
    {\scriptsize $[\hat\tau, \hat\sigma] \leftrightarrow \omega(a_{\mathrm{ram}}, a_{\mathrm{unr}}) \in \mathbb{F}_5 \setminus \{0\}$}};

  \draw[noRedDark, line width=1.05pt, dashed, ->] (6.15,3.72) -- node[right=3pt, pos=0.62, font=\scriptsize\bfseries, text=noRedDark] {blocks lift} (obs.south);
\end{tikzpicture}}
\caption{Where automatic local lifting works (Definition~\ref{def:2.5}) and where it fails ($5^{1+2}_+ \rtimes C_3$). (a)~In a cyclically nonsplit normal series (shown with quotient surjections $H_i \twoheadrightarrow H_{i-1}$), every layer $i < j^*$ below the last non-split step $j^*$ has cyclic kernel ($m_i = 1$), so each auxiliary prime $w$ splitting in $L_{0,i} = K_{i-1}(\zeta_M)$ carries a $1$-dimensional cyclic decomposition group $D_w(K_i/k) \subseteq \mathbb{F}_{p_i}$ that lifts automatically through $j^*$ via Lemma~\ref{lem:2.4}. (b)~In $G = 5^{1+2}_+ \rtimes C_3$ (Remark~\ref{rem:2.7}), the irreducible $2$-dimensional factor $A_2 = \mathbb{F}_5^2$ ($m_2 = 2$) sits below the non-split central extension by $Z = C_5$: any new tame prime $w \neq 5$ that is unramified in $K_1$ and has nontrivial inertia in $\mathbb{F}_5^2$ splits completely in $K_1(\zeta_5)$, with $D_w(K_2/\mathbb{Q}) = \langle a_{\mathrm{ram}}, a_{\mathrm{unr}} \rangle \subseteq \mathbb{F}_5^2$. For lifts $\hat\tau, \hat\sigma \in 5^{1+2}_+$ of $a_{\mathrm{ram}}, a_{\mathrm{unr}}$, the congruence $w \equiv 1 \pmod 5$ and exponent~$5$ give $\hat\tau^w = \hat\tau$, so the tame relation $\hat\sigma\hat\tau\hat\sigma^{-1} = \hat\tau^w$ holds if and only if the commutator $[\hat\tau, \hat\sigma] \leftrightarrow \omega(a_{\mathrm{ram}}, a_{\mathrm{unr}}) \in \mathbb{F}_5$ vanishes (i.e., $a_{\mathrm{unr}} \in \mathbb{F}_5 \cdot a_{\mathrm{ram}}$).}
\label{fig:nonsplit-boundary}
\end{figure}

\section{Varying groups: solvable inverse Galois theory}\label{sec:varying}

For a fixed group \(G\), Theorem~\ref{the:1.1.1}(2) reduces \(|\mathrm{Cl}(\mathcal{O}_{L_0})[p]|\) from \(|D_{L_0}|^{1/2}\) to \(|D_{L_0}|^\varepsilon\); this is the source of the factor \((|D_k| Q_S)^\varepsilon\) in Theorems~\ref{the:1Bi} and~\ref{the:1Bii}. When \(G\) varies with \(n = |G|\), that bound is too weak, because \(C_{\mathrm{tor}}((d_0+1)p, g)\) is a tower of exponentials in \(d_0 \le d n^2\). We use instead the elementary Minkowski--Landau bound (the second bound in~\eqref{eq:2.3}) together with Theorem~\ref{the:1.1.1}(1). This keeps \(C_{\mathrm{tor}}\) out of the bounds: each layer multiplies the logarithmic discriminant by a factor polynomial in \(n\), which gives the factor \(\exp(O(s \log n))\) in Theorem~\ref{the:2}, polynomial in \(n\) for bounded series length \(s\), instead of a bound of tower type in \(s\).

\begin{theorem}[Solvable groups with quasi-polynomial log-discriminant]\label{the:2}
Let \(k\) be a number field of degree \(d\) and discriminant \(D_k\). Let \(G\) be any finite cyclically nonsplit solvable group of order \(n = |G| \ge 2\), exponent \(M = \exp(G)\), and cyclically nonsplit series length \(s \le \log_2 n\) satisfying \(\gcd(n, |\mu(k)|) = 1\) (or any iterated split solvable group satisfying the hypotheses of Theorem~\ref{the:1Bii}, such as \(S_3, A_4, S_4\) over any number field \(k\)).

Then there exists a Galois extension \(L/k\) with \(\operatorname{Gal}(L/k) \cong G\), unramified at all places dividing \(n\) and completely split at all archimedean places of \(k\) (in particular, totally real when \(k = \mathbb{Q}\)), ramified at no more than \(2 \log_2 n\) finite places of \(k\), and satisfying
\begin{equation}\label{eq:2.17}\begin{split}\log |D_L| \;&\le\; \big(C_0 \, n^2 \log(n + 2)\big)^{s} \cdot \Big(\log |D_k| \;+\; d \, n \, \big(\log(d n + 2)\big)^2\Big) \\ \;&\le\; \exp\!\big(C_1 \, (\log(n+2))^2\big) \cdot \Big(\log |D_k| + d \, n \, \big(\log(d n + 2)\big)^2\Big),\end{split}\end{equation}
where \(C_0, C_1 > 0\) are explicit absolute constants (independent of \(G\), \(n\), \(s\), \(d\), and \(k\)). In particular, for \(k = \mathbb{Q}\) and any family of cyclically nonsplit solvable groups \(G\) of odd order and bounded series length \(s\), \(\log |D_L| \ll_s n^{2s + 1} (\log n)^{s+2}\) (polynomial in \(|G|\)); for odd-order \(G\) of arbitrary series length \(s \le \log_2 n\), \(\log |D_L| \le n^{O(\log n)}\).
\end{theorem}

Theorem~\ref{thm:C} of the introduction is a case of Theorem~\ref{the:2}.

\begin{proof}[Proof of Theorem~\ref{the:2}]
Apply the inductive construction of Theorem~\ref{the:1Bi} (or Theorem~\ref{the:1Bii}) with \(S = \emptyset\) and \(S^{\mathrm{aug}} = S_{|G|} \cup S_\infty\) (prescribing the trivial local homomorphism \(\psi_v = 1\) at every \(v \in S_{|G|} \cup S_\infty\)), using the varying-\(G\) bound \eqref{eq:2.12} of Proposition~\ref{pro:2.6} at each layer \(i = 1, \dots, s\) in place of Theorem~\ref{the:1.1.1}(2).

Let \(D_i := |D_{K_i}|\) (\(D_0 = |D_k|\)) and \(n_i := |H_i| \le n\). At the end of each inductive step \(i = 1, \dots, s\), prune any auxiliary primes that remained unramified in \(K_i / k\) by setting
\[T_i := \big\{w \in T_{i-1} \cup T_{\mathrm{new}} : w \text{ ramifies in } K_i / k\big\}\]
(dropping unramified primes preserves all inductive invariants as well as \(|T_i| \le 2 \sum_{j=1}^i m_j \le 2 \log_2 n\)). Because every \(w \in T_i\) ramifies in \(K_i / k\), we have \(w \mid \mathfrak{d}_{K_i/k}\) for all \(w \in T_i\), and by multiplicativity of the ideal norm \(Q_{T_i} := \prod_{w \in T_i} Nw = N_{k/\mathbb{Q}}\!\big(\prod_{w \in T_i} w\big) \mid N_{k/\mathbb{Q}}(\mathfrak{d}_{K_i/k}) \mid D_i\), so \(Q_{T_i} \le D_i\) holds at every step \(i = 0, 1, \dots, s\).

At step \(i\) (\(1 \le i \le s\)), the governing layer field \(L_{0,i}\) is \(K_{i-1}(\zeta_M)\) under Theorem~\ref{the:1Bi}, and either \(K_{i-1}(\zeta_{M_{\mathrm{odd}}})\) or \(K_{i-1}\) (with \(L_{\mathrm{disj}, i} = K_{i-1}(\zeta_{M_{\mathrm{odd}}})\)) under Theorem~\ref{the:1Bii}. In every case, \(L_{0,i} \subseteq L_{\mathrm{disj}, i} \subseteq \widetilde{L}_i := K_{i-1}(\zeta_M)\), so \([L_{0,i} : \mathbb{Q}] \le [\widetilde{L}_i : \mathbb{Q}] \le d n_{i-1} \varphi(M) \le d n^2\) and (by the discriminant tower formula for \(\widetilde{L}_i / L_{0,i}\)) \(|D_{L_{0,i}}| \le |D_{\widetilde{L}_i}|\). Since \(|D_{\mathbb{Q}(\zeta_M)}| \le M^{\varphi(M)} \le M^M\), the compositum bound \(|D_{KF}| \le |D_K|^{[F:\mathbb{Q}]}\,|D_F|^{[K:\mathbb{Q}]}\) (with \(K = K_{i-1}\) and \(F = \mathbb{Q}(\zeta_M)\)) gives
\[\log |D_{L_{0,i}}| \;\le\; \log |D_{\widetilde{L}_i}| \;\le\; M \log D_{i-1} + d n_{i-1} M \log M \;\le\; n \log D_{i-1} + d n^2 \log n.\]
Majorizing \([L_{0,i} : \mathbb{Q}] \le d n^2\) and \(|D_{L_{0,i}}| \le |D_{\widetilde{L}_i}|\) in \eqref{eq:2.12} (using \(|T_{i-1}| + m_i + \omega(n) + 1 \le 4 \log_2 n + 2\), \(\log(|G| + 2) = \log(n + 2)\), and \(Q_{T_{i-1}} \le D_{i-1}\)), together with the elementary inequality \(Y \log\log X = Y \log(Y \cdot (\log X)/Y) \le Y \log Y + \log X\) (valid for all \(X > 1, Y > 0\), applied with \(X = 2|D_{\widetilde{L}_i}| + 3\) and \(Y = d n^2\)), each of the at most \(2 m_i\) newly added tame primes \(w \in T_{\mathrm{new}}\) satisfies
\[\log(Nw) \;\le\; (c_4 + 1) n \log D_{i-1} \;+\; c_5 \, d n^2 \big(\log(d n + 2)\big)^2,\]
for an explicit absolute constant \(c_5 > 0\).

Now apply the discriminant tower formula to \(K_i / K_{i-1}\) (which has degree \(p_i^{m_i}\), is unramified at \(S_{|G|} \cup S_\infty \cup U_{\mathrm{surj}}\), and is tamely ramified outside that set only at \(T_{i-1} \cup T_{\mathrm{new}}\)). Each prime \(w \in T_{i-1}\) lies below primes \(\mathfrak{P}_j\) of \(K_{i-1}\) with relative tame exponent \(< p_i^{m_i}\), so all \(w \in T_{i-1}\) together contribute at most \(n \log Q_{T_{i-1}} \le n \log D_{i-1}\) to \(\log D_i\), while each of the at most \(2 m_i\) newly added primes \(w \in T_{\mathrm{new}}\) contributes at most \(n_{i-1} p_i^{m_i} \log(Nw) \le n \log(Nw)\). Defining the layer-independent upper bounds
\[\bar{A}_n := C_0 \, n^2 \log(n + 2), \qquad \bar{B}_{d, n} := 2 c_5 \, d n^3 (\log_2 n) \big(\log(d n + 2)\big)^2,\]
with an explicit absolute constant \(C_0 \ge \max\!\big(4 + \frac{4(c_4 + 1)}{\log 2},\, \frac{4 c_5}{\log 2}\big)\) (ensuring \(p_i^{m_i} + n + 2 m_i (c_4 + 1) n^2 \le \bar{A}_n\), \(2 c_5 m_i d n^3 (\log(dn+2))^2 \le \bar{B}_{d,n}\), \(\bar{A}_n \ge 2\), and \(2 \bar{B}_{d,n} / \bar{A}_n \le d n (\log(d n + 2))^2\) uniformly across all \(i = 1, \dots, s\)), we obtain
\[\log D_i \;\le\; \bar{A}_n \log D_{i-1} + \bar{B}_{d, n} \qquad (1 \le i \le s).\]
Iterating this constant-coefficient linear recurrence from \(i = 0\) to \(i = s\) (using \(\sum_{j=0}^{s-1} \bar{A}_n^j \le 2 \bar{A}_n^{s-1}\) and \(2 \bar{B}_{d,n} / \bar{A}_n \le d n (\log(dn+2))^2\)) yields
\[\log |D_L| \;=\; \log D_s \;\le\; \bar{A}_n^s \log |D_k| + 2 \bar{A}_n^{s-1} \bar{B}_{d, n} \;\le\; \big(C_0 \, n^2 \log(n + 2)\big)^s \cdot \Big(\log |D_k| + d n \big(\log(d n + 2)\big)^2\Big).\]
Finally, since \(s \le \log_2 n\), \((C_0 n^2 \log(n+2))^s \le \exp(C_1 (\log(n+2))^2)\), completing the proof of \eqref{eq:2.17}.
\end{proof}
\section{Discussion}\label{sec:discussion}

\subsection{Summary}
Theorems~\ref{thm:A} and~\ref{thm:B} (the latter for compatible local data, which includes all local data for $S_3$, $A_4$ and $S_4$) give solutions whose discriminant is within a factor $C(G,d,\varepsilon)(|D_k|Q_S)^{\varepsilon}$ of the lower bound~\eqref{eq:Dmin}, with a number of auxiliary tame primes bounded in terms of $|G|$ alone, uniformly in fields of fixed degree $d$ and in the prescribed places. Theorem~\ref{thm:C} bounds the logarithm of the smallest discriminant explicitly as the group varies. Before this paper, explicit bounds in the Grunwald problem were known for abelian groups~\cite{Wan15} and, through counting theorems, for a few small groups such as $S_3$ and (for unramified data at finite primes) $S_4$ over $\mathbb{Q}$~\cite{TT13,BTT24,EPW17}; for other solvable groups only qualitative results were known: existence when $\gcd(|G|,|\mu(k)|) = 1$~\cite{Neu79}, and, by a recent preprint, that the Brauer--Manin obstruction is the only obstruction~\cite{HW24,Dem26}.

\subsection{Beyond cyclically nonsplit groups}
Remark~\ref{rem:2.7} and Figure~\ref{fig:nonsplit-boundary} locate the limit of our method. When a non-split layer is added after a layer of dimension at least two, as in $5^{1+2}_+ \rtimes C_3$, an auxiliary prime may carry a non-cyclic decomposition group whose local lift is obstructed by a symplectic pairing. Controlling this needs reciprocity input of Scholz or R\'edei type, as in Shafarevich's shrinking procedure~\cite[Ch.~IX, \S6]{NSW08} or in Demeio's descent~\cite{Dem26}, and it is not clear how to make that input quantitative. Motivated by Theorem~\ref{thm:A}, we expect the same shape of bound for every solvable group of order prime to $|\mu(k)|$.

\begin{conjecture}\label{conj:allsolvable}
There is an absolute constant $c$, and for every finite solvable group $G$, every integer $d \ge 1$ and every $\varepsilon > 0$ there is a constant $C(G,d,\varepsilon)$, with the following property. Let $k$ be a number field of degree $d$ with $\gcd(|G|, |\mu(k)|) = 1$. For every finite set $S$ of places of $k$ and every local tuple $\psi$ on $S$, there is a $G$-extension $L/k$ realizing $\psi$, ramified outside $S$ at no more than $c\log|G|$ primes, with $|D_L| \le C(G,d,\varepsilon)\,\Delta_{\min}(k,\psi)\,(|D_k|Q_S)^{\varepsilon}$.
\end{conjecture}

\subsection{Varying the group}
In Theorem~\ref{thm:C} the exponent $s$ comes from one application of the Minkowski bound per layer; removing the dependence of the exponent on the series length $s$---even to obtain a uniform polynomial bound $\log|D_L| \le |G|^\kappa$ across all solvable groups---remains open. How small can the smallest discriminant be? Minkowski's bound gives $\log|D_L| \gg |G|$ for every nontrivial $G$ (over $\mathbb{Q}$, and indeed over every number field). For abelian $G$ over $\mathbb{Q}$, the Kronecker--Weber theorem and Linnik's theorem give $\log|D_L| \ll |G|(\log|G|)^2$, and $\log|D_L| \ll |G|\log|G|$ for cyclic $G$. The bound $|G|\log|G|$ cannot hold in general: an elementary abelian $2$-group of order $2^r$ needs at least $r-2$ odd ramified primes, each contributing $\tfrac12|G|\log p$ to $\log|D_L|$, so $\log|D_L| \gg |G|\log|G|\log\log|G|$. Allowing a subpolynomial factor $|G|^{o(1)}$ absorbs these logarithmic losses, and in view of the abelian bound $|G|(\log|G|)^2$ we expect $\log|D_L|$ to grow barely faster than linearly in $|G|$ for every finite solvable group.

\begin{conjecture}\label{conj:poly}
Every finite solvable group $G$ is the Galois group of an extension $L/\mathbb{Q}$ with $\log|D_L| \le |G|^{1+o(1)}$ as $|G| \to \infty$.
\end{conjecture}

\subsection{Non-solvable groups}
For non-solvable groups the cohomological induction is not available. In a companion paper in preparation~\cite{Goe26b}, we combine results announced in~\cite{Alp26} with an effective Hilbert irreducibility theorem to obtain an effective Grunwald--Wang theorem for groups with a regular realization over~$k(T)$, for unramified and totally tamely ramified local data. Obtaining explicit discriminant bounds for general non-solvable groups with wild local conditions, or without a regular realization over~$k(T)$, remains wide open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{Proofs of the Chebotarev bounds}\label{app:chebotarev}

This appendix proves Lemma~\ref{lem:1.2.1} and Theorem~\ref{the:1.2.2}.

\begin{proof}[Proof of Lemma~\ref{lem:1.2.1}]
Fix a finite prime \(v \in S_{\mathrm{ram}}\) of \(k\) lying over a rational prime \(p\) with ramification index \(e_v = e(v/p)\) and residue degree \(f_v = f(v/p)\), and let \(w \mid v\) be a prime of \(L\) with local inertia index \(e_w = |G_{v,0}|\), residue degree \(f\), and lower ramification groups \(G_{v,0} \supseteq G_{v,1} \supseteq \cdots\).
By Hilbert's different formula~\cite[Ch.~IV, \S1, Prop.~4]{Ser79} and the Dedekind--Hensel bound (\cite[Ch.~III, \S6, Prop.~13]{Ser79}; \cite[Prop.~4]{Ser81}), the different valuation satisfies
\[v_w(\mathfrak{D}_{L_w/k_v}) = \sum_{i \ge 0}\big(|G_{v,i}| - 1\big) \le e_w - 1 + e_w e_v \operatorname{ord}_p(e_w).\]
Since there are \(|G|/(e_w f)\) primes \(w \mid v\) and \(v(\mathfrak{d}_{L_w/k_v}) = f\,v_w(\mathfrak{D}_{L_w/k_v})\), summing over \(w \mid v\) yields
\[v(\mathfrak{d}_{L/k}) \le |G|\left(1 - \frac{1}{e_w} + e_v \operatorname{ord}_p(e_w)\right) \le |G|\left(1 - \frac{1}{|G|} + e_v \operatorname{ord}_p(|G|)\right).\]
Multiplying by \(\log Nv = f_v \log p\) and summing over \(v \in S_{\mathrm{ram}}\), using \(\sum_{v \mid p} e_v f_v = n_k\) and \(\sum_{p \mid |G|} \operatorname{ord}_p(|G|)\log p = \log |G|\), we obtain
\begin{align*}\log N_{k/\mathbb{Q}}(\mathfrak{d}_{L/k}) &\le |G|\left(1 - \frac{1}{|G|}\right)\sum_{v \in S_{\mathrm{ram}}} \log Nv + |G| n_k \sum_{p \mid |G|} \operatorname{ord}_p(|G|)\log p \\ &= |G|\left(1 - \frac{1}{|G|}\right)\log Q_{S_{\mathrm{ram}}} + n_L \log |G|.\end{align*}
The tower formula \(|D_L| = |D_k|^{|G|} N_{k/\mathbb{Q}}(\mathfrak{d}_{L/k})\) immediately proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{the:1.2.2}]
Fix \(\Phi \in C_c^3([\tfrac{1}{2}, 1])\) with \(\Phi \ge 0\), \(\int_{1/2}^1 \Phi(u)\,du = 1\), and \(\|\Phi\|_\infty \le 4\). Its Mellin transform \(\widehat{\Phi}(s) = \int_0^\infty \Phi(u) u^{s-1}\,du\) is entire and satisfies \(\widehat{\Phi}(1) = 1\) and, via three integrations by parts, \(|\widehat{\Phi}(\sigma + it)| \ll_\sigma (1 + |t|)^{-3}\) uniformly on vertical strips \(-1 \le \sigma \le 3\).

\emph{Deuring's reduction.} Fix a conjugacy class \(C_0 \subseteq C\) and an element \(\sigma \in C_0\). Let \(f\) be the order of \(\sigma\) and put \(F := L^{\langle\sigma\rangle}\), so that \(L/F\) is cyclic with group \(\langle\sigma\rangle\), \([F:k] = |G|/f\) and \(n_F = n_L/f\). Let \(\mathfrak{q}\) be a degree-\(1\) prime of \(k\) unramified in \(L\). If a prime \(\mathfrak{P} \mid \mathfrak{q}\) of \(F\) has \(N\mathfrak{P} = N\mathfrak{q}\) and \(\operatorname{Frob}_{\mathfrak{P}}(L/F) = \sigma\), then for the prime \(\mathfrak{Q}\) of \(L\) above \(\mathfrak{P}\) both Frobenius elements act as \(y \mapsto y^{N\mathfrak{q}}\) on the residue field of \(\mathfrak{Q}\), so \(\operatorname{Frob}_{\mathfrak{Q}}(L/k) = \sigma\) and \(\operatorname{Frob}_{\mathfrak{q}}(L/k) = C_0\). Conversely, suppose that \(\operatorname{Frob}_{\mathfrak{q}}(L/k) = C_0\). The group \(G\) permutes the \(|G|/f\) primes of \(L\) above \(\mathfrak{q}\) transitively, with stabilizers of order \(f\), and \(\operatorname{Frob}_{g\mathfrak{Q}}(L/k) = g\operatorname{Frob}_{\mathfrak{Q}}(L/k)g^{-1}\); hence exactly \(|C_G(\sigma)|/f = |G|/(|C_0| f)\) of these primes have Frobenius \(\sigma\). For each of them the decomposition group is \(\langle\sigma\rangle = \operatorname{Gal}(L/F)\), so \(\mathfrak{P} := \mathfrak{Q} \cap F\) is inert in \(L/F\), with \(N\mathfrak{P} = N\mathfrak{q}\) and \(\operatorname{Frob}_{\mathfrak{P}}(L/F) = \sigma\). Therefore
\begin{equation}\label{eq:A-deuring}
\sum_{\substack{\mathfrak{q} \notin S_{\mathrm{ram}},\ \deg_{\mathbb{Q}}(\mathfrak{q}) = 1 \\ \operatorname{Frob}_{\mathfrak{q}}(L/k) = C_0}} \Phi\!\left(\frac{N\mathfrak{q}}{x}\right)\log N\mathfrak{q} \;=\; \frac{|C_0|\,f}{|G|}\sum_{\substack{\mathfrak{P} \nmid S_{\mathrm{ram}},\ \deg_{\mathbb{Q}}(\mathfrak{P}) = 1 \\ \operatorname{Frob}_{\mathfrak{P}}(L/F) = \sigma}} \Phi\!\left(\frac{N\mathfrak{P}}{x}\right)\log N\mathfrak{P},
\end{equation}
where \(\mathfrak{P}\) runs over the primes of \(F\) that lie over no prime in \(S_{\mathrm{ram}}\).

\emph{The cyclic extension \(L/F\).} For each character \(\psi\) of \(\operatorname{Gal}(L/F)\), viewed as a primitive Hecke character of \(F\) of finite order, define
\[S_F(x, \psi) := \sum_{\mathfrak{P},\, m \ge 1} \psi(\mathfrak{P}^m)\,\Phi\!\left(\frac{N\mathfrak{P}^m}{x}\right)\log N\mathfrak{P} = \frac{1}{2\pi i}\int_{(2)} \left(-\frac{L'}{L}(s, \psi)\right) x^s \widehat{\Phi}(s)\,ds,\]
where \(\psi(\mathfrak{P}^m) := \psi(\operatorname{Frob}_{\mathfrak{P}})^m\) if \(\psi\) is trivial on the inertia group of \(\mathfrak{P}\), and \(\psi(\mathfrak{P}^m) := 0\) otherwise. Shifting the contour to \(\operatorname{Re}(s) = -\tfrac{1}{2}\) (justified by the standard polynomial vertical growth of \(L'/L\) and the \((1+|t|)^{-3}\) decay of \(\widehat{\Phi}\)) and invoking Proposition~\ref{pro:1.1.2} for \(\psi \neq \mathbf{1}\) and Theorem~\ref{the:1.1.1}(1) for \(L(s, \mathbf{1}) = \zeta_F(s)\) (simple pole at \(s=1\); all nontrivial zeros \(\rho = \tfrac{1}{2} + i\gamma\) on \(\operatorname{Re}(s) = \tfrac{1}{2}\)), we obtain
\[S_F(x, \psi) = \delta_{\psi, \mathbf{1}}\,x - \sum_{\rho_\psi} x^{\rho_\psi}\widehat{\Phi}(\rho_\psi) + \operatorname{Res}_{s=0}\!\left(-\frac{L'}{L}(s,\psi)\,x^s \widehat{\Phi}(s)\right) + \frac{1}{2\pi i}\int_{(-1/2)} \left(-\frac{L'}{L}(s,\psi)\right) x^s \widehat{\Phi}(s)\,ds.\]
Let \(A(\psi) = |D_F|\,N_{F/\mathbb{Q}}(\mathfrak{f}(\psi))\) be the conductor of Proposition~\ref{pro:1.1.2} (so \(A(\mathbf{1}) = |D_F|\)). By the Riemann--von Mangoldt zero-count estimate for \(L(s, \psi)\) (\cite{LO77}; \cite[Thm.~5.8]{IK04}), the number of nontrivial zeros of \(L(s, \psi)\) with \(|\gamma - T| \le \tfrac{1}{2}\) is \(O(\log A(\psi) + n_F \log(|T|+2))\). Summing against \(|\widehat{\Phi}(\tfrac{1}{2}+it)| \ll (1+|t|)^{-3}\) gives
\[\left|\sum_{\rho_\psi} x^{\rho_\psi}\widehat{\Phi}(\rho_\psi)\right| \ll x^{1/2}\big(\log A(\psi) + n_F\big).\]
At \(s = 0\), the order of the trivial zero of \(L(s, \psi)\) is at most \(n_F\), contributing \(O(n_F)\); on \(\operatorname{Re}(s) = -\tfrac{1}{2}\), the functional equation and Stirling's formula give \(|L'/L(-\tfrac{1}{2}+it, \psi)| \ll \log A(\psi) + n_F \log(|t|+2)\), so the integral on \(\operatorname{Re}(s) = -\tfrac{1}{2}\) is \(O(x^{-1/2}(\log A(\psi) + n_F))\). Hence, uniformly for all \(\psi\) and \(x \ge 2\),
\[\left|S_F(x, \psi) - \delta_{\psi, \mathbf{1}}\,x\right| \ll x^{1/2}\big(\log A(\psi) + n_F\big).\]

Now apply orthogonality on the cyclic group \(\langle\sigma\rangle\): \(\mathbf{1}_{\{\sigma\}}(\tau) = \frac{1}{f}\sum_{\psi} \overline{\psi(\sigma)}\,\psi(\tau)\) for \(\tau \in \langle\sigma\rangle\). By the conductor--discriminant formula and the tower formula,
\[\sum_{\psi} \log A(\psi) = f\log|D_F| + \log N_{F/\mathbb{Q}}(\mathfrak{d}_{L/F}) = \log|D_L|,\]
and \(f n_F = n_L\). Hence
\[\frac{1}{f}\sum_{\psi} \overline{\psi(\sigma)}\,S_F(x, \psi) = \frac{x}{f} + O\!\left(\frac{x^{1/2}}{f}\big(\log|D_L| + n_L\big)\right).\]
On the left-hand side, each pair \((\mathfrak{P}, 1)\) with \(\mathfrak{P}\) of degree \(1\) and unramified in \(L/F\) contributes \(\Phi(N\mathfrak{P}/x)\log N\mathfrak{P}\) if \(\operatorname{Frob}_{\mathfrak{P}}(L/F) = \sigma\), and \(0\) otherwise. Every pair \((\mathfrak{P}, m)\) carries the factor \(\frac{1}{f}\sum_\psi \overline{\psi(\sigma)}\psi(\mathfrak{P}^m)\), of absolute value at most \(1\). We remove two kinds of terms:
\begin{enumerate}
\item \emph{(Primes \(\mathfrak{P}\) above \(S_{\mathrm{ram}}\).)} These include every prime of \(F\) that ramifies in \(L/F\). At most \(\frac{\log x}{\log N\mathfrak{P}}\) values of \(m\) have \(N\mathfrak{P}^m \le x\), so each such \(\mathfrak{P}\) contributes at most \(4\log x\), and there are at most \([F:k]\,|S_{\mathrm{ram}}| = \frac{|G|}{f}|S_{\mathrm{ram}}|\) of them. Every \(\mathfrak{p} \in S_{\mathrm{ram}}\) satisfies \(v_{\mathfrak{p}}(\mathfrak{d}_{L/k}) \ge |G|/2\), so \(|G|\,|S_{\mathrm{ram}}| \le |G|\frac{\log Q_{S_{\mathrm{ram}}}}{\log 2} \le \frac{2}{\log 2}\log|D_L|\). The total is \(O(\frac{1}{f}(\log|D_L|)\log x) = O(\frac{1}{f}x^{1/2}\log|D_L|)\) for \(x \ge 16\).
\item \emph{(Higher prime powers \(m \ge 2\) and primes \(\mathfrak{P}\) of degree \(\deg_{\mathbb{Q}}(\mathfrak{P}) \ge 2\).)} Every such pair \((\mathfrak{P}, m)\) has \(N\mathfrak{P}^m = p^r \le x\) with \(r \ge 2\) and \(f_{\mathfrak{P}} \mid r\) (where \(f_{\mathfrak{P}} = \deg_{\mathbb{Q}}(\mathfrak{P})\)). For each rational prime power \(p^r \le x\) (\(r \ge 2\)), we have \(\sum_{\mathfrak{P} \mid p,\, f_{\mathfrak{P}} \mid r} \log N\mathfrak{P} = \big(\sum_{\mathfrak{P} \mid p,\, f_{\mathfrak{P}} \mid r} f_{\mathfrak{P}}\big)\log p \le n_F \log p\), and each term carries weight at most \(4\). By Chebyshev's bound \(\sum_{p^r \le x,\, r \ge 2} \log p \ll x^{1/2}\), the total contribution is \(O(n_F x^{1/2}) = O(\frac{1}{f}x^{1/2} n_L)\).
\end{enumerate}
Hence the sum over \(\mathfrak{P}\) on the right of \eqref{eq:A-deuring} equals \(\frac{x}{f} + O\big(\frac{x^{1/2}}{f}(\log|D_L| + n_L)\big)\). Multiplying by \(|C_0| f/|G|\),
\[\sum_{\substack{\mathfrak{q} \notin S_{\mathrm{ram}},\ \deg_{\mathbb{Q}}(\mathfrak{q}) = 1 \\ \operatorname{Frob}_{\mathfrak{q}}(L/k) = C_0}} \Phi\!\left(\frac{N\mathfrak{q}}{x}\right)\log N\mathfrak{q} = \frac{|C_0|}{|G|}\,x + O\!\left(\frac{|C_0|}{|G|}\,x^{1/2}\big(\log|D_L| + n_L\big)\right).\]
We sum over the conjugacy classes \(C_0 \subseteq C\) and remove the primes \(\mathfrak{q} \in \Omega\); each contributes at most \(\Phi(N\mathfrak{q}/x)\log N\mathfrak{q} \le 4\log x\), so all of \(\Omega\) contributes at most \(4|\Omega|\log x\).

This proves (1). For (3), let \(c_0 \ge 1\) be the absolute implied constant in (1), and put \(\mathcal{D} := \log|D_L| + n_L \ge 1\) and \(V := \frac{|G|}{|C|}|\Omega|\), so that \(V = 0\) or \(V \ge 1\). The left-hand side of (1) is strictly positive as soon as both
\[\frac{|C|}{2|G|}\,x > c_0\,\frac{|C|}{|G|}\,x^{1/2}\,\mathcal{D} \qquad \text{and} \qquad \frac{|C|}{2|G|}\,x > c_0\,|\Omega|\log x.\]
The first inequality holds whenever \(x > 4 c_0^2 \mathcal{D}^2\); the second holds whenever \(x \ge 8 c_0 V\log(8 c_0 V + 2) + 16\) (using \(\frac{u}{\log u} > \frac{v}{2}\) for \(u \ge 2v\log(2v+2)\) and \(u \ge 16\)). Since \(\log(8c_0V + 2) \le \log(8c_0 + 2) + \log(V + 2)\), \(V \le V\log(V+2)\) and \(16 \le 16\mathcal{D}^2\), both hold for
\[x := C'\big(\mathcal{D}^2 + V\log(V + 2)\big), \qquad C' := \max\big(4c_0^2 + 16,\; 16 c_0 \log(8c_0 + 2)\big).\]
This gives a degree-\(1\) prime \(\mathfrak{q} \notin S_{\mathrm{ram}} \cup \Omega\) in \([\tfrac{1}{2}x, x]\) with \(\operatorname{Frob}_{\mathfrak{q}} \subseteq C\), which is the first bound in (3) with constant \(C'\); the second bound follows from \(|C| \ge 1\).

For (2), Lemma~\ref{lem:1.2.1} gives \(\log|D_L| \le |G|\big(\log|D_k| + \log Q_{S_{\mathrm{ram}}} + n_k\log|G|\big)\). Together with \(n_L = |G|\,n_k \le |G|\,n_k\log(|G|+2)\), this gives \(\mathcal{D} \le 2|G|\,\mathcal{B}(L/k)\), so (3) implies (2) with constant \(4C'\). Taking \(C_{\mathrm{Cheb}} := 4C'\) proves (2) and (3).
\end{proof}

\section{The sequential regime}\label{app:sequential}

This appendix proves the second parts of Theorems~\ref{the:1.3.4} and~\ref{the:1A}. They avoid Theorem~\ref{the:1.1.1}(2)
altogether: the auxiliary primes are found one at a time, and their norms are polylogarithmic.

\begin{proof}[Proof of Theorem~\ref{the:1.3.4}(2)]
Put \(W_0 := \emptyset\). At step \(j \ge 0\), if \(\lambda_{\tilde{x}}(\eta) = 0\) for all \(\eta \in \mathcal{K}(\widetilde{S}_0; \widetilde{S}, W_j)\), then by Lemma~\ref{lem:1.3.1}(2) the tuple \(\tilde{x}\) lifts to \(z \in H^1(G_{\widetilde{S} \cup W_j}, A)\) and the procedure stops. Otherwise, pick \(\eta_j \in \mathcal{K}(\widetilde{S}_0; \widetilde{S}, W_j)\) with \(\lambda_{\tilde{x}}(\eta_j) \neq 0\). By \(\Sha^1_{\mathrm{cyc}}\)-compatibility, \(\eta_j \notin \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A')\).
\begin{itemize}
\item \emph{Case A.} \(\operatorname{res}_{K^\sharp}(\eta_j) \neq 0\). By Lemma~\ref{lem:1.3.2}(2), \(L_{\eta_j}/k\) is Galois, unramified outside \(\widetilde{S}\), of degree \([L_{\eta_j}:k] \le N^\sharp p^m\). Pick \(\sigma \in \operatorname{Gal}(L_{\eta_j}/K^\sharp) \setminus \{1\}\) (so \(\eta_j(\sigma) \neq 0 \in A'\)). By Theorem~\ref{the:1.2.2}(2) applied to \(L_{\eta_j}/k\) with \(C = [\sigma]\) and avoided set \(\Omega_j := \widetilde{S}_{\mathrm{fin}} \cup W_j\), there exists a degree-\(1\) prime \(w_{j+1} \notin \Omega_j\) with \(\operatorname{Frob}_{w_{j+1}}(L_{\eta_j}/k) \in [\sigma]\) (hence \(\operatorname{loc}_{w_{j+1}}(\eta_j) \neq 0\)).
\item \emph{Case B.} \(\operatorname{res}_{K^\sharp}(\eta_j) = 0\), so \(\eta_j \in H^1(\Gamma^\sharp, A') \setminus \Sha^1_{\mathrm{cyc}}(\Gamma^\sharp, A')\). By Lemma~\ref{lem:1.3.2}(3) and Theorem~\ref{the:1.2.2}(2) applied to \(K^\sharp/k\) (degree \(N^\sharp\), unramified outside \(S\)) with avoided set \(\Omega_j\), there exists a degree-\(1\) prime \(w_{j+1} \notin \Omega_j\) with \(\operatorname{loc}_{w_{j+1}}(\eta_j) \neq 0\).
\end{itemize}

Set \(W_{j+1} := W_j \cup \{w_{j+1}\}\). Because \(\eta_j \in \mathcal{K}(\widetilde{S}_0; \widetilde{S}, W_j)\) satisfies \(\operatorname{loc}_{w_{j+1}}(\eta_j) \neq 0\), we have \(\eta_j \notin \mathcal{K}(\widetilde{S}_0; \widetilde{S}, W_{j+1})\), so the full dual obstruction space strictly decreases in \(\mathbb{F}_p\)-dimension at every step:
\[\dim_{\mathbb{F}_p} \mathcal{K}(\widetilde{S}_0; \widetilde{S}, W_{j+1}) \le \dim_{\mathbb{F}_p} \mathcal{K}(\widetilde{S}_0; \widetilde{S}, W_j) - 1.\]
By Lemma~\ref{lem:1.3.2}(1) applied to \(\widetilde{S} = S \cup U\) (noting that \(K^\sharp/k\) is unchanged and unramified outside \(S\), while \(|\widetilde{S}_{\mathrm{fin}}| = |S_{\mathrm{fin}}| + m\)), the initial dimension satisfies
\[\dim_{\mathbb{F}_p} \mathcal{K}(\widetilde{S}_0; \widetilde{S}, \emptyset) \le \dim_{\mathbb{F}_p} H^1(G_{\widetilde{S}}, A') \le m\Big(N^\sharp + d^\sharp + N^\sharp(|S_{\mathrm{fin}}| + m) + \operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp})\Big).\]
Hence the procedure terminates in \(t \le \dim_{\mathbb{F}_p} \mathcal{K}(\widetilde{S}_0; \widetilde{S}, \emptyset)\) steps with \(T' := U \cup W_t\) and a global lift \(z' \in H^1(G_{S \cup T'}, A)\) yielding \(\tilde{\phi}' = (z', \phi) : G_{S \cup T'} \twoheadrightarrow A \rtimes H\). Substituting \(|S_{\mathrm{fin}}| \le (\log Q_S)/\log 2 < 2\log Q_S\), the Minkowski--Landau bound \(\operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp}) \le (d^\sharp + 1) N^\sharp (\log|D_k| + \log Q_S + d\log N^\sharp)\) from Lemma~\ref{lem:1.3.2}(1), and \(N^\sharp \le \overline{N} = \varphi(e)|H|\), \(d^\sharp \le \overline{d} = \overline{N}\,d\) yields, with \(\mathcal{L} := \log(|D_k| Q_S) + 2\) and \(C_{\mathrm{cnt}}'(E, e, d) := 2m(\overline{d} + 2)^2 \overline{N} \log(\overline{N} + 2) + m^2 \overline{N}\),
\[|T'| \le m + m\Big(N^\sharp + d^\sharp + N^\sharp(|S_{\mathrm{fin}}| + m) + \operatorname{rk}_p \mathrm{Cl}(\mathcal{O}_{K^\sharp})\Big) \le C_{\mathrm{cnt}}'(E, e, d)\,\mathcal{L}.\]
At every step \(j < t\), we have \(|\Omega_j| \le |S_{\mathrm{fin}}| + |T'| \le (C_{\mathrm{cnt}}'(E,e,d) + 2)\mathcal{L}\) (so \(|\Omega_j|\log((\overline{N} p^m)|\Omega_j| + 2) \ll_{E,e,d} \mathcal{L}\log(\mathcal{L}+2) \le \mathcal{L}^2\)) and \(\mathcal{B}(L_{\eta_j}/k) \le \log|D_k| + \log Q_{\widetilde{S}} + d\log(\overline{N} p^m + 2) + 2 \ll_{E,e,d} \mathcal{L}\) (since \(\log Q_{\widetilde{S}} = \log Q_S + \sum_{i=1}^m \log Nu_i \ll_{E,e,d} \mathcal{L}\)). Theorem~\ref{the:1.2.2}(2) therefore yields \(Nw_{j+1} \le C_{\mathrm{pl}}'(E, e, d)\,\mathcal{L}^2\) for every \(w_{j+1} \in W_t\), with an elementary constant \(C_{\mathrm{pl}}'(E, e, d)\) polynomial in \((\overline{N}, p^m, d)\). This completes the proof of Theorem~\ref{the:1.3.4}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{the:1A}(2)]
Set \(\mathcal{L}_i := \log(|D_k| Q_{S^{(i)}}) + 2\) for \(0 \le i \le r\). Since \(Q_{S^{(0)}} \le |G|^d Q_{S_0}\) and \(\mathcal{L}_0^* = \log(|D_k| Q_{S_0}) + 2 \ge 2\), we have
\[2 \le \mathcal{L}_0 \le \mathcal{L}_0^* + d\log|G| \le (d\log|G| + 1)\,\mathcal{L}_0^*.\]
At each layer \(i = 1, \dots, r\), invoke Theorem~\ref{the:1.3.4}(2) on \(S = S^{(i-1)}\). This yields \(|T_i| \le C_{\mathrm{cnt}}'(G_i, p_i, d)\,\mathcal{L}_{i-1}\) and \(\max_{w \in T_i} Nw \le C_{\mathrm{pl}}'(G_i, p_i, d)\,\mathcal{L}_{i-1}^2\). (In particular, at layer \(i = 1\), \(K_0^\sharp = k(\zeta_{p_1})\) gives the sharpened class-group-rank count \(|T_1| \ll_{G, d} |S_0| + \operatorname{rk}_{p_1} \mathrm{Cl}(\mathcal{O}_{k(\zeta_{p_1})}) + 1\).) Summing \(\log Nw\) over \(w \in T_i\),
\begin{align*}\mathcal{L}_i = \mathcal{L}_{i-1} + \sum_{w \in T_i} \log Nw &\le \mathcal{L}_{i-1} + C_{\mathrm{cnt}}'(G_i, p_i, d)\,\mathcal{L}_{i-1}\big(\log C_{\mathrm{pl}}'(G_i, p_i, d) + 2\log \mathcal{L}_{i-1}\big) \\ &\le \alpha\,\mathcal{L}_{i-1}\log(\mathcal{L}_{i-1} + 2),\end{align*}
where \(\alpha := \max_{1 \le i \le r} \big(1 + C_{\mathrm{cnt}}'(G_i, p_i, d)(\log C_{\mathrm{pl}}'(G_i, p_i, d) + 2)\big) \ge 2\) (using \(\log(\mathcal{L}_{i-1} + 2) \ge \log 4 > 1\)).

We verify by induction on \(j \in \{0, 1, \dots, r\}\) that \(\mathcal{L}_j \le B_j\,\mathcal{L}_0 (\log(\mathcal{L}_0 + 2))^j\), with \(B_0 := 1\) and \(B_{j+1} := \alpha B_j(\log(2 B_j) + j + 1)\). The base \(j = 0\) is immediate. Given the bound for \(j\), since \(\mathcal{L}_0 \ge 2\) and \(\log(\mathcal{L}_0 + 2) > 1\) we have \(\mathcal{L}_j + 2 \le 2\mathcal{L}_j \le 2 B_j \mathcal{L}_0 (\log(\mathcal{L}_0 + 2))^j\), so
\[\log(\mathcal{L}_j + 2) \le \log(2 B_j) + \log \mathcal{L}_0 + j\log\log(\mathcal{L}_0 + 2) \le \big(\log(2 B_j) + j + 1\big)\log(\mathcal{L}_0 + 2),\]
and multiplying by \(\alpha\,\mathcal{L}_j\) completes the induction. Using \(\mathcal{L}_0 \le (d\log|G| + 1)\mathcal{L}_0^*\), we obtain \(\mathcal{L}_j \ll_{G, d} \mathcal{L}_0^* (\log(\mathcal{L}_0^* + 2))^j\) for every \(0 \le j \le r\), with purely elementary constants. Summing \(|T_i| \le C_{\mathrm{cnt}}'(G_i, p_i, d)\mathcal{L}_{i-1}\) over \(1 \le i \le r\) yields a set \(T' := T^{(r)}\) and field \(L' := \overline{k}^{\ker(\phi_r)}\) with \(|T'| \le C_{\mathrm{cnt}}(G, d)\,\mathcal{L}_0^* (\log(\mathcal{L}_0^* + 2))^{r-1}\); taking the maximum of \(Nw \le C_{\mathrm{pl}}'(G_i, p_i, d)\mathcal{L}_{i-1}^2\) over \(1 \le i \le r\) gives \(\max_{w \in T'} Nw \le C_{\mathrm{pl}}(G, d)(\mathcal{L}_0^*)^2(\log(\mathcal{L}_0^* + 2))^{2(r-1)}\); and taking logarithms in \eqref{eq:1A-star} with \(\sum_{w \in T'} \log Nw = \log Q_{S^{(r)}} - \log Q_{S^{(0)}} \le \mathcal{L}_r\) gives
\[\log |D_{L'}| - \log \Delta_{\min}(k, \psi) \le 2 d |G| \log |G| + (|G| - 1)\,\mathcal{L}_r \le C_{\mathrm{disc}}(G, d)\,\mathcal{L}_0^*\,\big(\log(\mathcal{L}_0^* + 2)\big)^{r},\]
completing the proof of part~(2) and of Theorem~\ref{the:1A}.
\end{proof}


\begin{thebibliography}{ALOWW25}
\setlength{\itemsep}{0pt plus 1pt}
\setlength{\parskip}{0pt}

\bibitem[ALOWW25]{ALOWW25} B.~Alberts, R.~J.~Lemke Oliver, J.~Wang and M.~M.~Wood, \emph{Inductive methods for counting number fields}, arXiv:2501.18574 (2025).

\bibitem[Alp26]{Alp26} L.~Alp\"oge and an anonymous collaborator, \texttt{statements\_only.tar.gz}: Lean~4 statements of 41 results, among them \texttt{ExtendedRiemannHypothesis.lean} and \texttt{ClassGroupsAndFields.lean} (statements only; the proofs are not yet public), posted December 7, 2026 (SHA-256 \texttt{8320c39d\ldots 48636796}),\newline \url{https://alpo.ge/statements_only.tar.gz}

\bibitem[Bac90]{Bac90} E.~Bach, \emph{Explicit bounds for primality testing and related problems}, Math. Comp. \textbf{55} (1990), no.~191, 355--380.

\bibitem[BaSo96]{BaSo96} E.~Bach and J.~Sorenson, \emph{Explicit bounds for primes in residue classes}, Math. Comp. \textbf{65} (1996), no.~216, 1717--1735.

\bibitem[BM09]{BM09} N.~Boston and N.~Markin, \emph{The fewest primes ramified in a $G$-extension of $\mathbb{Q}$}, Ann. Sci. Math. Qu\'ebec \textbf{33} (2009), no.~2, 145--154.

\bibitem[BN26]{BN26} E.~Boughattas and D.~Neftin, \emph{The Grunwald problem and homogeneous spaces with non-solvable stabilisers}, Ann. Inst. Fourier (Grenoble) (2026), doi:10.5802/aif.3784; arXiv:2404.09874.

\bibitem[BTT24]{BTT24} M.~Bhargava, T.~Taniguchi and F.~Thorne, \emph{Improved error estimates for the Davenport--Heilbronn theorems}, Math. Ann. \textbf{389} (2024), 3471--3512.

\bibitem[Dem26]{Dem26} J.~L.~Demeio, \emph{Solvable descent and the Grunwald problem for solvable groups}, arXiv:2604.18099 (2026).

\bibitem[DG12]{DG12} P.~D\`ebes and N.~Ghazi, \emph{Galois covers and the Hilbert--Grunwald property}, Ann. Inst. Fourier (Grenoble) \textbf{62} (2012), no.~3, 989--1013.

\bibitem[DLAN17]{DLAN17} C.~Demarche, G.~Lucchini Arteche and D.~Neftin, \emph{The Grunwald problem and approximation properties for homogeneous spaces}, Ann. Inst. Fourier (Grenoble) \textbf{67} (2017), no.~3, 1009--1033.

\bibitem[EPW17]{EPW17} J.~Ellenberg, L.~B.~Pierce and M.~M.~Wood, \emph{On $\ell$-torsion in class groups of number fields}, Algebra Number Theory \textbf{11} (2017), no.~8, 1739--1778.

\bibitem[Gas52]{Gas52} W.~Gasch\"utz, \emph{Zur Erweiterungstheorie der endlichen Gruppen}, J. Reine Angew. Math. \textbf{190} (1952), 93--107.

\bibitem[Goe26a]{Goe26a} D.~Goel, \emph{Strong Malle asymptotics hold with power savings for concentrated abelian-kernel extensions and critical products}, Hexagon \texttt{2612.00875} (2026), \url{https://hexagonmath.org/2612.00875} and Zenodo \url{https://doi.org/10.5281/zenodo.24990618}

\bibitem[Goe26b]{Goe26b} D.~Goel, \emph{An effective Grunwald--Wang theorem via Hilbert irreducibility}, in preparation (2026).

\bibitem[HW24]{HW24} Y.~Harpaz and O.~Wittenberg, \emph{Supersolvable descent for rational points}, Algebra Number Theory \textbf{18} (2024), no.~4, 787--814.

\bibitem[IK04]{IK04} H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory}, Amer. Math. Soc. Colloq. Publ. \textbf{53}, Amer. Math. Soc., Providence, RI, 2004.

\bibitem[KM04]{KM04} J.~Kl\"uners and G.~Malle, \emph{Counting nilpotent Galois extensions}, J. Reine Angew. Math. \textbf{572} (2004), 1--26.

\bibitem[KNS10]{KNS10} H.~Kisilevsky, D.~Neftin and J.~Sonn, \emph{On the minimal ramification problem for semiabelian groups}, Algebra Number Theory \textbf{4} (2010), no.~8, 1077--1090.

\bibitem[KS10]{KS10} H.~Kisilevsky and J.~Sonn, \emph{On the minimal ramification problem for $\ell$-groups}, Compos. Math. \textbf{146} (2010), 599--606.

\bibitem[Lag25]{Lag25} L.~Lagarde, \emph{Unramified Brauer groups of homogeneous spaces with finite stabilisers and the Grunwald problem}, arXiv:2506.02600 (2025).

\bibitem[LMO79]{LMO79} J.~C.~Lagarias, H.~L.~Montgomery and A.~M.~Odlyzko, \emph{A bound for the least prime ideal in the Chebotarev density theorem}, Invent. Math. \textbf{54} (1979), no.~3, 271--296.

\bibitem[LO77]{LO77} J.~C.~Lagarias and A.~M.~Odlyzko, \emph{Effective versions of the Chebotarev density theorem}, in: Algebraic Number Fields: $L$-functions and Galois Properties (Proc. Sympos., Univ. Durham, 1975), Academic Press, London, 1977, 409--464.

\bibitem[Neu79]{Neu79} J.~Neukirch, \emph{On solvable number fields}, Invent. Math. \textbf{53} (1979), 135--164.

\bibitem[NSW08]{NSW08} J.~Neukirch, A.~Schmidt and K.~Wingberg, \emph{Cohomology of Number Fields}, 2nd ed., Grundlehren Math. Wiss. \textbf{323}, Springer, Berlin, 2008.

\bibitem[Pla04]{Pla04} B.~Plans, \emph{On the minimal number of ramified primes in some solvable extensions of $\mathbb{Q}$}, Pacific J. Math. \textbf{215} (2004), no.~2, 381--391.

\bibitem[PS24]{PS24} M.~Paredes and R.~Sasyk, \emph{Effective Hilbert's irreducibility theorem for global fields}, Israel J. Math. \textbf{261} (2024), no.~2, 851--877.

\bibitem[Rei37]{Rei37} H.~Reichardt, \emph{Konstruktion von Zahlk\"orpern mit gegebener Galoisgruppe von Primzahlpotenzordnung}, J. Reine Angew. Math. \textbf{177} (1937), 1--5.

\bibitem[Sah68]{Sah68} C.-H.~Sah, \emph{Automorphisms of finite groups}, J. Algebra \textbf{10} (1968), 47--68.

\bibitem[Sal82]{Sal82} D.~J.~Saltman, \emph{Generic Galois extensions and problems in field theory}, Adv. Math. \textbf{43} (1982), 250--283.

\bibitem[Sch37]{Sch37} A.~Scholz, \emph{Konstruktion algebraischer Zahlk\"orper mit beliebiger Gruppe von Primzahlpotenzordnung~I}, Math. Z. \textbf{42} (1937), 161--188.

\bibitem[Ser79]{Ser79} J.-P.~Serre, \emph{Local Fields}, Grad. Texts in Math. \textbf{67}, Springer, New York, 1979.

\bibitem[Ser81]{Ser81} J.-P.~Serre, \emph{Quelques applications du th\'eor\`eme de densit\'e de Chebotarev}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{54} (1981), 123--201.

\bibitem[Sha54]{Sha54} I.~R.~\v{S}afarevi\v{c}, \emph{Construction of fields of algebraic numbers with given solvable Galois group}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{18} (1954), 525--578; English transl., Amer. Math. Soc. Transl. (2) \textbf{4} (1956), 185--237.

\bibitem[SW98]{SW98} A.~Schmidt and K.~Wingberg, \emph{\v{S}afarevi\v{c}'s theorem on solvable groups as Galois groups}, preprint, arXiv:math/9809211 (1998); incorporated in \cite[Ch.~IX, \S6]{NSW08}.

\bibitem[TT13]{TT13} T.~Taniguchi and F.~Thorne, \emph{Secondary terms in counting functions for cubic fields}, Duke Math. J. \textbf{162} (2013), no.~13, 2451--2508.

\bibitem[Wan48]{Wan48} Shianghaw Wang, \emph{A counter-example to Grunwald's theorem}, Ann. of Math. (2) \textbf{49} (1948), no.~4, 1008--1009.

\bibitem[Wan50]{Wan50} Shianghaw Wang, \emph{On Grunwald's theorem}, Ann. of Math. (2) \textbf{51} (1950), no.~2, 471--484.

\bibitem[Wan15]{Wan15} Song Wang, \emph{Grunwald--Wang theorem, an effective version}, Sci. China Math. \textbf{58} (2015), no.~8, 1589--1606.

\bibitem[Wit23]{Wit23} O.~Wittenberg, \emph{Park City lecture notes: around the inverse Galois problem}, arXiv:2302.13719 (2023).

\end{thebibliography}
\end{document}